\documentclass[10pt]{article}
\usepackage{integers}
\RequirePackage{amssymb,latexsym,amsmath,amsthm}
\newcommand{\acknowledgements}[1]{%
  \vskip 20pt
  \noindent{\bfseries Acknowledgements.} #1\par
}
\newcommand{\AIdeclaration}[1]{%
  \vskip 20pt
  \noindent{\bfseries Declaration of AI Use.} #1\par
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\usepackage{array,booktabs,graphicx,microtype}
\usepackage[section]{placeins}
\usepackage[unicode,hidelinks,hypertexnames=false,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Hanfeng LIn},pdfkeywords={Molluzzo, Steinhaus triangles, balanced sequences, finite abelian groups}}
\paperid{}\journalyear{}\doi{}
  \hypersetup{pdftitle={Molluzzo's Problem for Finite Abelian Groups},
              pdfsubject={Balanced Steinhaus triangles over finite abelian groups. Research preprint}}
  \dates{Preprint, version 5, December 14, 2026}
  \title{Molluzzo's Problem for Finite Abelian Groups}
\author{\parbox[t]{0.90\textwidth}{\centering Hanfeng LIn\\[3pt]\small Zhiyuan College, Shanghai Jiao Tong University\\serendipity\_lin@sjtu.edu.cn}}
\fancypagestyle{plain}{%
  \fancyhf{}\fancyfoot[C]{\normalfont\thepage}%
  }
\makeatletter
\renewcommand{\maketitle}{%
  \begin{center}
    {\bfseries\boldmath\MakeUppercase{\@title}\par}
    \ifx\@author\@empty\else\vspace{9pt}{\def\_{\texttt{\char95\relax}}\@author\par}\fi
    \vspace{6pt}{\smallit\@dates\par}
  \end{center}\vspace{1pt}}
\makeatother
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\T}{\mathcal{T}}
\newcommand{\digits}[1]{\mbox{\normalfont\ttfamily #1}}
\newcommand{\wordgap}{\addlinespace[2pt]}
\newcommand{\Eq}[1]{Equation~\eqref{#1}}
\newcommand{\Tab}[1]{Table~\ref{#1}}
\hypersetup{bookmarksdepth=2,bookmarksopen=true,bookmarksopenlevel=1}

\begin{document}
\maketitle
\begin{abstract}
Successive adjacent sums of a word of length \(n\) in a finite
abelian group \(G\) of order \(m\ge2\) give \(T_n=n(n+1)/2\) entries.
We prove that if \(m\mid T_n\) and \(n\ge(2^{24}m)^{24}\), some word
gives each element equally often. A local limit theorem counts such
words and determines the first correction for fixed \(G\).
An independent proof of finiteness of the exceptional set is
verified in Lean. For fixed \(G\) and sufficiently large admissible
\(n\), every balanced prefix of length at most \(\alpha_G n\)
extends, for an explicit \(\alpha_G>3/4\). We determine three sharp uniformity thresholds for
prefixes and classify the cyclic case whenever \(\min(m,n)\le15\).
\end{abstract}

\section{Introduction}\label{sec:intro}

For which \(n\) can one choose the top row of a triangle so that
successive adjacent sums distribute the labels equally? For instance,
modulo six the rows \(135,42,0\) use each residue once.
Molluzzo asked this question for cyclic groups in 1976~\cite{CE}
and published it in 1978~\cite{M}.

\begin{definition}\label{def:triangle}
Let \(x_0,\ldots,x_{n-1}\) be a word in a finite abelian group \(G\)
of order \(m\ge2\). Its \emph{Steinhaus triangle} consists of the
entries on \(\T_n=\{(i,j)\in\N^2:i+j<n\}\) determined by
\begin{equation}\label{eq:rule}
 a_{0,j}=x_j,\qquad a_{i+1,j}=a_{i,j}+a_{i,j+1}.
\end{equation}
Here \(\N\) includes zero. The triangle is \emph{balanced} when all
group elements have equal multiplicities. The side \(n\) is
\emph{admissible} if \(m\mid T_n\), where \(T_n=n(n+1)/2\).
\end{definition}

We include the empty triangle. Admissibility is necessary,
but fails to suffice for \(m=18\) at side eight, with \(36\)
cells (Theorem~\ref{thm:classification}). We bound the last
possible failure for every group.

\begin{theorem}\label{thm:main}
Let \(N_G(n)\) count the balanced words in \(G^n\), without
identifying words under symmetries. If \(m\mid T_n\) and
\(n\ge (2^{24}m)^{24}\), then \(N_G(n)>0\) and
\begin{equation}\label{eq:main}
 \left|\frac{\pi^{(m-1)/2}n^{m-1}}{m^{n+m/2}}N_G(n)-1\right|\le n^{-1/8}.
\end{equation}
\end{theorem}

For cyclic groups, admissibility suffices for \(m=2,4,5,7\)
and all positive powers of three \cite{C08,CE,C25}.
Chappelon \cite[Section~1]{C25} attributes the result for \(m=7\)
and the counterexamples \((m,n)=(15,5),(21,6)\) to his doctoral
thesis~\cite{Cthesis}. After resolving the case \(m=4\), Chappelon
and Eliahou \cite[Section~5]{CE} identified six as the smallest
open modulus at the time.
For every modulus \(m\), Chappelon \cite[Theorem~1.4]{C25}
constructed a block of length \(12m\) whose \(\lambda\)-fold
repetition is balanced for every integer \(\lambda\ge0\).
Theorem~\ref{thm:main} leaves only finitely many admissible
exceptions. Section~\ref{app:comparison} of the electronic supplement
gives an independent proof by comparison with independent sampling.
The comparison and its larger cutoff \((2^{40}m^{12})^{80m+200}\)
are verified in Lean. Appendix~\ref{app:verification} specifies
the scope of the formal proofs.

For a prime modulus the horizontal shift and adjacent addition
correspond to the relatively prime polynomials \(X,1+X\).
A centered function of one coordinate has a finite Fourier expansion,
and the triangles \(\T_n\) form a F{\o}lner sequence of diameter
\(O(n)\) and cardinality \(T_n\). Thus Cohen and Conze
\cite[p.~5 and Theorem~3.5]{CC} give ordinary Gaussian convergence.
Exact balance requires the probability of a single lattice point.

Sections~\ref{sec:statement}--\ref{sec:inversion} prove a local
limit theorem by Fourier inversion. Near a group character,
polynomial relations between cells control the cumulants. Away
from the characters, translations of the boundary give cancellation.

For fixed \(G\), Sections~\ref{sec:long}--\ref{sec:profile} identify
three sharp ranges for a prefix of length \(l\). The local Gaussian
approximation with the conditional mean and fixed limiting covariance
\(\Sigma/2\) holds uniformly for \(l=o(n/\sqrt{\log n})\).
Among balanced words at admissible sides,
individual prefix probabilities are uniformly asymptotic to
\(m^{-l}\) for \(l=o(\sqrt n)\), and the prefix law approaches
uniformity in total variation for \(l=o(n)\)
(Corollary~\ref{cor:twoscales}). A balanced prefix can be retained
even beyond three quarters of the final length
(Theorem~\ref{thm:past}).

Section~\ref{sec:finite} gives exact counts and a classification
by divisibility. The individual constructions and exclusion counts
are in Sections~\ref{sec:odd}--\ref{supp:cases} and~\ref{app:cert}
of the supplement, whose numbering carries the prefix \(\mathrm S\).

\section{The Local Limit Theorem and the Count}\label{sec:statement}

Set \(d=m-1\). For \(n\ge1\) choose the top row uniformly in \(G^n\).
Write \(C=(C_a)_{a\in G\setminus\{0\}}\) for the vector of multiplicities,
omitting the zero coordinate, which is determined by the others. For
\(c\in\Z^d\) put
\[
 x=x(c)=\frac{c-(T_n/m)\mathbf1}{n},\qquad
 \gamma_m(x)=\frac{m^{m/2}}{\pi^{d/2}}
 \exp\left(-m\left[\sum_a x_a^2+\left(\sum_a x_a\right)^2\right]\right).
\]
Sums over vector coordinates omit zero. Define
\begin{equation}\label{eq:cutoff}
 K=2^{24}m,\quad B(m)=K^{24},\quad B_{\rm pre}(m)=K^{192},\quad
 R=K\log n.
\end{equation}
Define \(J_n=G\) unless \(n+2\) is a power of two, in which case
\(J_n=2G=\{2a:a\in G\}\). Set
\[
 w_n(c)=[G:J_n]\,\mathbf1_{\{\sum_a c_a a\in J_n\}}.
\]

\begin{theorem}\label{thm:llt}
For every finite abelian group \(G\) of order \(m\ge2\), every
\(n\ge B(m)\) and every \(c\in\Z^d\),
\begin{equation}\label{eq:llt}
 \left|n^d\Pr(C=c)-w_n(c)\gamma_m(x(c))\right|\le\gamma_m(0)n^{-1/8}.
\end{equation}
If \(w_n(c)=0\), the probability vanishes for every \(n\ge1\).
Moreover, let \(\Pr_l\) denote the law obtained by fixing the
first \(l\) letters arbitrarily and choosing the remaining letters
independently and uniformly. Write \(c^{(l)}\) for the multiplicities
in the fixed triangle of side \(l\), again omitting zero. Put
\[
 x_l(c)=\frac{c-c^{(l)}-((T_n-T_l)/m)\mathbf1}{n},\qquad
 e_l=\begin{cases}
 n^{-1/128},&l\le n^{3/4},\\
 (\log n)^{-1/2},&l> n^{3/4}.
 \end{cases}
\]
For every \(0\le l\le n/R^{24}\) and \(n\ge B_{\rm pre}(m)\),
\begin{equation}\label{eq:prefixllt}
 \left|n^d\Pr_l(C=c)-w_n(c)\gamma_m(x_l(c))\right|
 \le\gamma_m(0)e_l.
\end{equation}
\end{theorem}

\begin{proof}[Deduction of Theorem~\ref{thm:main}]
For an admissible \(n>0\) the lattice factor is one. Indeed if
\(n+2\) is a power of two, then \(n\equiv2\pmod4\), so \(T_n\)
and its divisor \(m\) are odd and \(2G=G\). At
\(c_*=(T_n/m)\mathbf1\) we have \(x(c_*)=0\) and
\(N_G(n)=m^n\Pr(C=c_*)\). Dividing~\eqref{eq:llt} by
\(\gamma_m(0)=m^{m/2}/\pi^{d/2}\) gives~\eqref{eq:main}.
Since \(n^{-1/8}<1\), the count is positive.
\end{proof}

In the conditional range \(n^{3/4}\le n/R^{24}\) by
Section~\ref{sec:prefix-moments}. Section~\ref{sec:prescribed}
uses the change of center to count completions.

\smallskip
\noindent\textit{Boundary coordinates.}

Write \(y_i=a_{i,0}\) for \(0\le i<n\). The map from the top row
to \(y\) is triangular with diagonal entries one, since
\(y_i=\sum_{j=0}^i\binom ij x_j\). In particular, the \(y_i\) are
independent and uniform. With \(S\) denoting forward shift and
\(\Delta=S-I\), the triangle rule is equivalent to
\begin{equation}\label{eq:diff}
 a_{i,j}=(\Delta^j y)_i
 =\sum_{v=0}^j(-1)^{j-v}\binom jv y_{i+v}.
\end{equation}
Thus each entry depends on a distinct integer interval \([i,i+j]\),
with coefficients \(\pm1\) at its ends. Any two distinct entries are
independent. One interval has an endpoint outside the other, and
averaging over that variable first leaves a uniform entry on the
other interval. For each fixed \(i\), the entire row consists of
independent uniform variables, by triangularity at the right endpoints.

\smallskip
\noindent\textit{Characters.}
We identify the circle with \(\mathbb T=\R/(2\pi\Z)\) and write
\(\widehat G\) additively for the group of homomorphisms from \(G\)
to \(\mathbb T\). A character on \(G^n\) can be recorded by a
polynomial with coefficients in \(\widehat G\), placing the character
on \(y_i\) at \(X^i\). By~\eqref{eq:diff}, a nontrivial frequency
\(\alpha\) evaluated at \(a_{i,j}\) has polynomial
\(\alpha X^i(X-1)^j\).
Under the unconditional law a product of characters has nonzero
mean exactly when its polynomial vanishes. The scarcity of such relations controls the
higher cumulants (Section~\ref{app:central}).

Let \(U\) be uniform on \(G\). For \(z:G\to\R\) put
\(\widetilde z=z-\E z(U)\) and \(\sigma(z)^2=\E\widetilde z(U)^2\).
When \(z(0)=0\) this gives
\[
 \sigma(z)^2=z^{\mathsf T}\Sigma z,\quad
 \Sigma=m^{-1}I-m^{-2}\mathbf1\mathbf1^{\mathsf T},\quad
 \det\Sigma=m^{-m},\quad \Sigma^{-1}=m(I+\mathbf1\mathbf1^{\mathsf T}).
\]
For \(f:G\to\mathbb T\) with \(f(0)=0\) let
\(\Phi(f)=\E_l\exp(\mathrm i\sum_{i+j<n} f(a_{i,j}))\),
where \(\E_l\) denotes expectation under \(\Pr_l\).
For \(n\ge B(m)\) set \(r=\sqrt{2^{11}m\log n}\).
Our central regions are the ellipsoids
\begin{equation}\label{eq:regions}
 \mathcal E_\chi=
 \left\{\chi+z/n:\ z:G\to\R,\quad z(0)=0,\quad\sigma(z)\le r\right\},
 \qquad\chi\in\widehat G.
\end{equation}
Here the sum is taken modulo \(2\pi\). Since
\(\|z\|_\infty\le 2\sqrt m\,\sigma(z)\), the parametrizations are
injective and the ellipsoids disjoint. Indeed distinct characters
differ somewhere by at least \(2\pi/m\), and \(4m^{3/2}r<2\pi n\).

We estimate \(\Phi\) first on the ellipsoids and then on their
complement.
\section{Central Estimates by Polynomial Relations}\label{app:central}

A nonzero term in the moment expansion requires an exact relation
between cell polynomials. Counting these relations leads to the
central estimates in Propositions~\ref{prop:central}
and~\ref{prop:prefixcentral}. We first give a fourth moment bound
also used in Section~\ref{sec:bounds}.

\subsection{A fourth moment from row independence}

Reveal the \(y_i\) in decreasing order of \(i\) and let
\(\mathcal F_i=\sigma(y_i,\ldots,y_{n-1})\), with \(\mathcal F_n\)
trivial. A sum of centered functions of entries starting at \(i\) has
conditional expectation zero given \(\mathcal F_{i+1}\), by the left
endpoint coefficient.

\begin{lemma}\label{lem:fourth}
Take a sum \(Z\) over a set of cells with at most \(a\) distinct
starting indices and at most \(b\) cells per starting index. Each
summand may be a different real function of its entry, of mean zero
on \(G\) and absolute value at most \(2r\). Then
\[
 \E Z^4\le 768 a^2 b^2 r^4 .
\]
\end{lemma}
\begin{proof}
Let \(D\) be one row sum. Independence in the row gives
\(\E D^4\le( b+6\binom b2)(2r)^4\le48b^2r^4\).
If \(A\) is the sum of earlier rows in the reveal order, then
\(\E A^3D=0\). Expanding the fourth power and using
\(4|AD^3|\le2A^2D^2+2D^4\) gives
\[
 \E(A+D)^4\le\|A\|_4^4+8\|A\|_4^2\|D\|_4^2+3\|D\|_4^4
 \le(\|A\|_4^2+4\|D\|_4^2)^2 .
\]
Iterate and square.
\end{proof}

\subsection{Counting relations between entries}\label{sec:relations}

At one step of the count we will know the orders of some rational
functions only modulo a power \(Q\) of a prime \(p\). Cancellation
can raise the order of a difference. We first bound the number
of residues of the new order. This allows us to use all three
places \(0,1,\infty\) of the monomials \(Y^a(1-Y)^e\).

\begin{lemma}\label{lem:gaps}
Let \(Q=p^h,\ h\ge1\), let \(R(t)\in\mathbb F_p[[t]]\) have
nonzero constant term, and write \(\nu\) for the order at \(t=0\).
Among the nonzero differences
\[
 R(t)(1-t)^d-D(t),\qquad d\in\Z,\quad D\in\mathbb F_p((t^Q)),
\]
there are at most \(h+2\) possible residues of \(\nu\) modulo \(Q\).
For \(d\) in a fixed residue class modulo \(Q\) there are at most two.
\end{lemma}
\begin{proof}
Let \(k(d)\) be the first exponent not divisible by \(Q\) having
a nonzero coefficient in \(R(t)(1-t)^d\), or \(\infty\) if none
exists. This index depends only on \(d\bmod Q\), since multiplication
by a unit series in \(t^Q\) preserves it. The order of a nonzero
difference is either divisible by \(Q\) or equal to \(k(d)\).

If \(k(d)<k(d')\), division of the two series shows that the first
nonzero term of degree not divisible by \(Q\) in
\((1-t)^{d-d'}\) is in degree \(k(d)\). Indeed, through this
degree the denominator contains only powers of \(t^Q\).
Write \(d-d'=p^v a\), \(p\nmid a\). We have \(v<h\), and the
first nonconstant term of \((1-t^{p^v})^a\) is
\(-a t^{p^v}\), also for negative \(a\). Hence \(k(d)=p^v\).
Apart from the greatest of the indices, all are drawn from
\(1,p,\ldots,p^{h-1}\). This proves both claims.
\end{proof}

\begin{lemma}\label{lem:digits}
Let \(F=\mathbb F_p(X)\), \(q,Q\) powers of the prime \(p\), with
\(q\ge1,\ Q\ge p\), and \(Y=X^q\). Write
\(L=\mathbb F_p(Y)\) and \(L'=\mathbb F_p(Y^Q)\).
Let \(f_1,\ldots,f_b\) be nonzero elements of \(F\), of rank \(r\)
over \(L\). Multiply each \(f_j\) by a factor
\[
 z_j=Y^{a_j}(1-Y)^{e_j},\qquad 0\le a_j,e_j<Q.
\]
Suppose \(b\ge2\). One index may be held fixed with \(z_j=1\). Write
\(\theta=0\) if there is such an index, \(\theta=1\) otherwise.
Suppose that the products \(f_jz_j\) have rank \(r+s\) over \(L'\)
and admit an \(L'\)-linear relation with no nonempty proper vanishing
subsum and all coefficients nonzero.

Put \(u=b-1+\theta\) and \(H_Q=2+\log_p Q\). Fix an
\(L\)-basis \(I\) among the original indices, including the fixed
index when there is one. In counting the
multipliers, record a set \(J\) of \(s\) indices completing \(I\) to
a basis of the products over \(L'\). For each such \(J\), the number
of choices of the multipliers is at most
\begin{equation}\label{eq:digitcost}
 4^u32^s b^{2u-s} H_Q^s Q^{2s+2\theta\mathbf1_{\{s=0\}}}.
\end{equation}
\end{lemma}
\begin{proof}
For any of the three valuations, the nonzero elements of an \(L'\)-space
\(V\subseteq L\) of dimension \(d_0\) have at most \(d_0\)
distinct orders modulo \(Q\). Indeed elements with distinct such
residues are linearly independent over \(L'\), by the term of
lowest valuation. Thus \(V\) contains at most \(d_0^2\) possible
multipliers, by using zero and one.

The products indexed by \(I\) remain independent even over \(L\).
Specify the multipliers for \(J\), at cost at most \(Q^{2s}\).
Put \(N=\{1,\ldots,b\}\setminus(I\cup J)\). Write
\begin{align*}
 f_j&=\sum_{i\in I} C_{ij} f_i && (j\in J\cup N),\\
 f_jz_j&=\sum_{i\in I\cup J} D_{ij} f_i z_i && (j\in N).
\end{align*}
Here \(C_{ij}\in L\) are known and \(D_{ij}\in L'\) may be unknown.
Comparing coefficients at \(i\in I,j\in N\) gives
\begin{equation}\label{eq:step}
 C_{ij}z_j-D_{ij}z_i=\sum_{\ell\in J} C_{i\ell}z_\ell D_{\ell j}
 \in V_i=\langle C_{i\ell}z_\ell:\ell\in J\rangle_{L'} .
\end{equation}

Form a directed graph on \(I\cup N\). Use an arc \(i\to j\)
if \(C_{ij}\ne0\), and an arc \(j\to i\) if \(C_{ij}z_j\notin V_i\).
The outgoing arcs of any vertex are known as soon as its multiplier
is known. Along the first kind of arc \(z_j\) belongs to
\(C_{ij}^{-1}(V_i+L'z_i)\). Along the second, \(D_{ij}\ne0\)
and \(z_i\) belongs to \(V_i+L'C_{ij}z_j\). In either direction
there are at most \((s+1)^2\) choices. Mark each \(i\in I\) with
\(z_i\in V_i\). Its multiplier has at most \(s^2\) choices.

If \(s=0\), the arcs occur in opposite pairs. The graph is connected,
as otherwise the relation would split over disjoint subsets of
basis elements. A single starting multiplier therefore determines
all the rest, since the lists have size at most one. Use the fixed index when present. This gives the
stronger bound \(Q^{2\theta}\) for \(s=0\).

Suppose \(s>0\). A source component means a strongly connected
component with no incoming arc from outside. Consider the source
components with no marked vertex, and let \(I_0\) consist of all
their vertices in \(I\). For \(j\in N\) in such a component \(A\)
put
\[
 v_j=\left(\sum_{\ell\in J}C_{i\ell}z_\ell D_{\ell j}\right)_{i\in I_0}.
\]
This vector is supported in \(I\cap A\). Indeed, if \(i\) belongs
to \(I_0\setminus A\), then \(C_{ij}=0\) because no arc enters
\(A\). Also \(D_{ij}=0\) by~\eqref{eq:step} since \(z_i\notin V_i\).

Every such \(A\) supplies a nonzero \(v_j\). Suppose otherwise.
For \(i\in I\cap A\) and \(j\in N\setminus A\), absence of the
arc \(j\to i\) gives \(C_{ij}z_j\in V_i\). As \(i\) is unmarked
we have \(D_{ij}=0\). Writing the relation as
\(\sum_j \lambda_j f_jz_j=0\), we obtain
\(\lambda_i+\sum_{j\in N\cap A}D_{ij}\lambda_j=0\).
For \(j\in N\cap A\), all \(C_{ij}\) outside \(A\) vanish, and
inside \(A\) we have \(C_{ij}z_j=D_{ij}z_i\) by the supposed
vanishing of \(v_j\). Expansion over \(I\) now gives
\(\sum_{j\in A}\lambda_j f_jz_j=0\), a nonempty proper subsum
since \(J\ne\varnothing\). This also rules out isolated unmarked
source vertices. The nonzero vectors from distinct source components
have disjoint supports and belong to the span of the \(s\) columns
\((C_{i\ell}z_\ell)_{i\in I_0}\). Thus there are at most \(s\)
unmarked source components.

Choose \(i,j\) in each such component with
\[
 0\ne W=C_{ij}z_j-D_{ij}z_i\in V_i .
\]
We have \(C_{ij}\ne0\), since \(i\) is unmarked. We claim that
at least one of \(z_i,z_j\) belongs to a list of size at most
\(32b^2 H_Q\) determined just by the pair and the known data.
If \(D_{ij}=0\), there are at most \(s^2\) choices for \(z_j\).
Otherwise, put \(C=C_{ij}\), \(D=D_{ij}\), \(g=Cz_j/z_i\).
For a place \(v\) write \(\nu_v\) for its valuation. At each
place the residue of \(\nu_v(W)\) belongs to a known set of size
at most \(s\). The orders of a multiplier at the three places are
\(a,e,-a-e\), so any two residues determine the multiplier.

If \(\nu_v(g)\not\equiv0\pmod Q\), the two terms in \(W\) have
distinct orders. The lower order restricts the valuation of
one of \(z_i,z_j\) to at most \(s\) possible residues, subtracting
the known order of \(C\) when necessary. If
\(\nu_v(g)\equiv0\pmod Q\), use \(W=z_i(g-D)\). With local
parameter \(t=Y,1-Y,1/Y\) at the three respective places,
\(g\) is a nonzero constant times
\[
 t^{\nu_v(g)} R(t)(1-t)^d
\]
for the unit series \(R\) of \(C\) and some integer \(d\).
Powers of \(t^Q\) and nonzero constants can be removed from
both terms of \(g-D\) without affecting the order modulo \(Q\).
Lemma~\ref{lem:gaps} thus restricts \(\nu_v(z_i)\) to at most
\(sH_Q\) residues.

If at most one place is of the latter kind, two of the three
restrictions concern the same vertex. We need not know which place
had a possible cancellation. For each proposed vertex and pair
of places take the union of the lists for no cancellation, for
cancellation at the first place, and for cancellation at the
second. This gives at most \(s^2(1+2H_Q)\) multipliers per
vertex and pair. If two or more places are of the latter kind, a
pair of them determines both exponent differences modulo \(Q\).
The local powers \(d\bmod Q\) are then known. The second assertion
of Lemma~\ref{lem:gaps} at those two places gives at most
\((2s)^2\) possibilities for \(z_i\) for each of the three pairs.
Taking the union, including the case \(D_{ij}=0\), gives at most
\[
 6s^2(1+2H_Q)+3(2s)^2+s^2\le32b^2 H_Q ,
\]
as claimed.

Record the set of marked vertices and a starting vertex as just
obtained in each source component without marks. There are at most
\(4^u\) choices of these sets on nonfixed indices. Always start at
the fixed index as well, so its status need not be recorded.
For a proposed starting vertex take the union of the lists over
at most \(b\) possible opposite indices. We pay at most
\(32 b^3 H_Q\) choices for each of at most \(s\) such starts.
From the recorded vertices, take the first available arc to an
unknown vertex in a fixed order. Every vertex is reached because
each source component has a starting point. The remaining multipliers
outside \(J\) cost at most \(b^2\) choices each. There are \(u-s\)
nonfixed indices outside \(J\), so the bound is
\[
 4^u Q^{2s} b^{2(u-s)} 32^s (b H_Q)^s .
\]
This is~\eqref{eq:digitcost} for \(s>0\).
\end{proof}

\begin{proposition}\label{prop:relations}
Let \(H\) be a finite abelian group whose prime divisors are at most
\(m\). Put \(\rho=1\) if \(n\ge m^{24}\) and \(\rho=m^2\)
otherwise. Fix \(t\ge1\), nonzero \(a_1,\ldots,a_t\in H\) and a polynomial
\(P\) with coefficients in \(H\). For \(n\ge2\) the number of ordered
lists of \emph{distinct} pairs \((u_j,v_j)\) in
\(\{0,\ldots,n-1\}^2\) satisfying
\begin{equation}\label{eq:relation}
 \sum_{j=1}^t a_j X^{u_j}(1-X)^{v_j}=P
\end{equation}
is at most
\begin{equation}\label{eq:relationbound}
 \big(2^{27}\rho\, t^5 n^{2/3}\log(2n)\big)^t.
\end{equation}
Integer polynomials act on group coefficients by convolution.
\end{proposition}
\begin{proof}
We may suppose \(t+1\le n^{1/3}\), since otherwise
\(n^{4/3}<(t+1)^4\le16t^4\) and the trivial bound \(n^{2t}\)
suffices. First suppose \(H=\mathbb F_p\). If \(P\ne0\), adjoin
\(-P\) as a fixed term. Partition the vanishing sum into minimal
vanishing subsums. Each part without the fixed term has at least
three terms, since two proportional monomials have the same orders
at zero and one.

First dispose of a part with exactly three variable terms and
no fixed term. Divide by the common powers of \(X\) and \(1-X\)
of largest possible exponents. The minimum exponent at each
place must occur at least twice. The three monomials are distinct,
so after the division they must be \(1,X^v,(1-X)^w\) with \(v,w>0\).
Indeed if all exponents at one place coincide, distinct powers
at the other are linearly independent. Comparing degrees gives
\(v=w\), and evaluating at zero and one gives
\(X^v+(1-X)^v=1\). Writing \(v=p^a b\) with \(p\nmid b\),
the term of degree \(p^a\) forces \(b=1\). Thus this part costs
at most \(6n^2(1+\log_p n)\) choices, including translations and
permutations.

For the other parts put
\[
 Q=\begin{cases}
 p^{\lfloor(\log_p n)/3\rfloor},& n\ge m^{24},\\
 p^{\lceil(\log_p n)/3\rceil},& n<m^{24},
 \end{cases}
 \qquad D=\max(1,n/Q^3).
\]
Reveal three blocks of digits in base \(Q\), least significant
first. When \(n\ge m^{24}\), rounding down leaves some high
digits to determine. We shall count these using the rank already
acquired. In both ranges
\begin{equation}\label{eq:radixbudget}
 D\le n^{1/8},\qquad Q^2/D^2\ge n^{1/3},\qquad
 Q^2\le\rho\,n^{2/3}.
\end{equation}
Indeed in the first range \(D<p^3\) and
\(Q^2/D^2\ge n^{2/3}/p^8\), while in the second \(D=1\).

At the start of stage \(l\), \(0\le l<3\), set \(q=Q^l\).
In each part take for the \(f_j\) the terms with exponents reduced
modulo \(q\), retaining their original scalar coefficients and
leaving the fixed term intact. The next digits multiply the terms
by the factors in Lemma~\ref{lem:digits}, since
\(1-X^q=(1-X)^q\). The remaining unrevealed powers are nonzero
scalars in \(\mathbb F_p(X^{qQ})\). They provide the relation in
the lemma, still with no proper vanishing subsum.

Consider one part with \(u\) variable terms, \(b=u+1-\theta\)
terms in all. At each stage choose the old basis by a fixed rule,
including the fixed term when present. There are at most \(2^u\)
choices for \(J\). The rank starts at one and is at most \(b-1\)
at the end. Thus the sum \(S\) of the three rank increases is at
most \(b-2\). After the three stages the products have rank
\(1+S\) over \(\mathbb F_p(X^{Q^3})\). Take a basis including
the fixed term when present. Specify the remaining exponent pairs
of the \(b-1-S\) nonbasis terms, at cost at most
\((2D)^{2(b-1-S)}\). The relation now determines every basis
multiplier uniquely by linear independence. Its two orders at
zero and one determine the two high digits. An inadmissible
multiplier gives no solution.

If \(S>0\) there are at most two zero increases. For fixed choices
of the three sets \(J\), the product of~\eqref{eq:digitcost} over
the stages, including the final determination, is at most
\[
 4^{3u}32^S b^{6u-S} H_Q^S Q^{2S+4\theta}
                     (2D)^{2(b-1-S)} .
\]
Extract \(4^u\) to cover all the factors of two from \(2D\).
The remaining bound increases with \(S\), by
\(b\le t+1\le Q^2/D^2\). At \(S=b-2\) the product involving
the radix and the high digits satisfies
\[
 Q^{2(b-2)+4\theta}D^2
 =\begin{cases}
 Q^{2(u-1)}D^2,&\theta=0,\\
 Q^{2u}D^2,&\theta=1
 \end{cases}
 \ \le\ (\rho\,n^{2/3})^u .
\]
Indeed \(D\le Q\) in the first case. In the second case
\(u\ge3\), so if \(D>1\) use \(Q^3D=n\), and if \(D=1\)
use~\eqref{eq:radixbudget}.

If \(S=0\), the stronger zero-increase bound of the lemma gives
\(Q^{6\theta}(2D)^{2(b-1)}\). For \(\theta=0\) this is at most
\(4^u n^{u/4}\). For \(\theta=1\) we have \(u\ge4\) by the separate
treatment of triples. When \(D>1\) use
\[
 Q^6D^{2(u-1)}=n^2D^{2(u-2)}
       \le n^{2+(u-2)/4}\le n^{2u/3}.
\]
When \(D=1\) use \(Q^6\le(\rho n^{2/3})^u\).

Including the choices of the sets \(J\), each part therefore costs
at most
\[
 \big(2^{22} u^5 H_Q\,\rho\,n^{2/3}\big)^u .
\]
Indeed \(4^{3u}32^u 4^u 2^{3u}=2^{16u}\), and at maximal
\(S\) we have \(b^{6u-S}\le 2^{6u}u^{5u}\), using
\(b=u\) or \(b=u+1\) and \(u+1\le 2^u\).
This bound also covers the triples treated above since
\(1+\log_p n\le3H_Q\).

Order the parts with the fixed one first if present. The positive
sizes in variable terms form a composition \(u_1+\cdots+u_c=t\).
There are at most \(2^t\) compositions, and the index assignments
for each cost at most
\[
 t!/\prod_\nu u_\nu!\le \mathrm e^t
                \prod_\nu(t/u_\nu)^{u_\nu}.
\]
Multiplying the estimates and using \(u_\nu\le t\) gives
\((2^{25}t^5 H_Q\,\rho\,n^{2/3})^t\).
Since \(H_Q\le4\log(2n)\), this proves~\eqref{eq:relationbound}.

In general work in the subgroup generated by the remaining
coefficients. If a coefficient of the current right hand side is
outside this subgroup there is no solution. Otherwise take a
nontrivial homomorphism of the subgroup onto a group of prime order.
At least one coefficient on the left survives. Apply the field
bound to all surviving terms, fix their exponent pairs, and
subtract their original contributions from the right hand side.
Repeat on the remaining terms, ignoring restrictions of distinctness
between successive groups of pairs for an upper bound. The numbers
of terms in these applications sum to \(t\), giving the same estimate.
\end{proof}
\subsection{From relations to cumulants}\label{sec:cumulants}

In the polynomial for the character at \((i,j)\), the factor
\((-1)^j\) relating \((X-1)^j\) to \((1-X)^j\) may be absorbed
into the coefficient in~\eqref{eq:relation}.

We will use a different weight on each cell, including zero weights.
Let \(z_{i,j}:G\to\R\) have mean zero under the uniform law. Use
Fourier coefficients normalized by averaging, and suppose that
\begin{equation}\label{eq:majorant}
 |\widehat z_{i,j}(\alpha)|\le b_\alpha,\qquad
 \sum_{\alpha\ne0} b_\alpha\le\sqrt m\,H .
\end{equation}
The majorant is common to all cells. Since the weights are real,
we may replace \(b_\alpha\) by \(\min(b_\alpha,b_{-\alpha})\).
This permits the sign of a frequency to be absorbed before the
position is chosen. Put
\[
 W=\frac1n\sum_{i+j<n}z_{i,j}(a_{i,j}),\qquad
 v=\E W^2=\frac1{n^2}\sum_{i+j<n}\E z_{i,j}(U)^2 ,
\]
where \(U\) is uniform on \(G\). The last identity uses pairwise
independence. For a single weight \(z:G\to\R\) write
\(\widetilde z=z-\E z(U)\), \(\sigma(z)^2=\E\widetilde z(U)^2\).
If all cell weights equal \(\widetilde z\), we can take
\(H=\sigma(z)\) by Parseval and Cauchy--Schwarz, and
\(v=T_n\sigma(z)^2/n^2\).

\subsection{Cumulants with an optional extra character}

For bounded complex random variables we use the joint cumulant
\[
 \kappa(Z_1,\ldots,Z_a)=
 \sum_{\mathcal P}(-1)^{|\mathcal P|-1}(|\mathcal P|-1)!
       \prod_{A\in\mathcal P}\E\prod_{j\in A} Z_j ,
\]
where the sum runs over the set partitions of \(\{1,\ldots,a\}\).
This is the coefficient of \(t_1\cdots t_a\) in the formal series
\(\log\E\exp(\sum_j t_j Z_j)\), by expansion of the logarithm.
In particular it is multilinear. If the moments of all subsets
factor across a fixed nontrivial split of the index set, the
cumulant is zero. Indeed, modulo the terms divisible by some
\(t_j^2\), the expectation factors and its logarithm is a sum of
two series on disjoint variables.

\begin{lemma}\label{lem:cumulants}
Suppose \(n\ge m^{24}\). Let \(\kappa\) be either the cumulant of
\(k\) copies of \(W\) for \(k\ge3\), or the joint cumulant of
a nontrivial complex character \(B\) of the boundary vector
and \(k\) copies of \(W\) for \(k\ge1\). Then
\begin{equation}\label{eq:sharpkappa}
 \frac{|\kappa|}{k!}
 \le\big(2^{32}m^{3/2}k^5 H \log(2n)\, n^{-1/3}\big)^k .
\end{equation}
\end{lemma}
\begin{proof}
Expand each copy of \(W\) in characters at its cells. The frequencies
are nonzero. We may use the majorant in~\eqref{eq:majorant}
before choosing the positions of the cells. Consider a tuple of \(k\) cells and their characters,
possibly with \(B\) as an additional argument. Its moments are zero
or one. They are one exactly when the character polynomials sum to
zero. For a nonzero cumulant the full sum of polynomials must be
zero, by the partition formula.

Group the \(k\) occurrences by distinct cell. For each such cell let
\(\alpha_j\) be the sum of the frequencies there, with the sign
from \(X-1\) absorbed. Write \(a\) for the number of cells with
\(\alpha_j\ne0\) and \(b\) for the number with \(\alpha_j=0\).
Thus \(a+2b\le k\). If all occurrences are at a single cell and
there is no extra argument, there are at most \(n^2\le n^{2k/3}\)
choices since \(k\ge3\). We may exclude this case.

For each of the \(b\) cells there is a vanishing subset of arguments
whose total frequency at that cell is nonzero. Otherwise every
vanishing subset splits into a vanishing part at the cell and a
vanishing part outside it. Conversely two such parts have vanishing
sum. Thus all subset moments factor across this split, contradicting
the nonzero cumulant. The complement of the cell is nonempty, since
it includes the extra argument when one is present.

Choose one such subset for each of the \(b\) cells. Independently
include or omit each of these relations with probability \(1/2\)
and add the included relations. At each of the \(b\) cells the new
coefficient \(\beta_j\) is nonzero with probability at least \(1/2\).
Indeed the two choices for its own relation give different values.
Hence some sum has nonzero coefficient at \(b'\ge b/2\) of these
cells. For \(b=0\) use the empty sum.

Use the original relation and this second one together, with
coefficients \((\alpha_j,\beta_j)\) in
\(\widehat G\times\widehat G\). When \(B\) is present, move its
polynomial and its multiple to the right hand sides. There are
at most \(m\) choices for that multiple. The new coefficients
\(\beta_j\) have at most \(m^{a+b}\) choices altogether. No list of
subsets needs to be specified. Proposition~\ref{prop:relations}
applies to the \(a+b'\) cells with nonzero coefficient pairs.
The other \(b-b'\) cells are free. The exponent of \(n\) in the
resulting bound is at most
\[
 \tfrac23(a+b')+2(b-b')\le\tfrac23 a+\tfrac43 b
 \le\tfrac23 k .
\]

Put \(u=a+b,\ t=a+b'\). For a fixed set of first occurrences
there are at most \(k^{k-u}\) choices of the grouping. There are
at most \(2^k\) such sets in all. By~\eqref{eq:relationbound},
the power of \(k\) from the grouping and the relation count is
at most \(k^{k-u+5t}\le k^{5k}\). We have \(\rho=1\) in Proposition~\ref{prop:relations}.
The auxiliary coefficients, including the optional multiple of
\(B\), cost at most \(m^k\). Indeed if \(b=0\) no choices are
needed, and otherwise \(a+b+1\le a+2b\le k\).
These bounds also cover the single-cell case set aside earlier.

For the cumulant of the characters themselves the partition
formula, including the optional extra argument, costs at most
\[
 \sum_{j=1}^{k+1}\frac{j^{k+1}}{j!}(j-1)!
 \le(k+1)^{k+1}\le(4k)^k .
\]
Use \(k!\ge(k/4)^k\), sum the absolute Fourier coefficients and
divide by \(n^k\). The resulting bound for \(|\kappa|/k!\) is
\[
 2^k 16^k m^k k^{5k}
 \big(2^{27}\log(2n)n^{2/3}\big)^k
 \big(\sqrt m\,H/n\big)^k ,
\]
as in~\eqref{eq:sharpkappa}. 
\end{proof}

\subsection{A relative Gaussian estimate}

In what follows assume \(n\ge B(m)\) and put
\begin{equation}\label{eq:parameters}
 L=n^{1/24},\quad M=m\log n,\quad R=2^{24}M,\quad
 r=\sqrt{2^{11}M},\quad J=2\lceil 2^{12}M+4\rceil .
\end{equation}
In particular \(L\ge2^{24}m\ge2^{25}\).
Writing \(T=L/2^{25}\) gives
\[
 \log n=24\log L\le2^9 T^{1/16},\qquad
 R\le L^{3/2},\qquad
 J\le 2^{14}M,\qquad J^5\le2^{66}M^5 .
\]
For the first inequality, \((\log L)L^{-1/16}\) is decreasing
for \(L\ge2^{25}\). For the last, use \(J\le2^{13}M+10\)
and \(M\ge1\). The cutoff leaves \(2r^2+3\le J/2\).

\begin{proposition}\label{prop:central}
Let \(B\) be any character of the independent boundary variables,
possibly the constant one. If \(H\le R\) and \(v\le r^2\), then
\[
 \left|\E(B e^{\mathrm i W})-(\E B)e^{-v/2}\right|
 \le 4L^{-4} e^{-v/2}+n^{-16m},\qquad
 \|W\|_J\le J .
\]
\end{proposition}
\begin{proof}
Let \(a_k\) denote the expression in parentheses
in~\eqref{eq:sharpkappa}, with \(H=R\). For \(1\le k\le J\),
\[
 a_k\le 2^{123}m^{15/2}(\log n)^7 L^{-8}
       \le2^{-4}L^{-1/16}.
\]
Indeed \(32+24+1+66=123\), using \(\log(2n)\le2\log n\).
Substitution of \(m\le2^{-24}L\) and the bound for \(\log n\)
gives \(2^{123+63-180}L^{-1/2}T^{7/16}\le2^{-4}L^{-1/16}\).
For small \(k\), keep the factor \(k^5\) instead. Then
\[
 a_k\le 2^{57} k^5m^{5/2}(\log n)^2L^{-8},\qquad
 a_1\le 2^{-4}L^{-4},\qquad
 a_k\le 2^{-4}L^{-2}\quad(2\le k\le64).
\]
Here \(2^{57+18-60}L^{-11/2}T^{1/8}\) bounds the coefficient
of \(k^5\), and \(64^5=2^{30}\). Summing the geometric bounds
for \(k=1\), \(2\le k\le64\) and \(k\ge65\) gives
\[
 \sum_{k=1}^J a_k^k\le L^{-4},\qquad
 \sum_{k=1}^J(2a_k)^k\le1 .
\]

Write \(\kappa_j\) for the \(j\)-th cumulant of \(W\) and set
\[
 F(t)=\exp\left(vt^2/2+\sum_{j=3}^J\kappa_j t^j/j!\right).
\]
For \(B=1\) set \(D(t)=1\). For nontrivial \(B\) put
\[
 D(t)=\sum_{j=1}^J
 \kappa(B,\underbrace{W,\ldots,W}_{j})\,t^j/j! .
\]
The coefficients of \(F(t)D(t)\) through degree \(J\) are
\(\E(BW^j)/j!\). For \(B=1\) this is the formal exponential
identity for cumulants. In the other case take the derivative in
\(s\) at zero of the identity
\(\E e^{tW+sB}=\exp(\log\E e^{tW+sB})\), using \(\E B=0\).

By Lemma~\ref{lem:cumulants} the sum of the absolute coefficients
of \(F\) weighted by \(2^j\) is at most \(\exp(2v+1)\). The analogous
sum for \(D\) is at most one, by the same bounds.
In particular, as \(J\) is even,
\[
 \E|W|^J/J!=[t^J]F(t)\le 2^{-J}e^{2v+1}.
\]
This gives \(\|W\|_J\le J\), since \(2v+1\le J/2\).
The Taylor remainder of \(e^{\mathrm i W}\) after degree \(J-1\)
is bounded by \(|W|^J/J!\), so its expected modulus is at most
\(2^{-J}e^{2v+1}\). The tail of \(FD\) at \(\mathrm i\) from
degree \(J\) onwards has the same bound by the weighted sums above.
Thus
\[
 |\E(B e^{\mathrm i W})-F(\mathrm i)D(\mathrm i)|
 \le 2^{1-J} e^{2v+1}\le n^{-16m}.
\]
The terms of degree at least three in the exponent at \(\mathrm i\)
have total modulus at most \(L^{-4}\), so \(F(\mathrm i)\)
differs from \(e^{-v/2}\) by at most \(2L^{-4} e^{-v/2}\).
For nontrivial \(B\) we also have \(|D(\mathrm i)|\le L^{-4}\).
This proves the estimate.
\end{proof}
\subsection{The effect of a prescribed prefix}\label{sec:prefix-moments}

Now let \(n\ge B_{\rm pre}(m)\), \(0\le l\le n/R^{24}\).
Set \(A_*=n^{1/192}\ge2^{24}m\). We have
\[
 \log n\le 2^{10} A_*^{1/8},\qquad R\le A_*^{13/8}.
\]
Use \(\log x\le(8/\mathrm e)x^{1/8}\) with \(x=A_*\) and
\(2^{10}\le A_*^{1/2}\) for these bounds. In particular
\(n^{3/4}\le n/R^{24}\). Conditioning on the first \(l\) letters is
the same as fixing the first \(l\) boundary variables. Write
\(\E_l\) for conditional expectation. Decompose \(W=W_0+W_1+w\)
using, respectively, the three sets of cells
\[
 i\ge l,\qquad i<l\le i+j,\qquad i+j<l.
\]
The last sum \(w\) is constant. Each cell of the first two sums is
uniform since its right endpoint is free. Assume that
\eqref{eq:majorant} holds with \(H\le R\) and that
\(v_0=\E_l W_0^2\le r^2\). Write
\[
 V=W_0+W_1,\qquad \lambda=\sqrt{l/n},\qquad
 \xi=\begin{cases}
 A_*^{-5/2},&l\le n^{3/4},\\
 R^{-1},&l>n^{3/4}.
 \end{cases}
\]

\begin{lemma}\label{lem:mixed}
In the conditional law, let \(B\) be a nontrivial character of
the free boundary variables. For \(3\le t\le J\)
one has
\[
 |\kappa_t(V)|/t!\le \xi^t.
\]
The same bound holds for
\(\left|\kappa(B,V,\ldots,V)\right|/t!\), with \(t\) copies of \(V\),
for \(1\le t\le J\).
\end{lemma}
\begin{proof}
Expand by multilinearity. Write \(a+k=t\) and let \(U_{a,k}\)
be the cumulant using \(a\) copies of \(W_0\), \(k\) copies of
\(W_1\), and the extra argument if present. First suppose \(k<t/5\).
We claim
\begin{equation}\label{eq:mixcount}
 |U_{a,k}|/t!\le
 \big(2^{32}m^{3/2}t^5 R\log(2n)\big)^t n^{-a/3}l^k .
\end{equation}
Choose the \(k\) crossing cells in at most \((nl)^k\) ways. A
character on such a cell is a constant of modulus one times a
character on the free variables. Its polynomial is obtained by
deleting all terms of degree less than \(l\). The \(a\) cells
entirely on the free boundary have unchanged polynomials.

Apply the proof of Lemma~\ref{lem:cumulants} to these \(a\) cells.
Move the \(k\) crossing polynomials and the possible extra argument
to the right in both relations. The subset argument still applies
because the split is of the full list of arguments. Constant phase
factors can be taken outside the cumulant by multilinearity. With
no canceled free cell we need no second relation. Otherwise there
are at most \(a-1\) distinct free cells. Their new coefficients
and the multiples of the moved polynomials, including a possible
extra argument, cost at most \(m^{a-1+k+1}=m^t\) choices. The
relation estimate has \(\rho=1\). The choices of free
positions cost the power \(n^{2a/3}\) as before, including the
single-cell case with no other argument. With the common Fourier
majorant and the normalization \(n^{-t}\) this gives~\eqref{eq:mixcount}.
Since \(-a/3+k\le-t/15\) and \(l\le n\), it follows that
\[
 \left(|U_{a,k}|/t!\right)^{1/t}
 \le 2^{123}m^{15/2}(\log n)^7 n^{-1/15}
 \le A_*^{-7/2}.
\]
Use \(J^5\le2^{66}M^5\) as in Proposition~\ref{prop:central}.
The last inequality follows from \(2^{123+70-180}=2^{13}\),
\(15/2+7/8-192/15=-177/40\) and \(A_*\ge2^{25}\).

For \(k\ge t/5\) we need the moment bounds
\begin{equation}\label{eq:momentbounds}
 \|W_0\|_J\le J\le R/32,\qquad
 \|W_1\|_J\le12J\sqrt m\,R\lambda\le R^{5/2}\lambda .
\end{equation}
For \(W_0\) put zero weights on all other cells and use the
unconditional law. The result has exactly the conditional law of
\(W_0\), so Proposition~\ref{prop:central} applies.

For \(W_1\) group the crossing cells by their right endpoint \(e\)
and denote the sum in one such group before normalization by \(D_e\).
There are \(l\) cells for each \(e=l,\ldots,n-1\). Each \(D_e\)
is a martingale difference in order of increasing \(e\), by the unit
coefficient of \(y_e\). We need independence within short segments
of a group. Put \(d'=e-l+1\). On the free variables
\(y_e,y_{e-1},\ldots,y_l\) the coefficient vectors are those of
\[
 (1-X)^{e-i}\pmod {X^{d'}}\qquad(0\le i<l).
\]
Any \(b\le d'\) consecutive vectors give independent uniform
entries. Indeed, reverse their order and factor out the common
lowest power of \(1-X\), which acts invertibly by convolution
modulo \(X^{d'}\). The remaining polynomials of degrees
\(0,\ldots,b-1\) are triangular with diagonal entries \(\pm1\).
This argument works on \(G\) and is unaffected by constant terms.

Each weight is bounded by \(R_1=\sqrt m\,R\) by Fourier inversion.
A sum \(D\) of \(b\) such independent centered terms satisfies
\(\|D\|_J\le4R_1\sqrt{bJ}\). To see this, convexity gives
\(\E_l e^{zD}\le \cosh(2R_1 z)^b\le e^{2bR_1^2 z^2}\) for real \(z\).
Average the estimates for \(z=\pm\sqrt J/(2R_1\sqrt b)\) and
retain the term of degree \(J\) in the hyperbolic cosine.
For \(l>0\) take one segment if \(d'\ge l\) and at most
\(2l/d'\) segments otherwise. Thus
\[
 \sum_e\|D_e\|_J^2\le
 64R_1^2 J\big(nl+l^2(1+\log n)\big)\le128 R_1^2 J nl.
\]
For \(l=0\) this holds trivially.

For completeness, adjoining a martingale difference \(D\) to a
previous partial sum \(A\) gives
\[
 \|A+D\|_J^2\le\|A\|_J^2+(J-1)\|D\|_J^2.
\]
Indeed the first derivative of \(g(z)=\|A+zD\|_J^2\) at zero
vanishes. Differentiation and H\"older's inequality give
\[
 g''(z)\le2(J-1)\|A+zD\|_J^{2-J}
             \E_l(|A+zD|^{J-2}D^2)
 \le 2(J-1)\|D\|_J^2
\]
where the norm is nonzero. If the norm ever vanishes, \(g\) is
a quadratic and the bound is immediate. Integration proves the
claim. Apply it successively and divide the final norm by \(n\)
to obtain the second bound in~\eqref{eq:momentbounds}.

For \(q=t\) or \(t+1\) arguments, the sum of the absolute weights
in the partition formula is at most
\(\sum_{j=1}^q j^{q-1}\le q^q\le(4t)^t\), by ordering the blocks.
H\"older's inequality on each product of moments, with
\(|B|=1\) when present, gives for \(k\ge t/5\)
\[
 \frac{|U_{a,k}|}{t!}
 \le 16^t (R/32)^{t-k}(R^{5/2}\lambda)^k.
\]
Here \(32R^{3/2}\lambda\le1\). Summing with the binomial
coefficients, the \(t\)-th root of the resulting bound in this
range is at most
\[
 32(R/32)^{4/5}(R^{5/2}\lambda)^{1/5}
 =2R^{13/10}\lambda^{1/5}\le\xi/2.
\]
Indeed in the short range \(\lambda\le A_*^{-24}\) gives at most
\(2 A_*^{169/80-24/5}\le A_*^{-5/2}/2\). In the full range use
\(\lambda\le R^{-12}\), giving \(2R^{-11/10}\le R^{-1}/2\).
For \(k<t/5\) the corresponding root is at most
\(2A_*^{-7/2}\le\xi/2\). This proves the lemma.
\end{proof}

\begin{proposition}\label{prop:prefixcentral}
For any character \(B\) of the free variables we have
\[
 \left|\E_l(B e^{\mathrm i V})-(\E_l B)e^{-v_0/2}\right|
 \le 8\xi e^{-v_0/2}+n^{-16m}.
\]
\end{proposition}
\begin{proof}
Write \(v_l=\E_l V^2\). By~\eqref{eq:momentbounds},
\[
 |v_l-v_0|\le 2r R^{5/2}\lambda+R^5\lambda^2
 \le 3R^4\lambda\le\xi .
\]
For the last step use \(\lambda\le A_*^{-24}\) in the short
range and \(\lambda\le R^{-12}\) in the full range.
Repeat the series argument of Proposition~\ref{prop:central} for
\(V\). The higher terms of the exponent weighted at two are bounded
by \(\sum_{j\ge3}(2\xi)^j<1\), and for nontrivial \(B\) the weighted
sum for \(D\) is at most \(\sum_{j\ge1}(2\xi)^j<1\). The Taylor
and series remainders together are at most
\(2^{1-J}e^{2v_l+1}\le n^{-16m}\), since \(v_l\le r^2+1\).
At \(\mathrm i\) the higher terms in the exponent are bounded by
\(2\xi^3\). Combining this with the variance estimate and using
\(|D(\mathrm i)|\le 2\xi\) for nontrivial \(B\) gives the result.
\end{proof}
\section{Bounds Away from Group Characters}\label{sec:bounds}

We control the complement of~\eqref{eq:regions}, including
neighborhoods of quadratic phases, where the second difference is
nearly constant. Use \(\Phi\) of Section~\ref{sec:statement} and
the parameters in~\eqref{eq:parameters}. Throughout this section
either \(l=0,\ n\ge B(m)\), or
\(0\le l\le n/R^{24},\ n\ge B_{\rm pre}(m)\).

Write \(|\theta|_{\mathbb T}\) for distance to zero on the circle
and \(\delta_c F(x)=F(x+c)-F(x)\). Define
\[
 \tau_c=\max_{x,a,b}|\delta_a\delta_b\delta_cf(x)|_{\mathbb T},
 \qquad \tau=\max_c\tau_c .
\]

\subsection{Averaging over boundary changes}

Take any random sequence \(g^*\in G^\Z\) independent of \(y\) and
zero on \(0,\ldots,l-1\). Let \(g\) be the difference of two
independent draws. Translating \(y\) by either draw preserves its
conditional law. Cauchy--Schwarz after averaging over the translations
gives
\begin{align}
 |\Phi(f)|^2&\le \E_g|\E_l e^{\mathrm i Z(y,g)}|,\label{eq:cauchy}\\
 Z(y,g)&=\sum_{i+j<n}
       \delta_{(\Delta^jg)_i} f((\Delta^jy)_i).\nonumber
\end{align}
Indeed, expand the squared modulus of the inner translation average,
then translate \(y\) by the second draw. We use sequences of the form
\begin{equation}\label{eq:translations}
 g_i^*=\sum_{j=l}^u\binom ij c_j,\qquad c_j\in G .
\end{equation}
Binomial coefficients for negative \(i\) have their polynomial
values. Pascal's identity gives \(\Delta\binom ij=\binom i{j-1}\),
so \(\Delta^{u+1}g=0\). Only intervals of order at most \(u\)
can contribute to \(Z\).

\subsection{A product of operators}

Fix \(g\) with \(\Delta^{u+1}g=0\), \(1\le 2u\le n-l\). Take
\(2u\) consecutive free coordinates starting at \(t\), written as
\(X_0,\ldots,X_{u-1},Y_0,\ldots,Y_{u-1}\) in this order. Condition
on all other coordinates. Partition the indices \(0,\ldots,u-1\)
into consecutive blocks. For a block \(A\), collect the phases from
the intervals running from \(X_r\) to \(Y_s\) with \(r,s\in A\),
\(s\le r\). Denote their sum by \(Z_A\). These are exactly the
terms meeting both \(X_A\) and \(Y_A\). Indeed an interval from
\(X_r\) to \(Y_s\) has order \(u+s-r\), and an interval crossing
the middle cannot extend beyond the \(2u\) coordinates.

With the \(X\)'s after \(A\) and the \(Y\)'s before \(A\) fixed,
let \(K_A\) be the operator on functions, with uniform \(L^2\) norms,
given by
\[
 (K_A v)(Y_A)=\E_{X_A} e^{\mathrm i Z_A(X_A,Y_A)}v(X_A).
\]
Its norm is at most one. In estimates of that norm all fixed
coordinates may be arbitrary.

\begin{lemma}\label{lem:convolution}
If \(\|K_A\|\le b_A\) uniformly in the fixed coordinates, then
\[
 |\E_l e^{\mathrm i Z(y,g)}|\le\prod_A b_A .
\]
For singleton blocks one may take
\[
 b_A=\beta(c)=\max_{\chi\in\widehat G}
  \left|\frac1m\sum_{x\in G} e^{\mathrm i(\delta_cf(x)-\chi(x))}\right|,
 \qquad c=(\Delta^u g)_t .
\]
\end{lemma}
\begin{proof}
Begin with the constant one on the \(X\)'s. In increasing block
order apply \(K_A\), replacing the variables \(X_A\) by \(Y_A\).
This acts separately for each choice of the other variables currently
present, with the given norm bound. Each remaining exponential
factor can be inserted as multiplication of norm one between two
steps, or before the first or after the last. In fact each such
interval has all its \(Y\)-blocks strictly before all its
\(X\)-blocks, so its variables coexist at some step. Expanding the
product and finally averaging over the \(Y\)'s gives exactly
the required conditional average. Taking norms and then averaging
the other coordinates proves the claim.

For \(A=\{r\}\) the only kernel factor is
\[
 e^{\mathrm i\delta_cf((-1)^u X_r+Y_r+w_r)}
\]
with \(w_r\) fixed. This is convolution up to reflection and
translation, and the character basis gives the stated norm.
\end{proof}

\subsection{Small third differences}

We use a simple observation about approximate additivity. Suppose
\(F:G\to\mathbb T\) satisfies \(F(0)=0\) and
\[
 \max_{a,b}|F(a+b)-F(a)-F(b)|_{\mathbb T}\le v<1/m.
\]
Then \(F\) is within \(v\) in maximum distance of a character.
Indeed \(|mF(a)|_{\mathbb T}\le (m-1)v\) by repeated addition.
Round each \(F(a)\) to the nearest multiple of \(2\pi/m\).
The defect of the resulting function is at most \(4v<2\pi/m\),
so it vanishes.

If \(\tau<1/m\), apply this observation to
\(\delta_c f(x)-\delta_c f(0)\). The rounded value \(P(x,c)\)
is additive in \(x\), and by symmetry also in \(c\). We have
\begin{equation}\label{eq:round}
 \delta_cf(x)=f(c)+P(x,c)+e_c(x)\pmod{2\pi},
 \qquad e_c(x)\in\R,\qquad |e_c(x)|\le\tau .
\end{equation}
We record a useful real form of the error. The identity
\[
 e_{a+b}(x)=e_a(x)+e_b(x+a)-e_b(a)
\]
follows first modulo \(2\pi\) by biadditivity and then in \(\R\)
since \(4\tau<2\pi\). Average over \(b\), writing
\(h_0(x)=-\E_b e_b(x)\). Then \(h_0(0)=0\) and
\begin{equation}\label{eq:variance}
 e_c(x)=h_0(x+c)-h_0(x)-h_0(c),\quad
 \eta_c=\sigma(e_c),\quad \eta=\max_c\eta_c\le\tau.
\end{equation}
In particular, averaging the squared centered differences over
\(c\) gives \(\E_c\eta_c^2=2\sigma(h_0)^2\).
Also \(\eta_{a+b}\le\eta_a+\eta_b\), so at least half of the
elements \(c\) have \(\eta_c\ge\eta/2\). Pair each \(c\) with
\(\gamma-c\) for a maximizer \(\gamma\).

\begin{lemma}\label{lem:operator}
Let \(A\) have size \(q\ge m\), with \(\tau<1/m\) and
\(q\eta\le1/256\). Suppose at least \(q^2/16\) of its intervals
from \(X_r\) to \(Y_s\) have shifts
\(c=(\Delta^{u+s-r}g)_{t+r}\) with \(\eta_c\ge\eta/2\).
Then uniformly in the other coordinates,
\[
 \|K_A\|\le \exp(-q^2\eta^2/256).
\]
\end{lemma}
\begin{proof}
Remove the constants and linear characters in~\eqref{eq:round}.
Their exponentials are products of a function of \(X_A\) and a
function of \(Y_A\), both of modulus one, so this preserves the
norm. Center each error and let \(V\) be the sum of the resulting
real functions of the entries. Each summand has conditional mean
zero given either \(X_A\) or \(Y_A\), by the unit coefficient of
the opposite endpoint. Two distinct intervals give independent
entries, since their endpoints are free and one endpoint is outside
the other interval. Consequently
\[
 \E V^2\ge q^2\eta^2/64,\qquad \E V^4\le 64 q^4\eta^4 .
\]
For the fourth moment, each centered error is bounded by
\(\sqrt m\,\eta\), with variance at most \(\eta^2\) and fourth
moment at most \(m\eta^4\). For each of the \(q\) possible starts
the right endpoints are distinct and free, giving independence
within the row. Thus each row sum has fourth moment at most
\((mq+3q^2)\eta^4\le4q^2\eta^4\). Reveal all \(Y_A\) and then
the \(X_A\) in reverse order. Apply the martingale inequality
in the proof of Lemma~\ref{lem:fourth} to these \(q\) row sums.
Fixing coordinates outside the block changes only constants.

Use independent copies \(X',Y'\) of the two blocks, abbreviating
\(X_A,Y_A\) by \(X,Y\). Put
\[
 W=V(X,Y)-V(X',Y)-V(X,Y')+V(X',Y').
\]
The conditional means give \(\E W^2=4\E V^2\), and
\(\E W^4\le4^4\E V^4\le 2^{14}q^4\eta^4\).
The sum of the fourth powers of the singular values bounds the
fourth power of the largest one. Expanding that sum gives
\[
 \|K_A\|^4\le\operatorname{tr}((K_A^* K_A)^2)=\E\cos W
 \le1-\tfrac12\E W^2+\tfrac1{24}\E W^4
 \le1-\frac{q^2\eta^2}{64}.
\]
Here the trace uses the normalized averaging operator above.
Taking fourth roots proves the bound.
\end{proof}

\subsection{From individual entries to bands of rows}

\begin{proposition}\label{cor:far}
Outside the union of the ellipsoids in~\eqref{eq:regions},
\(|\Phi(f)|\le n^{-4m}\).
\end{proposition}
\begin{proof}
Put \(\tau_0=2/(\sqrt m R)\). We estimate~\eqref{eq:cauchy}
using different distributions on translations. We use
\(n\ge2^{20}m^2R^3\), which follows from \(n=L^{24}\) and
\(R\le L^{3/2}\).

\smallskip
\noindent\textit{Case 1.}\quad \(\tau\ge\tau_0\).
Choose \(\gamma\) with \(\tau_\gamma=\tau\). In~\eqref{eq:translations}
take coefficients that are independent uniform choices of zero or
\(\gamma\) for \(\lceil n/8\rceil\le j\le\lfloor n/4\rfloor\),
zero elsewhere. Except when the two bit strings coincide, let \(u\)
denote the highest index at which they differ. Then
\(\Delta^u g\equiv\pm\gamma\) and \(\Delta^{u+1}g=0\).
The probability of coincidence is at most \(2^{-n/9}\).

We have \(\beta(-\gamma)=\beta(\gamma)\) by translation and
conjugation, and
\[
 1-\beta(\gamma)\ge\tau^2/(100m).
\]
In fact, for a maximizing \(\chi\) and suitable constant angle
\(a\), the mean squared chordal distance between
\(e^{\mathrm i\delta_\gamma f(x)}\) and
\(e^{\mathrm i(a+\chi(x))}\) is \(2(1-\beta(\gamma))\).
The maximum angular distance is therefore at most
\((\pi/2)\sqrt{2m(1-\beta(\gamma))}\).
Taking a second difference multiplies this by at most four and
kills the affine function. This proves the inequality.
Use the singleton case of Lemma~\ref{lem:convolution} and take
square roots in~\eqref{eq:cauchy}. We obtain
\[
 |\Phi(f)|\le \exp(-n\tau_0^2/(1600m))+2^{-n/18}\le n^{-4m},
\]
using the preceding lower bound on \(n\).

For the remaining cases \(\tau<\tau_0<1/m\), so
\eqref{eq:round} and~\eqref{eq:variance} apply.

\smallskip
\noindent\textit{Case 2.}\quad \(\eta\ge R/(2n)\).
Take \(u=\lfloor n/3\rfloor\) and independent uniform
coefficients in \(G\) for \(l\le j\le u\) in~\eqref{eq:translations}.
The difference has the same distribution. Use consecutive blocks
of size
\[
 q=\left\lfloor\frac1{256\eta}\right\rfloor ,
 \qquad 1024m\log n\le q\le n/16 .
\]
There are at least \(n/(4q)\) full blocks, and a possible final
short block may be bounded by one. Note that \(u-q\ge l\).

For each fixed \(r\) in a full block the shifts
\((\Delta^{u+s-r}g)_{t+r}\), for \(s\le r\) in the same block,
are independent and uniform. Indeed the shift of order \(j\)
is the coefficient of index \(j\) plus a linear combination of
coefficients of higher indices, by Pascal's identity. All indices
in question lie between \(l\) and \(u\). For each \(r\) in the
last \(\lceil q/2\rceil\) positions there are at least \(q/2\)
such shifts. Each has probability at least \(1/2\) of satisfying
\(\eta_c\ge\eta/2\). The probability that fewer than a quarter
satisfy it is at most \(e^{-q/32}\). Indeed, for \(b\ge q/2\)
independent trials and \(N\) successes, Markov's inequality gives
\[
 \Pr(N<b/4)\le e^{b/8}\E e^{-N/2}
 \le\exp\big(b/8-b(1-e^{-1/2})/2\big)\le e^{-b/16}.
\]
A union bound over \(r\) shows that all full blocks have at least
\(q^2/16\) good intervals except on an event of probability at most
\(ne^{-q/32}\). Apply Lemmas~\ref{lem:convolution} and~\ref{lem:operator}
on the good event. By~\eqref{eq:cauchy},
\begin{align*}
 |\Phi(f)|&\le
 \exp\left(-\frac{nq\eta^2}{2048}\right)+\sqrt n\,e^{-q/64}\\
 &\le \exp\left(-\frac{n\eta}{2^{20}}\right)+n^{-10m}
 \le n^{-4m},
\end{align*}
since \(q\ge1/(512\eta)\) and \(n\eta\ge2^{23}M\).

\smallskip
\noindent\textit{Case 3.}\quad \(r/n\le\eta<R/(2n)\).
A band of rows suffices here. Set
\[
 b=\left\lfloor\frac{2^{9}M}{n\eta^2}\right\rfloor,\qquad
 \frac n{2^{38}M}\le b\le n/4,\qquad
 b\ge\max(2l,2048M).
\]
Use~\eqref{eq:translations} with \(u=b-1\) and independent uniform
coefficients for \(l\le j<b\). For any fixed start \(i\) the
shifts \(c_{i,j}=(\Delta^j g)_i\), \(l\le j<b\), are independent
and uniform by the triangular argument in Case 2. Take the first
\(\lceil n/2\rceil\) starts \(i\ge l\). All orders \(j<b\) occur
there since \(l+b\le n/2\). Here we use the mean square of the
shift. By~\eqref{eq:variance}, \(\eta\le 2\sigma(h_0)\) by the
triangle inequality, and \(\E_c\eta_c^2=2\sigma(h_0)^2\).
Hence \(X=\eta_c^2/\eta^2\in[0,1]\) has mean at least \(1/2\)
for uniform \(c\). By convexity,
\[
 \E e^{-X/2}\le 1-(1-e^{-1/2})\E X
                 \le\exp(-(1-e^{-1/2})/2).
\]
The same exponential estimate as in Case~2 now applies to the
sum of \(b-l\) independent copies of \(X\). Except with probability
at most \(ne^{-b/32}\), every one of the chosen starts satisfies
\[
 \sum_{j=l}^{b-1}\eta_{c_{i,j}}^2\ge(b-l)\eta^2/4
                                   \ge b\eta^2/8 .
\]

For fixed shifts, decompose the phase in~\eqref{eq:cauchy}
using~\eqref{eq:round}. Apart from a constant and a character
of the free variables, its exponential is that of the normalized
sum with weights
\[
 z_{i,j}=n\widetilde e_{c_{i,j}}\quad (j<b),\qquad
 z_{i,j}=0\quad(j\ge b).
\]
Here \(\widetilde e_c=e_c-\E e_c(U)\). A single majorant is
\(b_\alpha=2n|\widehat h_0(\alpha)|\), by~\eqref{eq:variance}.
Its sum over nonzero frequencies is at most
\(2n\sqrt m\,\sigma(h_0)\le\sqrt m R\). Thus~\eqref{eq:majorant}
holds with \(H=R\), even though the shifts vary over the band.
The cells with \(i\ge l\) have independent uniform values in
pairs. On the good event their sum after normalization has variance
\[
 31 M\le nb\eta^2/16
 \le v_0=\sum_{\substack{i\ge l,\ j<b\\i+j<n}}\eta_{c_{i,j}}^2
 \le nb\eta^2\le 2^{9}M .
\]
Here \(nb\eta^2\ge2^9 M-n\eta^2\) and \(n\eta^2<1\).
For \(l=0\) apply Proposition~\ref{prop:central}. Otherwise apply
Proposition~\ref{prop:prefixcentral}, absorbing the fixed triangle
into the constant phase. The inner expectation in~\eqref{eq:cauchy}
has modulus at most \(2e^{-31M/2}+n^{-16m}\) on the good event.
Adding the exceptional probability and taking a square root gives
the required bound.

\smallskip
\noindent\textit{Case 4.}\quad \(\eta<r/n\).
If \(P=0\), equations~\eqref{eq:round} and~\eqref{eq:variance}
show that \(f-h_0\) is a character. Since
\(n\sigma(h_0)\le n\eta/\sqrt2<r\), this would put \(f\) inside
its ellipsoid. Thus for some \(\gamma\in G\) the character
\(\chi=P(\,\cdot\,,\gamma)\) is nontrivial.

Set \(h=\lceil2l+256m\log n\rceil\le n/R^{12}\), using
\(n=L^{24}\ge R^{16}\) and \(l\le n/R^{24}\).
Use independent uniform choices of zero or \(\gamma\) at indices
\(\lceil h/2\rceil\le j<h\), zero elsewhere. Except on the
coincidence event of probability \(2^{-\lfloor h/2\rfloor}\),
write \(g_i=d_i\gamma\) using the integer sequence given by the
differences of the binomial sums with bit coefficients. At the
highest differing index \(u\) we have
\[
 \Delta^u d\equiv\pm1,\qquad \Delta^{u+1}d=0 .
\]
Only intervals of order less than \(h\) can contribute.

Use \(\lfloor(n-l)/(4h)\rfloor\ge n/(8h)\) disjoint intervals
of \(4h\) consecutive free coordinates, each with a middle core
of \(2h\) coordinates and two buffers of length \(h\). A term
meeting a core lies entirely in the corresponding interval.
Let \(Z_I\) be the sum of all such terms for interval \(I\).
Conditioning on everything outside the cores and using independence
of the disjoint buffers gives
\[
 |\E_l e^{\mathrm i Z}|\le\prod_I b_I,\qquad
 b_I=\E_{\rm buffers}|\E_{\rm core} e^{\mathrm i Z_I}|.
\]

Apply~\eqref{eq:round} to \(Z_I\) with shifts
\((\Delta^j d)_i\gamma\). This gives a constant, a linear
character, and a sum \(E\) of errors. The coefficient of
\(\chi(y_s)\) at a core coordinate \(s\) in the linear part is
\(B_s\), where
\[
 B=\sum_{j=0}^{h-1}(S^{-1}-\operatorname{Id})^j\Delta^j d .
\]
Indeed all intervals of order \(j<h\) containing \(s\) occur,
with the coefficients in~\eqref{eq:diff}. Since
\(\Delta^u B\equiv\pm1\), on any \(u+1\) consecutive core
coordinates the characters \(B_s\chi\) cannot all vanish.
The linear part is therefore nontrivial on the core for every
choice of buffers.

Under the full interval law the errors from distinct cells are
pairwise independent, and there are at most \(4h^2\) of them.
Replace \(E\) by its unconditional interval mean. The resulting
exponential has zero core average. Hence
\[
 b_I\le\E |E-\E E|\le\sqrt{\operatorname{Var}E}
 \le2h\eta\le 2r/R^{12}\le e^{-1}.
\]
Using~\eqref{eq:cauchy} proves
\[
 |\Phi(f)|\le e^{-n/(16h)}+2^{-\lfloor h/2\rfloor/2}\le n^{-4m}.
\]
This exhausts the four cases.
\end{proof}
\section{Fourier Inversion and the Counting Formula}\label{sec:inversion}

\subsection{The lattice factor}

Let \(A=\sum_{i+j<n}a_{i,j}\in G\). The coefficient of \(x_r\)
in \(A\), for \(0\le r<n\), is
\begin{equation}\label{eq:total}
 b_r=\sum_{j=0}^r\sum_{i=r-j}^{n-1-j}\binom{i}{r-j}
 =\sum_{j=0}^r\binom{n-j}{r-j+1}=\binom{n+1}{r+1}-1 .
\end{equation}
These coefficients determine all characters that are constant on
the possible total sums.

\begin{lemma}\label{lem:sum}
For \(n\ge1\) the image of the map from the top row to \(A\)
is \(J_n\).
\end{lemma}
\begin{proof}
For \(n=1\) the coefficient is one. For \(n\ge2\), \(b_0=n\) and
\(b_1=T_n-1\), so the greatest common divisor of all \(b_r\) divides
two, by \(2b_1=n(n+1)-2\). It is two exactly when every binomial
coefficient in row \(n+1\) of Pascal's triangle is odd. Over
\(\mathbb F_2\), the polynomial \((1+X)^{n+1}\) is the product of
\(1+X^{2^u}\) over the set bits \(u\) of \(n+1\). Every degree
from 0 to \(n+1\) occurs exactly when the bits are consecutive
starting at zero. This is equivalent to \(n+2\) being a power of
two. Now use B\'ezout's identity.
\end{proof}

Write \(J_n^\perp\) for the characters vanishing on \(J_n\).
If \(\chi\in J_n^\perp\), then \(\Phi(f+\chi)=\Phi(f)\).
For every other \(\chi\), the variable \(\exp(\mathrm i\chi(A))\)
is a nontrivial character of the boundary variables. This remains
true up to a constant of modulus one when the first \(l\le n/2\)
letters are fixed. Indeed \(b_r=b_{n-1-r}\), so the free coefficients
still include every distinct coefficient in the full list.
The change between the remaining boundary variables and the free
letters is invertible and affine.

\subsection{Inversion on the central ellipsoids}

\begin{proof}[Proof of Theorem~\ref{thm:llt}]
If \(\sum_a c_a a\notin J_n\), Lemma~\ref{lem:sum} gives the
exact zero. Otherwise Fourier inversion gives
\[
 n^d\Pr_l(C=c)=\frac{n^d}{(2\pi)^d}
 \int_{\mathbb T^d} e^{-\mathrm i f\cdot c}\Phi(f)\,df .
\]
By Proposition~\ref{cor:far} the complement of the ellipsoids
in~\eqref{eq:regions} contributes at most \(n^{d-4m}\).

Write \(f=\chi+z/n\) on a central ellipsoid and set
\[
 B=e^{\mathrm i\chi(A)},\qquad
 V=\frac1n\sum_{\substack{i+j<n\\i+j\ge l}}\widetilde z(a_{i,j}).
\]
Every cell outside the fixed triangle is uniform since its right
endpoint is free. Thus the integrand on this ellipsoid is
\[
 e^{-\mathrm i\sum_a c_a\chi(a)} e^{-\mathrm i z\cdot x_l(c)}
         \E_l(B e^{\mathrm i V}).
\]
For the unconditional estimate take \(l=0\), \(L=n^{1/24}\)
and \(\xi=L^{-4}\). For the conditional estimate take
\(A_*=n^{1/192}\) and \(\xi=A_*^{-5/2}\) if \(l\le n^{3/4}\),
\(\xi=R^{-1}\) otherwise. The common weight \(\widetilde z\)
satisfies~\eqref{eq:majorant} with \(H=\sigma(z)\le r\)
by Parseval and Cauchy--Schwarz.

Writing \(\sigma=\sigma(z)\), we have
\[
 v_0=T_{n-l}\sigma^2/n^2\le r^2,\qquad
 |v_0/2-\sigma^2/4|\le r^2(l+1)/n\le\xi.
\]
For the last inequality use \(r\le R\le L^{3/2}\) when \(l=0\).
For \(l\le n^{3/4}\) in the conditional range use \(R\le A_*^{13/8}\),
and otherwise use \(l\le n/R^{24}\).
Propositions~\ref{prop:central} and~\ref{prop:prefixcentral} give
\[
 \left|\E_l(B e^{\mathrm i V})-(\E_l B)e^{-\sigma^2/4}\right|
 \le 16\xi e^{-\sigma^2/4}+n^{-16m}.
\]
The variable \(B\) is a character of the free boundary variables
up to a constant of modulus one. By Lemma~\ref{lem:sum} and
the symmetry of the coefficients,
\(\E_l B=\mathbf1_{\{\chi\in J_n^\perp\}}\).
The sum of the leading character factors is
\[
 \sum_{\chi\in J_n^\perp}\exp\left(-\mathrm i\sum_a c_a\chi(a)\right)
 =w_n(c)
\]
by orthogonality on \(G/J_n\).

The Fourier transform of the Gaussian gives
\[
 \frac{1}{(2\pi)^d}\int_{\R^d} e^{-\mathrm i z\cdot x}
       e^{-z^{\mathsf T}\Sigma z/4}\,dz=\gamma_m(x).
\]
The omitted integral over \(\sigma(z)>r\) is bounded by
\((2m)^d e^{-r^2/8}\) in absolute value. Indeed, extract half the
exponent and integrate the other half, giving the factor
\(2^{d/2}\gamma_m(0)\le(2m)^d\).

The normalization \(n^d\) cancels the Jacobian \(n^{-d}\).
Using \(\|z\|_\infty\le2\sqrt m\,r\) in the ellipsoids, the total
error after integration is at most
\[
 n^{d-4m}+16m\xi\gamma_m(0)
     +m(1+2\sqrt m\,r)^d n^{-16m}+m(2m)^d e^{-r^2/8}.
\]
Since \(1+2\sqrt m\,r\le n,\ 2m\le n,\ r^2/8=2^{8}m\log n\),
all terms other than the second sum to at most \(3n^{-2m}\).
Also \(\gamma_m(0)\ge1\) since \(\pi<4\). In the unconditional
range \(16m L^{-4}\le n^{-1/8}/2\). In the conditional range
\(16m\xi\le e_l/2\), using \(m\le n^{1/192}/2^{24}\) and
\(R=2^{24}m\log n\). This proves both claimed inequalities.
\end{proof}
\subsection{The low cumulants for a fixed group}\label{app:loworders}

To identify the first correction at balance, we refine the moment
bounds in Section~\ref{sec:cumulants} at fixed orders. Put
\(L_0=\log(2n)\). We first sharpen the count
in~\eqref{eq:relation} for fixed \(t\) and fixed coefficient
group. In each field step use \(Q=p\) and
\(\lceil\log_p n\rceil\) stages. For a minimal part with \(u\)
variable terms and \(b=u+1-\theta\) total terms, the stages
with a rank increase number at most \(b-2\). There are
\(O_{G,t}(L_0^{b-2})\) ways to locate them. Each costs a bounded
number of choices including the set of new basis indices. At a
stage of zero increase the proof of Lemma~\ref{lem:digits} gives
at most \(p^{2\theta}\) choices and the set of new indices is empty.
Thus the cost per part is
\[
 O_{G,t}\big(n^{2\theta}L_0^{u-1-\theta}\big).
\]
Here the coefficient groups needed are \(\widehat G\) or its
square. In successive field projections the remaining right hand
side can change, but the estimate is uniform in this polynomial.
If \(c_0\) is the total number of parts without a fixed term, the
bound for that pattern of part sizes is
\[
 O_{G,t}(n^{2c_0}L_0^{t-2c_0}),\qquad 3c_0\le t .
\]
There are only boundedly many patterns. When \(1\le t\le2\),
at least one part must have a fixed term, so in this case
we have the stronger bound \(O_{G,t}(L_0^{t-1})\).

Apply this to the cumulant proof with a common centered weight
\(\widetilde z\), writing \(\sigma=\sigma(z)\). For \(3\le k\le6\)
put \(r_k=\lfloor k/3\rfloor\). Both types of cumulants in
Lemma~\ref{lem:cumulants} satisfy
\begin{equation}\label{eq:loworders}
 |\kappa|/k!\ll_G
       \sigma^k n^{2r_k-k} L_0^{k-2r_k}.
\end{equation}
Indeed, with \(a,b,b'\) as in that proof, \(t=a+b'\) and there
are \(b-b'\) other positions to choose freely. Write
\(e=c_0+b-b'\). Then
\[
 3e\le a+3b-2b'\le a+2b\le k,\qquad
 t-2c_0+2e=a+2b-b'\le k .
\]
The count is therefore \(O_G(n^{2e}L_0^{k-2e})\), bounded by the
same expression with \(e=r_k\) since \(L_0\le n\). The case
of only one distinct cell costs at most \(n^2\) positions, also
within the bound. Summing the absolute Fourier coefficients and
normalizing proves~\eqref{eq:loworders}. For the cumulants with
a nontrivial \(B\) at \(k=1,2\), no position is free. Indeed if
\(b=1\) then \(b'=1\). The stronger relation estimate yields
\[
 |\kappa|/k!\ll_G \sigma^k n^{-k}L_0^{k-1}.
\]

Write \(\kappa_j(B)\) for the cumulant with \(B\) and \(j\)
copies of \(W\), and use \(\kappa_j\) for the ordinary cumulant.
For nontrivial \(B\) we also have
\[
 |\kappa_3(B)|\ll_G \sigma^3 L_0^2/n^3.
\]
To see this, the two-relation argument has no free position
when \(k=3\), since \(b\le1\) gives \(b'=b\).
A part without a fixed term in the projected equations must
use all three positions, so the first field projection has this
single triple. By the triple calculation of
Proposition~\ref{prop:relations} there are \(O_G(L_0)\) shapes
up to translation. The original first equation has a nonzero
right hand side from \(B\). For each ordered shape and choice of
signed coefficients it fixes both translation coordinates by
the orders at zero and one. Multiplication by \(X\) or \(1-X\)
shifts the corresponding order by one and preserves the other,
also for group coefficients. If there is no such part, every part
has a fixed term and the total logarithmic exponent is at most two.
This proves the estimate.
\subsection{Cancellation of the cubic term at balance}\label{sec:second}

For a fixed group the largest correction comes from triples of
dependent cells. It is odd in the displacement, so at the center
the smaller correction to the variance becomes visible.

Use \(\widehat z(\chi)=\E[z(U)e^{-\mathrm i\chi(U)}]\) for \(z(0)=0\).
Define a real cubic form and its Gaussian transform by
\begin{align*}
 A_G(z)&=\sum_{p\mid m}\frac{1}{\log p}
        \sum_{\operatorname{ord}\chi=p}
                |\widehat z(\chi)|^2\widehat z(\chi),\\
 \mathcal E_G(x)&=\frac{1}{(2\pi)^d}\int_{\R^d}
       e^{-\mathrm i z\cdot x-\sigma(z)^2/4}
                   \left(-\frac{\mathrm i}{2}A_G(z)\right)\,dz .
\end{align*}
The outer sum is over primes. Opposite characters give conjugate
summands, and \(\mathcal E_G\) is real and odd.

\begin{theorem}\label{thm:second}
For a fixed finite abelian group \(G\), uniformly in \(c\in\Z^d\),
\begin{equation}\label{eq:oddcorrection}
 n^d\Pr(C=c)=w_n(c)\left[\gamma_m(x(c))+
       \frac{\log n}{n} \mathcal E_G(x(c))\right]+O_G(1/n).
\end{equation}
The supremum of the error on the left of~\eqref{eq:llt} is
\[
 [G:J_n]\|\mathcal E_G\|_\infty\,\frac{\log n}{n}+O_G(1/n),
 \qquad \|\mathcal E_G\|_\infty>0.
\]
Along the admissible sides,
\begin{equation}\label{eq:second}
 \frac{\pi^{d/2}n^d}{m^{n+m/2}}N_G(n)
 =1-\frac{d}{2n}
   +O_G\left(\frac{(\log n)^2}{n^2}\right),
 \qquad d=m-1 .
\end{equation}
\end{theorem}

\begin{proof}
Put \(W=n^{-1}\sum_{i+j<n}\widetilde z(a_{i,j})\),
\(v=\E W^2\), \(\sigma=\sigma(z)\), \(L_0=\log(2n)\).
Let \(\kappa_j\) denote the \(j\)-th cumulant of \(W\).
For a nontrivial character \(B\) of the boundary let
\(\kappa_j(B)\) be the joint cumulant of \(B\) and \(j\) copies
of \(W\). We use the bounds in Section~\ref{app:loworders}
for orders at most six and Lemma~\ref{lem:cumulants} thereafter.

For the ordinary third cumulant the one-cell contribution is
\(T_n\E[\widetilde z(U)^3]/n^3\), and terms with two distinct
cells vanish by pairwise independence. A contributing triple
of distinct cells must be of the form
\[
 (i,j),\quad(i+h,j),\quad(i,j+h),\qquad i+j+h<n.
\]
Indeed the minimum exponents at zero and one must each occur
twice, and the highest degrees must agree, just as in the
three-term argument of Proposition~\ref{prop:relations}.
Here we use \(X-1\), keeping the original Fourier coefficients.
After removing the common monomial the relation is
\[
 \alpha+\beta X^h+\chi(X-1)^h=0.
\]
Evaluation at one and comparison of leading coefficients give
\((\alpha,\beta,\chi)=(\chi,-\chi,\chi)\).
For \(h=1\) all nonzero \(\chi\) occur. For \(h>1\), reduction
modulo each prime \(p\) dividing the order of \(\chi\) forces
\(h=p^v\), since all intermediate binomial coefficients vanish
modulo \(p\). Moreover \(\binom{p^v}{p^{v-1}}\) has valuation
one at \(p\), by factoring out \(p\) and reducing
\(\binom{p^v-1}{p^{v-1}-1}\) modulo \(p\). Thus \(\chi\) has
order \(p\), which also suffices by the Frobenius identity.
For \(G=\Z/2\Z\) this recovers precisely the spacings \(2^v\),
\(v\ge0\), of~\cite[Lemma~5.6]{ABB}.

For each spacing there are \(6T_{n-h}\) ordered triples.
The one-cell term and \(h=1\) together cost \(O_G(\sigma^3/n)\).
For the other spacings use
\[
 \sum_{\substack{v\ge1\\p^v<n}}T_{n-p^v}
       =\frac{n^2\log n}{2\log p}+O_G(n^2),
\]
by summing two geometric progressions after expanding the triangular
numbers. The product of Fourier coefficients is
\(|\widehat z(\chi)|^2\widehat z(\chi)\). We obtain
\begin{equation}\label{eq:thirdexplicit}
 \kappa_3=\frac{3\log n}{n}A_G(z)+O_G(\sigma^3/n).
\end{equation}
Use \(J\) from~\eqref{eq:parameters}.
On \(\sigma\le r\) the sum of the absolute normalized cumulants
from order seven through \(J\) is
\(O_G(n^{-7/3}L_0^{49})=o_G(n^{-2})\), by summing
\eqref{eq:sharpkappa} with \(J,R=O_G(L_0)\).
In the expansion of Proposition~\ref{prop:central} we obtain
\begin{align*}
 \E(B e^{\mathrm i W})
 &=e^{-v/2}\left(\E B+P_B(z)
        +O_G\left((1+\sigma^6)L_0^2/n^2\right)\right)
       +O(n^{-16m}),\\
 P_1(z)&=-\mathrm i\kappa_3/6,\qquad
 P_B(z)=\mathrm i\kappa_1(B)-\mathrm i\kappa_3(B)/6
                \quad(B\ne1).
\end{align*}
In fact the cubic term in the exponent is \(O_G(\sigma^3 L_0/n)\)
and tends uniformly to zero on this region. Its square and its
products with the displayed odd terms fit the error bound.
The terms of orders four through six fit it directly
by~\eqref{eq:loworders}.

Now \(v=(1+1/n)\sigma^2/2\). For \(B\ne1\) the integral of
\(|e^{-v/2}P_B|\) is \(O_G(1/n)\) by the bounds for
\(\kappa_1(B)\) and \(\kappa_3(B)\). The remaining error terms
integrate to \(O_G(L_0^2/n^2)\) by Gaussian integrability and the
bounds outside the ellipsoids. For \(B=1\), insert
\eqref{eq:thirdexplicit}. Replacing \(v\) by \(\sigma^2/2\)
costs \(O_G(1/n)\) in the integral. Summing over the characters
in \(J_n^\perp\) gives~\eqref{eq:oddcorrection}.

At \(z=\mathbf1_{\{0\}}-1\) all the nonconstant coefficients
are \(1/m\), so \(A_G(z)>0\). Fourier inversion implies that
\(\mathcal E_G\) is not identically zero. It is a polynomial times
a Gaussian, by differentiation, and its absolute value attains
a positive maximum at some \(x_*\). Round
\((T_n/m)\mathbf1+nx_*\) to an integer vector, increasing one
coordinate if needed to make its total in \(G\) zero. This
gives \(w_n(c)=[G:J_n]\) and \(x(c)=x_*+O_G(1/n)\).
Together with the upper bound in~\eqref{eq:oddcorrection} this
proves the assertion about the supremum.

At the balanced vector we have \(x(c)=0\). Each \(P_B\) is odd
in \(z\) by multilinearity, so its integral on the centered
ellipsoid against the even Gaussian is zero. Keeping \(v\)
unchanged and using \(w_n(c)=1\), the main term in
\(n^d\Pr(C=c)\) is exactly
\(\gamma_m(0)(1+1/n)^{-d/2}\) after completing the Gaussian
integral. Expansion in \(1/n\) gives~\eqref{eq:second}.
\end{proof}
\section{Prescribed Prefixes and the Critical Scale}\label{sec:long}

A fixed prefix changes the center and can alter the covariance.
We first count completions when the covariance change is negligible,
then divide the free cells into layers to locate the transition.

\subsection{An explicit completion bound}\label{sec:prescribed}

For a prescribed prefix of length \(l\), write \(C_a^{(l)}\)
for its multiplicities, this time including the zero entry. Define
the squared deviation
\[
 D_l=\sum_{a\in G}(C_a^{(l)}-T_l/m)^2.
\]
Let \(N_G(n\mid p)\) count the balanced top rows beginning with a
given word \(p\) of length \(l\).

\begin{corollary}\label{cor:prefix}
If \(n\ge B_{\rm pre}(m)\), \(m\mid T_n\) and \(l\le n/R^{24}\), then
\begin{equation}\label{eq:prefixcount}
 \left|\frac{n^{m-1}N_G(n\mid p)}{m^{n-l}\gamma_m(0)}
         -\exp(-mD_l/n^2)\right|\le e_l .
\end{equation}
In particular the following extensions exist at every admissible
side \(n\ge B_{\rm pre}(m)\).
\begin{enumerate}
\item Every word of length \(l\le\sqrt n(\log n/(256m))^{1/4}\)
      extends to a balanced top row.
\item Every word that is itself balanced at side \(l\) extends
      whenever \(l\le n/R^{24}\).
\end{enumerate}
Independent uniform completions find such a row in expectation
within \(2n^{m-1+1/256}\) trials in the first case and \(2n^{m-1}\)
in the second.
\end{corollary}
\begin{proof}
At the central vector the omitted zero coordinate contributes the
square of the sum of the other deviations, giving~\eqref{eq:prefixcount}
by~\eqref{eq:prefixllt}. For the first assertion
\(D_l\le T_l^2\le l^4\), since the multiplicities are nonnegative
and sum to \(T_l\). Thus \(l\le n^{3/4}\) and the exponential is
at least \(n^{-1/256}\), more than twice the error. In the second
case \(D_l=0\) and \(e_l<1/2\). The trial counts follow from the
mean of the geometric distribution and \(\gamma_m(0)\ge1\).
\end{proof}

The change of center is significant even at length \(\sqrt n\).
For fixed \(G\), a prefix of \(\lfloor a\sqrt n\rfloor\) zeros
with \(a>0\) has \(D_l=(1-1/m)T_l^2\). Along admissible sides the
ratio of the conditional and unconditional probabilities of balance
therefore tends to \(\exp(-(m-1)a^4/4)\).

The locations can also be arbitrary when fewer letters are prescribed.
For fixed \(G\) and \(0<\delta<2\), every assignment on at most
\((2-\delta)\log_m n\) positions extends at sufficiently large
admissible sides (Appendix~\ref{app:conditional}, Corollary~\ref{cor:scattered}).

\subsection{The early and late layers}

Fix \(G\) for the rest of this section and let \(n\to\infty\).
We use Euclidean norms and fix \(0<\alpha<1/2\).
For now allow any \(0\le l<n\). Under the law with the first
\(l\) letters fixed, let \(\mathcal B_s\) be the information in
\(y_0,\ldots,y_{l+s-1}\) for \(0\le s\le n-l\).
For \(1\le s\le n-l\), put \(e=l+s-1\) and
\begin{equation}\label{eq:layer}
 U_s=\frac1n\sum_{i=0}^e
      \left(\mathbf1_{\{a_{i,e-i}=b\}}-\frac1m\right)_{b\ne0},
 \qquad M_s=\E_l U_s U_s^{\mathsf T}.
\end{equation}
Each summand involves \(y_e\) with coefficient one. Thus the
\(U_s\) are martingale differences with sum \(x_l(C)\).
For a split after layer \(j\), \(0\le j\le n-l\), put
\[
 Z_j=\sum_{s=1}^j U_s,\qquad H_j=\sum_{s=1}^j M_s,\qquad
 \Gamma_j=\sum_{s=j+1}^{n-l}M_s .
\]
By orthogonality \(H_j\) is the covariance of \(Z_j\) and
\(V=H_j+\Gamma_j\) is the covariance of \(x_l(C)\), independent
of the split. For \(l\le\alpha n\) with \(\alpha<1/2\) we use
\(j=l\) and write \(Z,H,\Gamma\) for \(Z_l,H_l,\Gamma_l\).
For a positive definite \(d\) by \(d\) matrix \(Q\), let
\[
 g_Q(x)=(2\pi)^{-d/2}(\det Q)^{-1/2}
             \exp(-x^{\mathsf T}Q^{-1}x/2).
\]
Thus \(g_{\Sigma/2}=\gamma_m\) for \(\Sigma\) of
Section~\ref{sec:statement}.

\begin{proposition}\label{prop:mixture}
Uniformly for \(0\le l\le\alpha n\) and \(c\in\Z^d\),
\begin{equation}\label{eq:mixture}
 n^d\Pr_l(C=c)=w_n(c)\,\E_l g_\Gamma(x_l(c)-Z)+O(n^{-1/8}).
\end{equation}
The eigenvalues of \(\Gamma\) are bounded above and bounded
away from zero. With \(D=(\det(I+H))^{-1/2}\), for any fixed
\(B>0\) and \(\|x\|\le B\) one has
\begin{equation}\label{eq:smallball}
 \E_l g_\Gamma(x-Z)\asymp_{G,\alpha,B} D,\qquad
 D\gg_{G,\alpha}\big(1+(l/n)^2\log(2+l)\big)^{-d/2}.
\end{equation}
For \(l=o(n)\), uniformly over all \(x\),
\begin{equation}\label{eq:vary}
 \E_l g_\Gamma(x-Z)=g_V(x)+O\big((l/n)^2 D\big).
\end{equation}
\end{proposition}
\subsection{A Gaussian mixture for the free layers}\label{app:layers}

To prove Proposition~\ref{prop:mixture} we keep the sum \(Z\)
of the early layers inside the expectation. We approximate the
remaining sum by a Gaussian, controlling the fluctuations of its
conditional second moments before replacing them by their means.

For \(z\in\R^d\) set \(z(0)=0\) and put
\[
 X_s=z\cdot U_s,\quad
 Q_s=\E_l(X_s^2\mid\mathcal B_{s-1}),\qquad
 v_s=\E_l X_s^2=z^{\mathsf T}M_s z .
\]
For every \(0\le l<n\) and \(1\le s\le n-l\), the coefficient
polynomials in layer \(s\), in reverse order of the free coordinates, are
\begin{equation}\label{eq:reversed}
 (1-X)^{e-i}\pmod {X^s},\qquad 0\le i\le e.
\end{equation}
Any \(s\) consecutive entries are independent, by the triangular
argument of Section~\ref{sec:prefix-moments}. Partition into
segments of at most \(s\) consecutive entries. The fourth moment
of the sum of \(b\) centered independent terms bounded by
\(2\|z\|\) is \(O(b^2\|z\|^4)\). Adding the fourth norms of the
segments therefore gives
\begin{equation}\label{eq:layerfour}
 \|X_s\|_4\ll \frac{\|z\|(l+s)}{n\sqrt s}.
\end{equation}
Here norms of random variables refer to the conditional probability
space. For \(0\le j\le\min(l,n-l)\), summing the squares of
these bounds with \(l+s\le2l\) gives
\(\|H_j\|\ll_G(l/n)^2\log(2+j)\) in operator norm.
Taking \(j=l\) when \(l\le\alpha n\) proves the bound for \(D\).

For \(s>l\) there are two segments of lengths \(s,l\). The
\(s-l\) indices \(l\le i<s\) have distance less than \(s\)
from every index, so their entries are independent in pairs
with all other entries. Only the two end segments of length \(l\)
can contribute off-diagonal covariances, in total at most
\(2l\sigma(z)^2\) before normalization by \(n^2\), by
Cauchy--Schwarz. It follows that
\[
 (s-l)\sigma(z)^2\le n^2 v_s\le (s+3l)\sigma(z)^2.
\]
For \(l\le\alpha n\), summation over \(l<s\le n-l\) bounds
\(\Gamma\) below by \(T_{n-2l}\Sigma/n^2\) and gives
\begin{equation}\label{eq:latecov}
 \Gamma=\Sigma/2+O((l+1)/n).
\end{equation}

\subsubsection{A conditional second moment estimate}

For a positive integer \(k\) and a character of order \(h>1\),
let \(q_h(k)\) be the first positive degree in \((1-X)^k-1\)
whose coefficient is nonzero modulo \(h\). For \(p^b\Vert h\)
the first such degree modulo \(p^b\) is
\[
 p^{\max(0,\nu_p(k)-b+1)}.
\]
Indeed \(\nu_p\binom{k}{j}\ge\nu_p(k)-\nu_p(j)\) by
\(j\binom{k}{j}=k\binom{k-1}{j-1}\). At \(j=p^a\) with
\(0\le a\le\nu_p(k)\) there is equality, since
\(\binom{k-1}{j-1}\) is a unit modulo \(p\). To see this,
reduce \((1+X)^{k-1}\) through degree \(j-1\) modulo \(p\),
obtaining the initial coefficients of \((1+X)^{-1}\).
Taking the minimum over the prime powers in \(h\) proves that
\(q_h(k)\mid k\) and that every possible value belongs to
\[
 \mathcal Q=\{p^a:p\mid m,\ p\text{ prime},\ a\ge0\}.
\]
In particular \(\sum_{q\in\mathcal Q,\ q\ge b}1/q\ll_G 1/b\).

For any \(0\le l<n\) let \(I\) be an integer interval in
\([N,2N)\cap[1,n-l]\), with \(N\ge1\) an integer. Put
\(w=\|z\|(l+N)/n\). For \(1\le b\le N\) we claim
\begin{equation}\label{eq:longlag}
 \left\|\sum_{s\in I}
       \left(\E_l(Q_s\mid\mathcal B_{s-b})-v_s\right)\right\|_2
       \ll_G w^2\sqrt N/b .
\end{equation}
Expand both centered weights in \(X_s^2\) in characters.
Averaging over \(y_e\) keeps only opposite characters on the
two entries. The diagonal terms are deterministic. For a pair of
distinct starting points at distance \(k\), the difference of
the two polynomials in~\eqref{eq:reversed} before truncation is,
up to sign, a power of \(1-X\) times \((1-X)^k-1\).
For a character of order \(h\), its last effective variable is
therefore \(y_{e-q}\) with \(q=q_h(k)\), if \(q<s\). Terms
with \(q\ge s\) are constant under the prefix law and disappear
on subtracting \(v_s\). Those with \(q<b\) disappear under the
conditional expectation.

Group the remaining terms by \(s-q\). Each group has conditional
mean zero given \(\mathcal B_{s-q-1}\), hence different groups
are orthogonal. For a fixed group and \(q\) there is at most one
\(s\). Since \(q\mid k\), at most \(2(l+s)^2/q\) ordered pairs
occur. Each coefficient is \(O_G(\|z\|^2/n^2)\), with a bounded
number of frequencies. Thus the absolute value of one group is
\(O_G(w^2/b)\) by the geometric sum over \(\mathcal Q\).
There are at most \(2N\) groups, proving~\eqref{eq:longlag}.

\subsubsection{A characteristic function estimate on one interval}

\begin{lemma}\label{lem:block}
Let \(0\le l<n\), let \(N\ge1\) be an integer and let
\(I=[a,b']\) be an integer interval in \([N,2N)\cap[1,n-l]\).
Put \(w=\|z\|(l+N)/n\). If \(Y\) is
\(\mathcal B_{a-1}\)-measurable with \(|Y|\le1\), then
\begin{equation}\label{eq:blockcf}
 \left|\E_l\left(Y\exp\left(\mathrm i\sum_{s\in I}X_s\right)\right)
    -(\E_lY)\exp\left(-\tfrac12\sum_{s\in I}v_s\right)\right|
 \ll_G (w^2+w^4)N^{-1/6}.
\end{equation}
\end{lemma}
\begin{proof}
Put \(Y_j=Y\exp(\mathrm i\sum_{s=a}^j X_s)\) for \(j\ge a-1\)
and \(p_s=\exp(-\tfrac12\sum_{j=s+1}^{b'}v_j)\).
Telescope, replacing one exponential at a time. Since
\(\E_l(X_s\mid\mathcal B_{s-1})=0\), Taylor expansion leaves
the error
\[
 -\tfrac12\sum_{s\in I}p_s\,\E_l[Y_{s-1}(Q_s-v_s)]
 +O\left(\sum_{s\in I}(\E_l |X_s|^3+v_s^2)\right).
\]
The last sum is \(O(w^3/\sqrt N+w^4/N)\) by~\eqref{eq:layerfour}.

Use \(b=\lceil N^{2/3}\rceil\le N\) and write
\[
 Q_s-v_s=(Q_s-\E_l(Q_s\mid\mathcal B_{s-b}))+R_s .
\]
For the first difference the initial at most \(b\) terms cost
\(O(bw^2/N)\). Thereafter subtract \(Y_{s-b}\) from \(Y_{s-1}\)
inside its expectation. This leaves the expectation unchanged
and gives
\[
 \|Y_{s-1}-Y_{s-b}\|_2
 \le\left\|\sum_{j=s-b+1}^{s-1}X_j\right\|_2
 \ll w\sqrt{b/N}
\]
by martingale orthogonality. As \(\|Q_s\|_2\le\|X_s\|_4^2\ll w^2/N\),
these terms together cost \(O(w^3\sqrt{b/N})\).

For the other difference write \(G_j=\sum_{s=a}^j R_s\).
By~\eqref{eq:longlag} all its second norms are
\(O(w^2\sqrt N/b)\), and \(G_j\) is \(\mathcal B_{j-1}\)-measurable.
Summation by parts gives
\[
 \sum_{s\in I}p_sY_{s-1}R_s
 =Y_{b'-1}G_{b'}
   -\sum_{j=a}^{b'-1}(p_{j+1}Y_j-p_jY_{j-1})G_j .
\]
The variation of \(p_j\) is at most one. In the terms containing
\(Y_j-Y_{j-1}\), condition on \(\mathcal B_{j-1}\) and use
\[
 |\E_l(Y_j-Y_{j-1}\mid\mathcal B_{j-1})|\le Q_j/2
\]
by the first-order Taylor formula. Thus the absolute value of the
expectation is \(O((1+w^2)w^2\sqrt N/b)\), using
\(\sum_{j\in I}\|Q_j\|_2\ll w^2\).
The choice of \(b\) gives the stated bound.
\end{proof}

Return to \(l\le\alpha n\). Sum~\eqref{eq:blockcf} over successive
intersections of \((l,n-l]\) with \([2^j,2^{j+1})\). The errors are
bounded by
\[
 O\left(\sum_{\substack{N=1,2,4,\ldots\\N\le n}}
   \left((N\|z\|/n)^2+(N\|z\|/n)^4\right)N^{-1/6}\right)
 = O\big((\|z\|^2+\|z\|^4)n^{-1/6}\big),
\]
since \(l<2N\) on each such interval. Thus
\begin{equation}\label{eq:tailcf}
 \E_l e^{\mathrm i z\cdot x_l(C)}
   =e^{-z^{\mathsf T}\Gamma z/2}\E_l e^{\mathrm i z\cdot Z}
      +O\big((\|z\|^2+\|z\|^4)n^{-1/6}\big).
\end{equation}

We will also need an estimate with the character
\(B_\chi=\exp(\mathrm i\chi(A))\) inserted in this expectation.
For \(\chi\notin J_n^\perp\), the last coordinate \(x_e\) with
nonzero character coefficient has \(e\ge(n-1)/2\) by the symmetry
in~\eqref{eq:total}. The same is true after changing to the
boundary variables, with the same last index. Thus
\(s_0=e-l+1\gg_\alpha n\). Through this index the expectation
with \(B_\chi\) inserted has modulus at most
\(\E_l |X_{s_0}|\ll_\alpha\|z\|/\sqrt n\), since deleting
\(X_{s_0}\) gives zero upon averaging over \(y_e\).
For subsequent indices apply Lemma~\ref{lem:block} with the
previous factors in \(Y\). All relevant \(N\) are now
\(\gg_\alpha n\). We obtain
\begin{equation}\label{eq:extra}
 |\E_l(B_\chi e^{\mathrm i z\cdot x_l(C)})|
 \ll (1+\|z\|^4)n^{-1/6}\qquad(\chi\notin J_n^\perp).
\end{equation}

\subsubsection{Frequencies for long prefixes}

We extend the bounds away from the central regions to the
new prefix range. For \(s\le n\) let \(M^{(s)}\) be the principal
submatrix on the last \(s\) positions of the integer matrix
\(\sum_{i+j<n} v_{i,j}v_{i,j}^{\mathsf T}\), where
\(v_{i,j}\) is the column of coefficients of \(X^j(1+X)^i\).
By reversal the first \(s\) positions give the same rank.

\begin{lemma}\label{lem:gramcorner}
Over every prime field, \(\operatorname{rank} M^{(s)}\ge(s-3)/3\).
\end{lemma}
\begin{proof}
Let \(F(X,Y)\) be the polynomial with the full matrix as
coefficient array. With \(A_1=(1+X)(1+Y),\ B_1=XY\) it equals
\(\sum_{i+j<n}A_1^iB_1^j\). Therefore
\[
 (A_1-1)(A_1-B_1) F
 = A_1^{n+1}-1-(X+Y+XY)\sum_{j=0}^n (XY)^j.
\]
On the first \(s\) rows and columns the last term on the right is
tridiagonal with both off-diagonals nonzero, of rank at least
\(s-1\) by the recurrence for a vector in its kernel.
The preceding two terms each have rank at most one. On the left
the multiplier has degree two in \(X\). Writing it as a sum of
three powers of \(X\) times polynomials in \(Y\) bounds the rank
by three times that of the initial \(s\) by \(s\) matrix of \(F\),
since shifts and truncated convolutions cannot increase rank.
\end{proof}

\begin{lemma}\label{lem:longfar}
For some \(K_0=K_0(G,\alpha)\), the contribution to normalized
Fourier inversion from outside the regions
\(\chi+z/n,\ z(0)=0,\ \sigma(z)\le K_0\log n\) is
\(O(n^{-1/8})\) in absolute value.
\end{lemma}
\begin{proof}
Use \(\tau,\eta,\tau_0\) of Section~\ref{sec:bounds}. First
modify the cut in Lemma~\ref{lem:convolution}. For
\(v\le u,\ l+u+v\le n\), use only \(v\) variables in each
half, at indices \(l+j\) and \(l+u+j\), \(0\le j<v\).
Condition on all others, including the intervening gap.
Every interval of order at most \(u\) meeting both parts
has endpoints in the two parts. The endpoint inequality is
still \(s\le r\), so the operator proof and Lemma~\ref{lem:operator}
are unchanged.

Take \(v=\lfloor(1-2\alpha)n/8\rfloor\). If \(\tau\ge\tau_0\),
use Case 1 of Proposition~\ref{cor:far} with random coefficients
at \(l+v,\ldots,l+2v-1\). The highest differing index is an
admissible \(u\) for the cut just described. The bound is
\[
 \exp(-v\tau_0^2/(200m))+2^{-v/2}\le n^{-4m}
\]
for sufficiently large \(n\). In the remaining range use
\eqref{eq:round} and~\eqref{eq:variance}. If
\(\eta\ge K_0\log n/n\), use Case 2 with \(u=\lfloor n/2\rfloor\).
For \(q=\lfloor 1/(256\eta)\rfloor\) we have
\(1024m\log n\le q\le v/2,\ u-q\ge l\) for large \(n\).
There are at least \(v/(2q)\) full blocks. The same estimates give
\[
 |\Phi(f)|\le e^{-vq\eta^2/1024}+\sqrt n\,e^{-q/64}\le n^{-4m}
\]
upon choosing \(K_0\) sufficiently large.

It remains to handle \(\eta<K_0\log n/n\). The function
\(f-h_0\) in~\eqref{eq:variance} has additive defect \(P(x,c)\).
For each biadditive \(P\) any two such functions differ by a
character. There are only finitely many possibilities depending
on \(G\), since all values of \(P\) are killed by \(m\).
If \(P=0\) we are in a central region by
\(\sigma(h_0)\le\eta/\sqrt2\). The other regions together have
normalized volume \(O_G((K_0\log n)^d)\), since
\(\|h_0\|_\infty\le2\sqrt m\,\eta\).

For \(P\ne0\) choose \(\gamma\) with
\(\chi=P(\,\cdot\,,\gamma)\) nonzero, and take a prime \(p\)
dividing the order of \(\chi\). Use the two-translation
inequality~\eqref{eq:cauchy} directly on the top row. Translate
the last \(s=\lceil48\log n\rceil\) letters by independent
uniform multiples of \(\gamma\). Their difference has the same
law. In the resulting phase, the linear part on those letters
has coefficients \(M^{(s)}k\) multiplying \(\chi\), for the
vector \(k\) of integer multipliers. If this character is trivial,
\(M^{(s)}k=0\) modulo \(p\). Since \(k\bmod p\) is uniform,
Lemma~\ref{lem:gramcorner} bounds the probability by
\(p^{-(s-3)/3}\).

Only the last \(s\) right endpoints can be affected. At each
one, the centered errors from~\eqref{eq:round} are functions of
entries in at most two consecutive segments of independent cells,
each error having variance at most \(\eta^2\). Indeed the number
of free variables through that endpoint exceeds half the length of
its layer for large \(n\). The layer sums are martingale differences.
Thus the entire centered error has second moment at most
\(2sn\eta^2\). On removing it, the expectation vanishes whenever
the linear character is nontrivial. Consequently
\[
 |\Phi(f)|^2\le p^{-(s-3)/3}+\sqrt{2sn}\,\eta .
\]
Taking the square root and integrating over these regions gives
\[
 O_{G,\alpha}(n^{-1/4}(\log n)^{d+3/4})=O_{G,\alpha}(n^{-1/8}).
\]
The other two ranges contribute at most \(n^{d-4m}\).
\end{proof}

\subsubsection{Inversion and the initial layers}

\begin{proof}[Proof of Proposition~\ref{prop:mixture}]
Repeat Fourier inversion as in Section~\ref{sec:inversion},
using Lemma~\ref{lem:longfar}. On the regions
\(\sigma(z)\le K_0\log n\), equations~\eqref{eq:tailcf}
and~\eqref{eq:extra} give an integrated error
\(O(n^{-1/6}(1+\log n)^{d+4})=O(n^{-1/8})\), since the group
is fixed. For \(\chi\in J_n^\perp\) the factor \(B_\chi\) is
identically one. Summing the character phases yields \(w_n(c)\).
We may extend the leading integral over all \(z\) with an error
smaller than \(n^{-1/8}\) for large \(n\), by the eigenvalue bounds
for \(\Gamma\). Inverting the Gaussian while keeping \(Z\) inside
the expectation gives~\eqref{eq:mixture}.

We treat the initial layers for any \(0\le l<n\) and
\(0\le j\le\min(l,n-l)\). Write \(F_j(z)=\E_l e^{\mathrm i z\cdot Z_j}\)
and \(\theta=l/n\). For some \(\rho>0\) depending only on \(G\),
\begin{equation}\label{eq:earlycf}
 \left|F_j(z)e^{z^{\mathsf T}H_j z/2}-1\right|
       \ll_G \theta^2\|z\|^2\qquad(\theta\|z\|\le\rho).
\end{equation}
This is immediate for \(j=0\). Otherwise apply~\eqref{eq:blockcf}
to each dyadic interval up to \(s=j\), truncating the last one
if necessary. Since \(N\le j\le l\), we have \(w\le2\theta\|z\|\).
Divide the characteristic
function after each interval by the Gaussian factor accumulated
through that interval. By~\eqref{eq:layerfour} the reciprocal
of this factor through \(s<2N\) is at most
\[
 \exp(C\theta^2\|z\|^2(1+\log N)).
\]
Take \(\rho\le1\) with \(C\rho^2\le1/12\). The change of the
ratio on this interval is \(O(\theta^2\|z\|^2 N^{-1/12})\),
which is summable over powers of two. This proves~\eqref{eq:earlycf}.

For the same range of \(l,j\) write \(Z=Z_j\), \(H=H_j\)
and \(D=(\det(I+H))^{-1/2}\) temporarily. Shrink
\(\rho\) so that in~\eqref{eq:earlycf} the left side is at most
\(1/2\). Take a small fixed \(b>0\) and the nonnegative function
\[
 K_b(x)=\prod_{j=1}^d\left(\frac{\sin(bx_j)}{bx_j}\right)^2 ,
\]
with each value at zero defined by continuity. This is the Fourier
transform of a probability density supported on \([-2b,2b]^d\),
bounded above there and bounded below near zero. Indeed each
factor is the characteristic function of the sum of two independent
uniform variables on \([-b,b]\). Choose the support inside
\(\|z\|\le\rho\) and \(b\) small enough that \(K_b\) is bounded
below on the unit cube centered at zero. Integration
of~\eqref{eq:earlycf} against this density gives
\[
 \sup_y\E_l K_b(Z-y)\ll D,\qquad \E_l K_b(Z)\gg D .
\]
For the upper bound insert the bounded factor
\(e^{\|z\|^2/2}\) on the support and integrate the Gaussian with
matrix \(I+H\). For the lower bound use the real part and restrict
to \(\|(I+H)^{1/2}z\|\le c_0\) with \(c_0>0\) sufficiently small.
The volume is a constant times \(D\).

Every translate of the unit cube thus has probability \(O(D)\).
On the integer translates the suprema of \(K_b\) are summable,
by the product bound \(\prod_j O_b((1+|x_j|)^{-2})\).
The contribution from outside a sufficiently large fixed ball
to \(\E_l K_b(Z)\) is therefore less than half the lower bound.
Hence \(\Pr_l(\|Z\|\le B_0)\gg D\) for some fixed \(B_0\).

Now take \(l\le\alpha n\), \(j=l\) and \(F=F_l\).
Using the eigenvalue bounds on \(\Gamma\), the two probability
estimates give~\eqref{eq:smallball}. For the upper bound sum the
Gaussian suprema over unit cubes, and for the lower bound use its
minimum on the ball of radius \(B+B_0\).

Finally, for \(0<\theta=o(1)\), insert a smooth cutoff
\(\psi(\theta z)\) in the Fourier integral for \(g_\Gamma\), where
\(\psi\) is one for \(\|z\|\le\rho/2\) and zero for \(\|z\|\ge\rho\).
In the part retained, replacing \(F(z)\) by
\(e^{-z^{\mathsf T}Hz/2}\) costs at most
\[
 O\left(\theta^2\int_{\R^d}\|z\|^2
                    e^{-z^{\mathsf T}V z/2}\,dz\right)=O(\theta^2 D),
\]
since \(V\) is bounded above and below by fixed positive multiples
of \(I+H\) in the order on quadratic forms. For the discarded part
the inverse transform of
\((1-\psi(\theta z)) e^{-z^{\mathsf T}\Gamma z/2}\) is bounded by
\[
 C\exp(-c_1/\theta^2)(1+\|x\|)^{-d-1}
\]
for constants \(C,c_1>0\). This follows by integrating by parts
up to \(d+1\) times, since the corresponding derivatives have
integrals of their absolute values \(O(\exp(-c_1/\theta^2))\).
Averaging its translates by \(Z\) costs \(O(D\exp(-c_1/\theta^2))\)
by the unit cube estimate. The Gaussian replacement has the same
tail bound after integration, by extracting a fixed part of
\(\Gamma\) from the exponent. This proves~\eqref{eq:vary}.
\end{proof}
\subsection{The largest error at the critical scale}\label{sec:critical}

For \(l=o(n)\), formula~\eqref{eq:vary} uses the actual covariance
\(V\). We determine how long it can be replaced uniformly by
\(\Sigma/2\). The largest change comes from the all-zero prefix.

For an integer \(h>1\) put
\[
 \lambda(h)=
 \begin{cases}
 (p-1)/(p^a\log p),&h=p^a,\quad p\text{ prime},\ a\ge1,\\
 0,&h\text{ has at least two prime divisors}.
 \end{cases}
\]
Write \(h_\chi\) for the order of a nonzero character \(\chi\).
The number of such characters of prime power order is
\[
 d_*=\sum_{p^a\Vert m}(p^a-1).
\]
Indeed they are the nonzero elements of the separate primary
subgroups of \(\widehat G\). We use the positive semidefinite
matrix \(\Lambda\) defined by the quadratic form
\[
 z^{\mathsf T}\Lambda z
 =\sum_{\chi\ne0}\lambda(h_\chi)|\widehat z(\chi)|^2,
 \qquad z(0)=0.
\]

\begin{lemma}\label{lem:extremal}
For \(0\le l<n\) let \(H_j^0\) denote \(H_j\) for the all-zero
prefix of length \(l\). At every split \(0\le j\le n-l\) we have
\(0\le H_j\le H_j^0\) in the order on quadratic forms and
\begin{equation}\label{eq:primarydet}
 \det(I+H_j)\ll_G
 \big(1+(l/n)^2\log(1+\min(j,l))\big)^{d_*}.
\end{equation}
If also \(j\le l\), then in operator norm
\[
 H_j^0=(l/n)^2\log(1+j)\Lambda+O_G((l/n)^2).
\]
\end{lemma}
\begin{proof}
For every \(1\le s\le n-l\), layer \(s\) has \(l+s\) entries.
In the Fourier expansion of their centered weights different frequencies
are orthogonal, by averaging over the last free letter, whose
coefficient is one in every entry. At frequency \(\chi\),
two entries have the same character on the free letters precisely
when their indices agree modulo
\[
 P_h(s)=
 \begin{cases}
 1,&s=1,\\
 \displaystyle\prod_{p^a\Vert h}p^{a-1+\lceil\log_p s\rceil},&s\ge2,
 \end{cases}
 \qquad h=h_\chi.
\]
Indeed the coefficients of the free letters in reversed order
are \((1-X)^{e-i}\bmod X^s\) by~\eqref{eq:diff}. For entries
at distance \(k>0\) the condition is therefore \(q_h(k)\ge s\). In each residue class
the terms have one common character multiplied by constant
phases. The squared modulus of the sum of the phases is at
most the square of the class size. Equality holds in every
class for the all-zero prefix. Orthogonality across layers
therefore gives \(H_j\le H_j^0\) for every \(j\le n-l\).

Write \(M=l+s,\ P=P_h(s)\) and \(r=M\bmod P\).
The sum of squared class sizes is
\(B_h(s)=M^2/P+r(1-r/P)\) by division with remainder. Thus
\[
 n^2 z^{\mathsf T}H_j^0 z
 =\sum_{\chi\ne0}|\widehat z(\chi)|^2\sum_{s=1}^j B_{h_\chi}(s)
 \qquad(0\le j\le n-l).
\]
Suppose now that \(j\le l\). The remainder in \(B_h(s)\) is at
most \(M\le2l\), and \((M^2-l^2)/P\le2l+s\) since \(P\ge s\).
Thus replacing \(B_h(s)\) by \(l^2/P_h(s)\) costs \(O(l^2)\)
in total over the \(j\) layers. If \(h\) has two or more prime divisors then
\(P_h(s)\ge s^2\). For \(h=p^a\) each full block
\(p^{v-1}<s\le p^v\), \(v\ge1\), contributes \((p-1)/p^a\)
to the sum of reciprocals. It follows that
\[
 \sum_{s=1}^j P_h(s)^{-1}
    =\lambda(h)\log(1+j)+O_G(1).
\]
Substitution gives the stated expansion of \(H_j^0\).

Finally \(z^{\mathsf T}\Sigma z=\sum_{\chi\ne0}|\widehat z(\chi)|^2\).
These Fourier coordinates identify real weights with \(z(0)=0\)
with the space of conjugate-symmetric arrays on the nonzero
characters. Indeed the missing constant coefficient is determined
by \(z(0)=0\). Thus the eigenvalues of
\(\Sigma^{-1/2}\Lambda\Sigma^{-1/2}\) are the
\(\lambda(h_\chi)\), counted once per character, with a conjugate
pair giving two real coordinates. In particular \(\Lambda\) has
rank \(d_*\). For \(s>l\) we have \(n^2 z^{\mathsf T}M_s z\le4s\sigma(z)^2\)
by the bound preceding~\eqref{eq:latecov}, so these layers together
add \(O_G(1)\) in operator norm. For any split, with \(u=\min(j,l)\),
we can therefore bound \(I+H_j\) by a constant multiple of
\(I+(l/n)^2\log(1+u)\Lambda\). Taking determinants gives~\eqref{eq:primarydet}.
\end{proof}

With the conditional center and the original limiting covariance,
define the worst error by
\begin{equation}\label{eq:sharpwindow}
 \Delta_n(b)=
 \sup_{\substack{0\le l\le b,\ p\in G^l\\c\in\Z^d}}
 \left|n^d\Pr_l(C=c)-w_n(c)\gamma_m(x_l(c))\right|.
\end{equation}
Here \(\Pr_l\) refers to the specified prefix \(p\).

\begin{theorem}\label{thm:critical}
For \(b=b_n=o(n)\), put \(t_n=(b/n)^2\log(1+b)\). Then
\begin{equation}\label{eq:critical}
 \frac{\Delta_n(b)}{[G:J_n]\gamma_m(0)}
  =1-\prod_{\chi\ne0}\big(1+2t_n\lambda(h_\chi)\big)^{-1/2}+o(1).
\end{equation}
The all-zero prefix of length \(b\), at a compatible target
within bounded distance of its conditional mean, attains this
value up to \(o(1)\). If \(b\sim a n/\sqrt{\log n}\) with
\(a>0\), the limit on the right is obtained by setting \(t_n=a^2\).
\end{theorem}
\begin{proof}
Put \(Q=\Sigma/2\). By~\eqref{eq:mixture}, \eqref{eq:vary}
and~\eqref{eq:latecov}, the probability multiplied by \(n^d\)
is \(w_n(c)g_{Q+H}(x_l(c))+o(1)\) uniformly in this range.
Indeed replacing \(\Gamma\) by \(Q\) costs \(O_G((l+1)/n)\)
by integration of the Fourier transforms, since \(H\ge0\)
and both \(\Gamma,Q\) are uniformly positive definite.

For \(H\ge0\) the Fourier transform of \(g_Q-g_{Q+H}\) is
nonnegative. Its inverse transform thus has largest absolute
value at zero, equal to \(g_Q(0)-g_{Q+H}(0)\). This difference
increases in the order on \(H\). By Lemma~\ref{lem:extremal}
with \(j=l\), the all-zero prefix maximizes it for each \(l\),
and its covariance differs from \((l/n)^2\log(1+l)\Lambda\)
by \(o(1)\) uniformly. The same Fourier comparison bounds the
resulting density error by \(o(1)\), even for unbounded \(t_n\).
The scalar coefficient of \(\Lambda\) is increasing in \(l\).
At \(l=b\) we obtain
\[
 \frac{g_{Q+t_n\Lambda}(0)}{g_Q(0)}
  =\det(I+2t_n\Sigma^{-1/2}\Lambda\Sigma^{-1/2})^{-1/2}
  =\prod_{\chi\ne0}(1+2t_n\lambda(h_\chi))^{-1/2}.
\]
For the lower bound round the conditional mean to an integer
vector. If its total in \(G\) is nonzero, increase the coordinate
indexed by the negative of that total by one. Then \(w_n(c)=[G:J_n]\)
and \(x_l(c)=O_G(1/n)\). The densities have uniformly bounded
gradients by Gaussian Fourier inversion. This proves the matching
lower bound and hence~\eqref{eq:critical}.
\end{proof}
\section{Extending a Balanced Prefix Beyond Three Quarters}\label{sec:past}

At the balanced vector of an admissible side \(w_n(c)=1\) and
\(\|x_l(c)\|^2\le D_l/n^2\). For \(l\le\alpha n\) with
\(0<\alpha<1/2\) and \(D_l\le Bn^2\), equations~\eqref{eq:mixture}
and~\eqref{eq:smallball} give
\[
 N_G(n\mid p)\asymp_{G,\alpha,B}
      \frac{m^{n-l}}{n^{m-1}\sqrt{\det(I+H)}} .
\]
Indeed \(n^{-1/8}=o(D)\). To pass half the length we split
the \(n-l\) free layers at \(\lfloor(n-l)/2\rfloor\) when
\(l\ge n/3\). The last diagonal will supply both a lower bound on
the remaining covariance and cancellation at the outer frequencies.
Put
\[
 \delta_G=\frac{2^{-19}}{\max_{p^a\Vert m}p^2(a+2)^2},
 \qquad \alpha_G=\frac34+\delta_G ,
\]
where \(p\) ranges over the prime divisors of \(m\).

\begin{theorem}\label{thm:past}
Fix \(G\). There are constants \(C_G,\epsilon_G>0\) such that,
uniformly for sufficiently large admissible \(n\) and every
prescribed word of length \(l\le\alpha_G n\) with
\(D_l\le\epsilon_G n^2\log n\),
\begin{equation}\label{eq:pastcount}
 N_G(n\mid p)\gg_G
   \frac{m^{n-l}\exp(-C_G D_l/n^2)}
        {n^{m-1}\big(1+(l/n)^2\log(1+l)\big)^{d_*/2}} .
\end{equation}
Here \(d_*\) counts the nonzero characters of prime power order.
In particular, for each fixed \(B>0\) and \(D_l\le Bn^2\),
the exponential factor may be omitted with a constant depending
on \(G,B\). Every balanced prefix of the stated length extends.
\end{theorem}

\subsection{The last diagonal}\label{app:pastproof}

The two sets of free variables in Lemma~\ref{lem:longfar}
required \(2l<n\). On the opposite diagonal this restriction
disappears, but intervals crossing the cut may occur several times
with different offsets. Take \(n/3\le l\le\alpha_G n\) and set
\(k=n-l>n/5\). Constants and positive fractions may depend on \(G\).
Outside \(N_G(n\mid p)\), the letter \(p\) denotes a prime.

Put \(w_r=a_{r,n-1-r}\) for \(0\le r<n\). By the triangle rule,
\begin{equation}\label{eq:lastdiag}
 (\Delta^j w)_r=a_{r,n-1-j-r}\qquad(0\le r<n-j).
\end{equation}
The map from the word to \(w\) is invertible, since the first
entry of each difference in~\eqref{eq:lastdiag} recovers a
letter. Prescribing the first \(l\) letters is equivalent to
prescribing \(\Delta^k w\), the last diagonal of that shorter
triangle. Thus \(w\) is uniform on a coset of \(\ker\Delta^k\),
and \(\Delta^j w\) is uniform on a coset of
\(\ker\Delta^{k-j}\) for \(0\le j<k\), by surjectivity of
differencing. This is layer \(s=k-j\) of~\eqref{eq:layer}.

For a prime power \(p^a\Vert m\) write \(G=G_p\oplus G'_p\)
with \(G_p\) the \(p\)-primary subgroup. We give the parameters
for a circular arrangement of independent variables in \(G_p\).

\begin{lemma}\label{lem:circleparams}
There is a power \(q\) of \(p\), with \(q\gg_G n\) and
\(aq<k\), and an interval \(J\) of \(\gg_G n\) integers in
\([q/8,q/4]\), with the following properties. Write
\[
 s=k-u,\quad D_0=\lfloor s/q\rfloor-a+1,\quad L=n-u
       \qquad(u\in J).
\]
Then \(D_0\ge2\), and there is a single power \(P\) of \(p\)
such that
\begin{equation}\label{eq:pastperiod}
 P=p^{\lceil\log_p s\rceil}
   =q p^{\lceil\log_p D_0\rceil},\qquad
 L<4P,\qquad q/128\le L\bmod q\le127q/128.
\end{equation}
\end{lemma}
\begin{proof}
Let \(P_0\) be the largest power of \(p\) at most \(k\). Let
\(q_0,q_1\) be the largest powers of \(p\) at most
\(n/(32(a+2))\) and \(q_0/(64(a+2))\), respectively.
In particular \(q_1>n/(2048p^2(a+2)^2)\), so
\(n-4k\le4\delta_G n<q_1/64\).
If \(k-P_0\le q_0/64\), take \(q=q_0\). For the entire indicated
range of \(u\),
\[
 P_0/p<k-(a+2)q<D_0q\le s\le P_0,\qquad
 n-u\le 4P_0+4q/64+q/64-q/8<4P_0 .
\]
We can take \(P=P_0\). Otherwise take \(q=q_1\). We have
\(P_0<k-(a+2)q<D_0q\le s<pP_0\) and \(n-u<4k\), so we can
take \(P=pP_0\). In both cases \(D_0\ge2\) by \(k>n/5\).
Removing the forbidden residues of \(L\) costs at most
\(q/64+2\) integers and leaves an interval of the required length.
\end{proof}

For a residue \(0\le r<q\), put
\[
 \lambda_r=\#\{h\ge0:r+hq<L\}.
\]
These numbers are bounded in terms of \(G\). Their two consecutive
values both occur on intervals of length at least \(q/128\).
In particular one can always select a long interval with
\(p\nmid\lambda_r\). The corresponding statement for residues
modulo \(P\) will be used also. Write \(L=cP+v\).
Then \(0\le c\le3\) and both \(v\) and \(P-v\) are at least
\(q/128\), since \(q\mid P\). The first \(v\) classes have
size \(c+1\), and the remaining \(P-v\) have size \(c\).
The same \(c\) works throughout \(J\), since \(L\) varies by
unit steps and never equals a multiple of \(P\).

\subsection{Covariance of the late layers}

Set \(s_*=\lfloor k/2\rfloor\) and use
\((Z,H,\Gamma)=(Z_{s_*},H_{s_*},\Gamma_{s_*})\).
Equations~\eqref{eq:reversed} and~\eqref{eq:layerfour} and the
congruence criterion for \(P_h(s)\) in Lemma~\ref{lem:extremal}
hold on every free layer \(1\le s\le k\). Lemma~\ref{lem:block}
applies on each subinterval of \([N,2N)\cap[1,k]\).
Since \(l\ge n/3\), we have \(s_*\le\min(l,k)\), so both
\eqref{eq:earlycf} and the expansion in Lemma~\ref{lem:extremal}
apply through \(s_*\).
The lower bound on \(\Gamma\) and the estimates away from
characters need separate arguments in this range.

The eigenvalues of \(\Gamma\) are bounded above by~\eqref{eq:layerfour},
since \(s>s_*\) implies \(s>k/2\gg_G n\).
For the lower bound expand the centered weight \(z\) in characters.
Terms at distinct frequencies in the layer sum are orthogonal,
since all entries have last free coefficient one. For each nonzero
frequency consider its character order \(h\).

For \(s\gg_G n\) the relevant modulus is \(P_h(s)\) of
Lemma~\ref{lem:extremal}. Within a class the terms differ by
fixed phases. If two different primes divide \(h\), this
modulus exceeds \(n\). For \(h=p^b\) use the layers \(s=k-u\),
\(u\in J\) for this prime, which all have \(s>s_*\).
If \(b\ge2\), the modulus is at least \(2P\) and there are
\(\gg_G n\) singletons, since \(4P-L\ge q/128\).
If \(b=1\), we have \(\gg_G n\) classes of size prime to \(p\)
by the two consecutive sizes above. In each such class the
sum of its \(p\)-th roots of unity cannot vanish. Indeed the polynomial
counting the roots by their exponents would be divisible by
\(1+X+\cdots+X^{p-1}\), forcing its value at one to be divisible
by \(p\). As the sizes are bounded, all nonzero sums have
modulus bounded below in terms of \(G\). Each frequency thus
contributes on \(\gg_G n\) layers a squared norm at least a
constant times \(n\) before normalization. Summing with the
squared Fourier coefficients gives \(\Gamma\gg_G\Sigma\).

\subsection{The circular cut}

For fixed \(p\), abbreviate \(G_p,G'_p\) by \(U,U'\). Translate
\(w\) by differences of two independent draws of
\[
 g^*_r=\sum_{j=0}^u\binom rj c_j,\qquad c_j\in U,\qquad u\in J.
\]
These preserve the prescribed data since \(u<k\). We have
\eqref{eq:cauchy} with \(y\) replaced by \(w\) and only orders
\(j\le u\) present. The value of \(u\) may also be the largest
index at which two longer draws differ.

All \(q\)-periodic \(U\)-valued sequences belong to
\(\ker\Delta^k\). Indeed, for an integer polynomial \(A\),
\begin{equation}\label{eq:diffq}
 \Delta^q=S^q-I+pA(S).
\end{equation}
On these sequences \(\Delta^{aq}=0\), since \(p^aU=0\).
Condition on the coset of this subgroup containing \(w\), so its
remaining random part consists of \(q\) independent uniform
elements of \(U\), repeated with period \(q\).

Choose an interval of residues \(I\subset[0,q)\) of length at most
\(q/128\) with constant \(\lambda_r=\lambda\). Use the periodic
variables at \(r\in I\) and at \(t+u\bmod q\), \(t\in I\), as
the two sets \(X,Y\) of Lemma~\ref{lem:convolution}, in that order
on the circle. Condition on all the others. Since \(u\ge q/8\)
and \(2u+|I|<q\), a forward interval of order at most \(u\)
meeting both sets must start in the first and end in the second.
It runs from \(r\) to \(t+u\), with \(t\le r\) and order
\(j=u+t-r\), unwrapping across zero if necessary. Its copies
have starts \(r+hq\) and ends \(t+u+hq\) for \(0\le h<\lambda\),
by the definition of \(\lambda_t\).

Each copy has the same linear form on the periodic variables,
with endpoint coefficients \((-1)^j,1\). The offsets can differ.
Adding the phases of these copies gives a single function of
that form. The proof of Lemma~\ref{lem:convolution} now applies
without change to these functions. For an individual interval
the offsets may be read directly from the actual values
\((\Delta^j w)_{r+hq}\), up to a translation in \(U\) common to
all copies. Such a translation affects neither the maximum
second difference of the combined phase nor the variance of a
combined real error on \(U\). Thus the events used below to
bound the operator norms are measurable before the periodic
variables are revealed.

We give two facts about the offsets. First fix \(j\le u\).
Among any \(M\) candidate starts \(r\) with \(\lambda\) copies
at this order, one can choose \(\gg_G M\) such that the \(U'\)
components at all these copies are independent and uniform.
For each prime \(b\ne p\) dividing \(m\) let \(R_b\) be the
largest power of \(b\) at most \(k-j\). This is \(\gg_G n\).
For large \(n\) the \(\lambda\) positions of one start are
distinct modulo \(R_b\), since \(q\) is prime to \(b\).
Select starts greedily to keep all the positions distinct
modulo every such \(R_b\). Each choice excludes only \(O_G(1)\)
others. On the \(b\)-primary component the uniform layer law
allows independent binomial coefficients of degrees \(0\)
through \(R_b-1\). The evaluation matrix of these polynomials
modulo \(b\) depends only on the position modulo \(R_b\), by
\((1+X)^{R_b}=1+X^{R_b}\) in characteristic \(b\). On the full
residue set it is triangular with diagonal one. Its determinant
is a unit on the \(b\)-primary group, giving the independence.
For any chosen coset \(x+U\), a positive fraction of the \(M\)
starts therefore have every copy in that coset, except with
probability \(O_G(e^{-c_G M})\) for some \(c_G>0\). Indeed the
success probability on the selected trials is \(|U'|^{-\lambda}\).
The exponential estimate follows by applying Markov's inequality
to the exponential of minus the number of successes.

Second, at \(j=u\), we can add to the \(U\) components of the
offsets the independent random sequences
\begin{equation}\label{eq:offsetvar}
  \sum_{b=0}^{D_0-1}\binom hb V_{r,b}\qquad
    (0\le r<q,\ 0\le h<\lambda_r),
\end{equation}
with all \(V_{r,b}\) independent uniform in \(U\). This preserves
the layer law. The sequence on the original index \(r+hq\)
is killed by \((S^q-I)^{D_0}\), hence by
\(\Delta^{(D_0+a-1)q}\) by~\eqref{eq:diffq} and the binomial
expansion. The exponent is at most \(k-u\). No independence
between different orders is needed here.

\subsection{Sums of translated functions}

For \(u\in J\) put \(P'=P/q\). A tuple \((t_h)_{0\le h<\lambda_r}\)
in \(U\) will be called compatible at \((u,r)\) if, whenever
\(h\equiv h'\pmod{P'}\), the difference \(t_h-t_{h'}\) modulo
\(pU\) equals the difference of the \(U\) components at
\(r+hq,r+h'q\) in \(\Delta^u w\), modulo \(pU\). This condition
depends only on the prescribed data. Indeed two realizations
of the layer differ by an element of \(\ker\Delta^s\), which
modulo \(pU\) is \(P\)-periodic since \(P\ge s\). In particular
common translations do not affect compatibility.

For a function \(D:U\to\mathbb T\) write
\(\|D\|_{\mathbb T}=\max_x|D(x)|_{\mathbb T}\).
The next lemma prevents cancellation in the sum over the copies.

\begin{lemma}\label{lem:survival}
Let \(\sum_{x\in U}D(x)=0\) in \(\mathbb T\). For a positive
fraction of the pairs \((u,r)\), \(u\in J,\ 0\le r<q\), every
compatible tuple satisfies
\begin{equation}\label{eq:survival}
 \max_{Y,V_0,\ldots,V_{D_0-1}\in U}
 \left|\sum_{h<\lambda_r}
    D\left(Y+t_h+\sum_{b<D_0}\binom hb V_b\right)\right|_{\mathbb T}
 \gg_G \|D\|_{\mathbb T}.
\end{equation}
The fraction and the implied constant are independent of \(D\).
\end{lemma}
\begin{proof}
At each pair choose an arbitrary compatible tuple. We show
first that even after removing at most \(\epsilon_G |J|q\)
pairs, the vanishing of all the remaining sums implies \(D=0\),
for some \(\epsilon_G>0\). For small enough \(\epsilon_G\) we
retain a pair with \(p\nmid\lambda_r\). Setting all \(V_b=0\)
shows that \(D\) is killed by the integer matrix
\(\sum_h T_{t_h}\), where \(T_t\) is translation by \(t\) on
functions on \(U\). Its determinant is prime to \(p\), since
modulo \(p\) its \(p^a\)-th power is \(\lambda_r I\). Thus the
common kernel is finite of order prime to \(p\). If it is
nontrivial, it contains a nonzero element of some prime order
\(\ell\ne p\).

Identify the \(\ell\)-torsion in the circle with the additive
group of \(\mathbb F_\ell\) and work over its algebraic closure.
As \(\ell\nmid |U|\), the multiplicative characters of \(U\)
give a basis, by character orthogonality. The nonzero element
has a nonzero coefficient at some character \(\xi\) of order
\(p^b>1\), because its coordinate sum vanishes. Take that
coefficient in \(Y\) in the vanishing sums, then separate the
characters in the independent variables \(V_i\). This gives
\begin{equation}\label{eq:rootvanish}
 \sum_{\substack{0\le h<\lambda_r\\h\equiv h_0\pmod{p^{b-1}P'}}}
                  \xi(t_h)=0
\end{equation}
for every class in every retained pair. Indeed the vectors
\((\binom hi)_{i<D_0}\) agree modulo \(p^b\) exactly when the
indices agree modulo \(p^{b-1+\lceil\log_p D_0\rceil}\).
This is the first differing coefficient calculation following
\eqref{eq:latecov}, applied to \(1+X\) and \(D_0\ge2\).

For \(b\ge2\), among the indices \(0,\ldots,L-1\) there are
\(\gg_G n\) singletons modulo \(p^{b-1}P\), since \(4P-L\ge q/128\).
For \(b=1\) this also holds when \(L<2P\). Each singleton
contradicts~\eqref{eq:rootvanish} at its pair \((u,r)\), and a
pair accounts for only \(O_G(1)\) indices. Hence in these cases
a positive fraction must have been removed.

It remains to consider \(b=1\) and \(2P<L<4P\). Choose a
primitive \(p\)-th root \(\zeta\) in the algebraic closure and
write \(\xi=\zeta^\varphi\) with
\(\varphi:U\to\mathbb F_p\) additive. Extend \(\varphi\) by
zero on \(U'\) and put
\[
 A_{j,t}=\varphi((\Delta^j w)_t).
\]
We may use a single realization of \(w\) throughout, since
compatibility fixes the differences between the exponents in
each class modulo \(P\). If~\eqref{eq:rootvanish} holds at a
pair, then the sum of \(\zeta^{A_{u,t}}\) over every such
class at that pair vanishes.

\smallskip
\noindent\emph{Pairs and triples, \(2P<L<3P\).}
For a class of size two, vanishing requires
\[
 A_{u,t+P}-A_{u,t}=
 \begin{cases}
   1 &\text{if }p=2,\\
   0 &\text{if }p\text{ is odd and }\ell=2 .
 \end{cases}
\]
If \(p,\ell\) are both odd, two \(p\)-th roots cannot sum to
zero, giving the required contradiction at once.

When \(p=2\), take consecutive \(u,u+1\in J\) and
\(P-q/256\le t<P-1\). The classes at \((u,t),(u,t+1)\) and
\((u+1,t)\), with starts now read modulo \(P\), all have size
two. The three required differences cannot all be one, since
the last is the difference of the first two.

For odd \(p\) and \(\ell=2\), let \(d_0\) be the largest power of
\(p\) at most \(\min(|J|/2,q/256)\). We have \(d_0\gg_G n\).
Take \(u,u+d_0\in J\) and \(P-d_0\le t<P\).
If the two pair classes at this \(t\) both have zero difference,
then
\[
 A_{u,t+d_0+P}=A_{u,t+d_0}
\]
since \(\Delta^{d_0}=S^{d_0}-I\) over \(\mathbb F_p\).
These are the last two entries of the triple class starting at
\(t+d_0-P\) at order \(u\). Their powers of \(\zeta\) cancel
in characteristic two, leaving the first term nonzero.

\smallskip
\noindent\emph{Triples and quadruples, \(3P<L<4P\).}
Choose the largest power \(d_0\) of \(p\) at most
\(\min(|J|/4,q/256)\) and put \(e=d_0/p\), also a positive
power of \(p\) for large \(n\). Choose
\[
 u,u+d_0+e\in J,\qquad P-d_0\le t\le P-3d_0/4 .
\]
For all these orders, \(t\) and \(t+e\) start triple classes
because \(L-3P\le P-q/128\). The three positions beginning at
\(t+d_0\) with spacing \(P\) are the last three of the quadruple
class starting at \(t+d_0-P\), since \(L-3P\ge q/128\).

For \(v\in J\) and the indicated starts write
\[
 B_v(y)=\big(\zeta^{A_{v,y+iP}}\big)_{i=0,1,2},\qquad
 X_v(y)=B_v(y)/\zeta^{A_{v,y}} .
\]
Use coordinatewise products of triples. For \(h=e,d_0\) the
identity \(\Delta^h=S^h-I\) in characteristic \(p\) gives
\[
 X_v(t+h)=X_v(t)X_{v+h}(t).
\]
Suppose that no pair corresponding to the classes used below
has been removed, so that~\eqref{eq:rootvanish} holds for them.
Put \(\mathcal X_j=X_{u+je}(t)\) for \(0\le j\le p+1\). Each \(\mathcal X_j\)
has coordinate sum zero, as does \(\mathcal X_j\mathcal X_{j+1}\) for \(0\le j\le p\),
by the triples at \(t+e\). In contrast, \(\mathcal X_0\mathcal X_p\) and
\(\mathcal X_1\mathcal X_{p+1}\) have nonzero coordinate sum. Each comes from the
last three entries of a vanishing quadruple, whose omitted entry
is nonzero.

Write consecutive triples as \((1,x,-1-x)\) and
\((1,y,-1-y)\). Their product has coordinate sum zero precisely
when
\begin{equation}\label{eq:tripletransition}
 2+x+y+2xy=0 .
\end{equation}
For \(\ell=3\) this is equivalent to \((1-x)(1-y)=0\), so at least one of
\(\mathcal X_0,\mathcal X_1\) is \((1,1,1)\). This contradicts one of the two
nonzero sums. For \(\ell\ne3\) the equation determines \(y\)
uniquely from \(x\) whenever a solution exists, since the two
linear polynomials \(1+2x\) and \(2+x\) have no common root.
By symmetry \(\mathcal X_{j+2}=\mathcal X_j\). If \(p\) is odd, then \(\mathcal X_p=\mathcal X_1\),
contradicting the nonzero sum for \(\mathcal X_0\mathcal X_p\). If \(p=2\) and
\(\ell\ne3\), three signs cannot sum to zero in characteristic
\(\ell\ne2\). This proves the contradiction in all cases.

In each argument there are \(\gg_G n^2\) choices of \((u,t)\).
Every choice forces at least one removed pair \((j,r)\), by
reducing the relevant class starts modulo \(q\). Each removed pair
can account for only \(O_G(1)\) choices. Indeed the shifts of
order and start form a fixed list of bounded size and \(n/q=O_G(1)\).
This proves the kernel assertion for sufficiently small
\(\epsilon_G\).

Finally, all sums in~\eqref{eq:survival} are integer linear forms
on a fixed torus, drawn from a finite list depending only on
\(G\). Whenever their joint kernel with the coordinate sum is
trivial, each coordinate is an integer combination of the
forms and the coordinate sum. This follows by Smith reduction
of the matrix of forms, since no free column or nonunit
invariant factor can occur. There is a uniform bound on the
coefficients, by finiteness. At each pair choose a tuple
minimizing the maximum in~\eqref{eq:survival}. Removing the
pairs where that maximum is at least a sufficiently small
fixed multiple of \(\|D\|_{\mathbb T}\) must remove more than
\(\epsilon_G |J|q\) pairs when \(D\ne0\). This proves the lemma.
\end{proof}

\subsection{The outer frequencies}

We show that for some sufficiently small constant \(c_0>0\)
and sufficiently large \(K_0\), depending only on \(G\),
\begin{equation}\label{eq:pastfar}
 |\Phi(f)|\le n^{-4m}\qquad
 \text{if }\quad \tau\ge c_0/\log n\quad\text{or}\quad
 \tau<c_0/\log n,\ \eta\ge K_0\log n/n .
\end{equation}

Suppose first that \(\tau\ge c_0/\log n\). There are a prime
\(p\mid m\), a coset \(x+U\) with \(U=G_p\), and
\(a_1,a_2,\gamma\in U\) such that
\[
 D(X)=\delta_{a_1}\delta_{a_2}\delta_\gamma f(x+X)
 \quad(X\in U),\qquad \|D\|_{\mathbb T}\gg_G\tau .
\]
To see this, first suppose that all the third differences
internal to each primary coset vanish. Each second difference
there is constant on the coset and biadditive in its directions.
For \(v\in G_p\), summing the increments along \(p^a\) steps
in direction \(v\) gives
\[
 p^a\delta_v f(y)+\binom{p^a}{2}\delta_v^2 f(y)=0 .
\]
Since \(p^a\delta_v^2 f(y)=0\), the first differences in that
direction are killed by \(p^a\) for odd \(p\) and by \(2p^a\)
for \(p=2\). A mixed second difference across two different
primary components is therefore killed by coprime integers and
vanishes. All third differences vanish by decomposing the
directions into primary components. The quantitative implication
follows again by Smith reduction. An integer form vanishing on
the kernel of a system on a torus is an integer combination
of the defining forms, as is seen on each diagonal factor by
testing its torsion points and on each free coordinate.

Apply Lemma~\ref{lem:survival} to this \(D\), whose sum is zero.
For \(\gg_G n\) orders \(u\) there are \(\gg_G n\) favorable
starts. These sets are determined before sampling \(w\).
In the translations take independent uniform choices of zero
or \(\gamma\) at these orders, with the other coefficients zero.
Except with probability exponentially small in \(n\), the
highest differing index \(u\) exists. For this \(u\) use the
circular cut with singleton blocks, choosing \(I\) of constant
\(\lambda\) containing \(\gg_G n\) favorable starts. This is
possible by subdividing the two intervals of constant
\(\lambda_r\) into a bounded number of shorter intervals.

Except with probability \(O_G(e^{-c_G n})\), a positive fraction
of these starts have all offsets in \(x+U\), by the independence
on \(U'\) proved above. Using~\eqref{eq:offsetvar} at those starts,
the combined function
\[
   X\longmapsto\sum_{h<\lambda}\delta_\gamma f(x+X+t_h)
\]
has maximum second difference \(\gg_G\tau\) with probability
bounded below at each start, independently given the original
offsets. Indeed at least one choice of the \(D_0\) increments
works by~\eqref{eq:survival}, and \(D_0\) is bounded. Here \(t_h\)
denotes the offset in \(U\) after the randomization. This proves
the same positive fraction assertion for the actual layer law,
again with exponentially small exceptional probability. Replacing
\(\gamma\) by \(-\gamma\) only translates and negates the function.
By the chordal distance argument of Case~1 of
Proposition~\ref{cor:far}, each of these singleton operators has
norm at most \(1-c_G\tau^2\). The product estimate and
\eqref{eq:cauchy} give the first bound of~\eqref{eq:pastfar}.

Suppose next that \(\tau<c_0/\log n\) and
\(\eta\ge K_0\log n/n\). By~\eqref{eq:variance}, for some
\(p,x,\gamma\) with \(U=G_p,\ \gamma\in U\) we have
\[
 \sigma_U(\delta_\gamma h_0(x+\cdot))\gg_G\eta ,
\]
where \(\sigma_U\) is standard deviation under uniform measure on
\(U\). Indeed a difference in a general direction is a sum of
translates of differences in primary directions. Each of the
latter has mean zero on every coset of its primary subgroup.
Also \(\|h_0\|_\infty\le2\sqrt m\,\eta\).

Choose \(u\in J\) and an interval \(I\) of length
\(\lfloor q/128\rfloor\) with constant \(\lambda\) prime to
\(p\). In the translations use independent uniform coefficients
in \(U\) for all indices \(0,\ldots,u\). Use blocks of length
\[
 b=\lfloor c_1/\eta\rfloor ,
\]
where \(c_1>0\) is a sufficiently small group-dependent constant.
Ignore any last short block in estimating the norm. We have
\(b=o(q)\) and may require \(b\ge C_G\log n\) for any chosen
\(C_G\) by taking \(c_0\) small. At each order \(u-b<j\le u\),
the shifts \((\Delta^j g)_{r+hq}\) are the same for all copies
of a start. Indeed the binomial expansion has degree less
than \(b\), and \(p^a\mid\binom qv\) for \(1\le v<b\) for large
\(n\), by \(v\binom qv=q\binom{q-1}{v-1}\).
For each start the shifts at these orders are independent
uniform in \(U\) by triangularity.

As in Case~2 of Proposition~\ref{cor:far}, for each start in the
last half of each block a positive fraction of its intervals
have shift \(\gamma\), except on an event of probability
\(O_G(ne^{-c_G b})\). Thus in every full block there are
\(\gg_G b^2\) such intervals. They include \(\gg_G b\) orders
each with \(\gg_G b\) starts, since there are at most \(b\)
of either. For each selected order apply the independence
argument on \(U'\) to its starts. By a union bound, except with
probability \(O_G(n^2e^{-c_G b})\), each block retains
\(\gg_G b^2\) intervals of shift \(\gamma\) with all offsets
in \(x+U\).

For each retained interval, the combined centered error
from~\eqref{eq:round}, as a function on \(U\), has variance
\(\gg_G\eta^2\). In fact it is a sum of \(\lambda\) translates
of the centered function \(\delta_\gamma h_0(x+\cdot)\).
The corresponding sum of translation matrices has nonzero
determinant by the prime-to-\(p\) argument of
Lemma~\ref{lem:survival}. Its smallest singular value is bounded
below uniformly since only finitely many matrices occur.
All combined centered errors, including those for other intervals,
are bounded by \(O_G(\eta)\). The constants and characters
in~\eqref{eq:round} are still removable by multiplication by
separate factors of modulus one.

For clarity, the moment argument of Lemma~\ref{lem:operator}
now gives for the sum \(V\) of centered errors on a block
\[
 \E V^2\gg_G b^2\eta^2,\qquad \E V^4\ll_G b^4\eta^4 .
\]
The variables in these expectations are the two blocks of
periodic variables in \(U\). Distinct intervals give independent
linear forms in pairs by their unit endpoint coefficients, and
within a fixed start the right endpoints give joint independence.
The fourth moment bound follows by taking the row sums in
reverse order of the starts as before. Both conditional means
of \(V\) vanish. The trace estimate of that lemma therefore bounds
the norm by \(\exp(-c_G b^2\eta^2)\) upon choosing \(c_1\)
sufficiently small. There are \(\gg_G n/b\) blocks. After
\eqref{eq:cauchy} the bound is
\[
 |\Phi(f)|\le \exp(-c_G n\eta)+O_G(n e^{-c'_G b})
\]
for positive constants \(c_G,c'_G\). Taking \(c_0\) small and
\(K_0\) large proves~\eqref{eq:pastfar}.

\subsection{Completion and nested prefixes}

\begin{proof}[Proof of Theorem~\ref{thm:past}]
We combine the preceding estimates. For the frequencies with
\(\tau<c_0/\log n,\ \eta<K_0\log n/n\) and nonzero biadditive
part in~\eqref{eq:round}, use the last
\(\lceil48\log n\rceil\) top-row letters exactly as in
Lemma~\ref{lem:longfar}. Each affected layer is now a union of
at most five segments of independent cells for large \(n\),
since \(k\ge(1/4-\delta_G)n\). Thus the variance bound there
has the factor five in place of two, and the normalized
contribution is still \(O_G(n^{-1/8})\).
By~\eqref{eq:pastfar} only the character regions remain.

For~\eqref{eq:tailcf} use the split at \(s_*\). Every dyadic
interval meeting \((s_*,k]\) has \(2N>s_*\gg_G n\).
There are \(O_G(1)\) such intervals and \(w\le2\|z\|\), so
Lemma~\ref{lem:block} gives the same error term. Since \(n\)
is admissible, \(b_{n-2}=T_n-1\equiv-1\pmod m\)
in~\eqref{eq:total}. For every nonzero character the last active
variable is therefore among the final two. Thus the deletion
argument for~\eqref{eq:extra} applies in the late part.
The covariance bounds just proved give~\eqref{eq:mixture}
for this split, with \(w_n(c)=1\).

For \(l<n/3\) take \(j=l\) and apply
Proposition~\ref{prop:mixture} with \(\alpha=1/3\).
For \(n/3\le l\le\alpha_G n\) take \(j=s_*\) as above.
In both cases \(j\le\min(l,n-l)\), so~\eqref{eq:earlycf} and the
argument with \(K_b\) give, for fixed \(B_0\) large enough,
\[
 \Pr_l(\|Z_j\|\le B_0)\gg_G(\det(I+H_j))^{-1/2}
   \gg_G \big(1+(l/n)^2\log(1+l)\big)^{-d_*/2},
\]
using~\eqref{eq:primarydet} in the second step.
The eigenvalue bounds on \(\Gamma_j\) give \(g_{\Gamma_j}(x-Z_j)
\gg_G\exp(-C_G\|x\|^2)\) on that event, for all \(x\).
At the balanced vector \(\|x_l(c)\|^2\le D_l/n^2\).
Choose \(\epsilon_G\) with \(C_G\epsilon_G\le1/16\).
The resulting main term in~\eqref{eq:mixture} is at least
a constant times \(n^{-1/16}(1+\log n)^{-d_*/2}\), which
dominates the \(O_G(n^{-1/8})\) error. Multiplication by
\(m^{n-l}/n^d\) gives~\eqref{eq:pastcount}.
\end{proof}

\begin{corollary}\label{cor:nested}
Fix \(G\). For every increasing sequence of sufficiently large
admissible sides with \(n_{i+1}\ge n_i/\alpha_G\), there is
an infinite word with balanced prefixes at all those sides.
In particular the ratio \(4/3\) suffices.
\end{corollary}
\begin{proof}
Start with any balanced word at the first side, which exists
by Theorem~\ref{thm:main}. Apply Theorem~\ref{thm:past}
successively with \(D_l=0\), keeping every earlier letter.
\end{proof}
\section{The Prefix of a Random Balanced Word}\label{sec:profile}

We now take \(n\) through the admissible sides for a fixed \(G\).
Write \(\mathcal U_l\) for uniform measure on \(G^l\), and \(\nu_{n,l}\)
for the law of the first \(l\) letters of a uniformly chosen
balanced word of length \(n\). These measures have density ratio
\[
 R_{n,l}(p)=\frac{\nu_{n,l}(p)}{\mathcal U_l(p)}
   =\frac{m^l N_G(n\mid p)}{N_G(n)} .
\]
Recall the squared deviation \(D_l=D_l(p)\) of the prefix
from Section~\ref{sec:prescribed}. Put
\(\theta=l/n\) and \(a=1-\theta^2\).

\begin{theorem}\label{thm:profile}
Let \(k=n-l\) and let \(F_d\) be the distribution function of a
chi-squared variable with \(d=m-1\) degrees of freedom.
Uniformly for \(k\ge n/(\log n)^2\),
\begin{equation}\label{eq:meanprofile}
 \E_{\mathcal U_l}\left|R_{n,l}(p)
     -a^{-d/2}\exp\left(-\frac{mD_l(p)}{a n^2}\right)\right|
     \ll_G n^{-1/6}(\log n)^{2d+8}.
\end{equation}
If \(k\log n/n\to\infty\), a proportion \(1-o(1)\) of the prefixes
have balanced completions. If \(k\sim c n/\log n\) for \(c>0\),
the lower limit of this proportion is at least \(F_d(2c/3)\).
For \(0<t<1\) put \(h(t)=-d\log(1-t^2)/t^2\) and
\begin{equation}\label{eq:tvfunction}
 \mathcal V_d(t)=F_d(h(t))-F_d((1-t^2)h(t)).
\end{equation}
Set \(\mathcal V_d(0)=0\) and \(\mathcal V_d(1)=1\).
Uniformly for \(0\le l\le n\),
\begin{equation}\label{eq:tvprofile}
 \|\nu_{n,l}-\mathcal U_l\|_{\rm TV}=\mathcal V_d(l/n)+o(1).
\end{equation}
\end{theorem}

\subsection{Weighted Fourier inversion}\label{app:meanproof}

The free fraction \(k/n\) may tend to zero. We work under the
unconditional law and keep a bounded function of the first \(l\)
letters in the Fourier integral. Put \(W_*=(\log n)^2/n\) and use
the maximum distance to zero on \(\mathbb T^d\).

\begin{lemma}\label{lem:weightedfar}
Suppose \(m\mid T_n\), \(k=n-l\ge n/(\log n)^2\), and \(Y\) is a
complex function of the first \(l\) letters with \(|Y|\le1\).
For \(f:G\to\mathbb T\) with \(f(0)=0\) put
\(\Phi_Y(f)=\E[Y\exp(\mathrm i\sum_{i+j<n}f(a_{i,j}))]\).
Then uniformly in \(Y\),
\[
 n^d\int_{\|f\|_\infty>2\sqrt m\,W_*}|\Phi_Y(f)|\,df
       \ll_G n^{-1/2}(\log n)^{2d+2}.
\]
\end{lemma}
\begin{proof}
Reverse the top row. This reverses each row of the triangle,
leaving the sum unchanged, and makes \(Y\) a function of the
last \(l\) letters. In the reflected boundary coordinates take
\(g_i^*=\sum_{j=0}^u\binom ij c_j\) with \(u<k\).
The change in letter \(j\) is \((\Delta^j g^*)_0\), equal to
\(c_j\) for \(j\le u\) and zero thereafter. Thus the translation
preserves \(Y\). Average over \(g^*\) before applying
Cauchy--Schwarz to remove \(Y\), using \(\E|Y|^2\le1\).
This gives~\eqref{eq:cauchy} with \(\Phi_Y\) on the left and
unconditional expectation on the right.

Use the parameters of Proposition~\ref{cor:far}. For
\(\tau\ge\tau_0\), take the random coefficients in Case~1
on \([\lceil k/8\rceil,\lfloor k/4\rfloor]\).
The singleton estimate gives
\[
 |\Phi_Y(f)|\le e^{-k\tau_0^2/(1600m)}+2^{-k/18}
                  \ll_G n^{-4m}.
\]
Henceforth \(\tau<\tau_0\), so~\eqref{eq:round}
and~\eqref{eq:variance} apply.

For \(\eta\ge W_*\), take \(u=\lfloor k/3\rfloor\) and independent
uniform coefficients at \(0,\ldots,u\). For large \(n\),
\[
 q=\lfloor1/(256\eta)\rfloor,\qquad
 1024m\log n\le q\le k/256\le u/2,\qquad q\eta\ge1/512.
\]
In each of \(\lfloor n/(3u)\rfloor\) disjoint consecutive
intervals of length \(3u\) select the first \(2u\) coordinates.
Condition on all unused coordinates. Each term in \(Z(y,g)\)
has span at most \(u\), so it meets at most one selected set. For fixed \(g\) the conditional average therefore
factors up to a constant phase. Apply Lemma~\ref{lem:convolution}
in each interval with blocks of size \(q\), bounding a final
short block by one. In total we have
\(\lfloor n/(3u)\rfloor\lfloor u/q\rfloor\ge n/(12q)\)
full blocks.
For each fixed start the shifts are independent and uniform by
the triangular calculation of Case~2. A union bound over at most
\(n\) starts gives the hypotheses of Lemma~\ref{lem:operator}
on every full block except with probability at most \(ne^{-q/32}\).
This requires no independence between intervals for the shifts.
Taking square roots in~\eqref{eq:cauchy} gives, for some \(c_G>0\),
\[
 |\Phi_Y(f)|\le e^{-c_G n\eta}+\sqrt n\,e^{-q/64}
                \ll_G n^{-4m}.
\]

If \(\eta<W_*\) and \(P\ne0\) in~\eqref{eq:round}, use Case~4
with \(h=\lceil256m\log n\rceil<k\).
The bound \(b_I\le2h\eta\le2hW_*=o(1)\) gives
\[
 |\Phi_Y(f)|\le e^{-n/(16h)}+2^{-\lfloor h/2\rfloor/2}
                \ll_G n^{-4m}.
\]
It remains to treat \(\eta<W_*\) and \(P=0\), so \(f=\chi+h_0\) with
\(\chi\in\widehat G\), \(\sigma(h_0)\le\eta/\sqrt2\) and
\(\|h_0\|_\infty\le2\sqrt m\,W_*\).
Outside the stated box \(\chi\ne0\). Return to the original
orientation. In the phase keep \(\chi(A)\) and replace the terms
\(h_0(a_{i,j})\) with \(i+j\ge n-2\) by their common mean.
The remaining perturbation and \(Y\) depend only on the first
\(n-2\) letters. The average over \(x_{n-2}\) vanishes, since
\(b_{n-2}=T_n-1\equiv-1\pmod m\) in~\eqref{eq:total}.
The \(2n-1\) replaced terms are pairwise independent. Since
\(|e^{\mathrm i t}-1|\le |t|\), the cost is bounded by the
standard deviation of their sum, \(\sqrt{2n-1}\,\sigma(h_0)\).
These character neighborhoods have total volume \(O_G(W_*^d)\).
Their normalized contribution is \(O_G(n^d W_*^d\sqrt n\,W_*)\),
and the other regions contribute \(O_G(n^{d-4m})\).
\end{proof}

\begin{proof}[Proof of~\eqref{eq:meanprofile}]
Let \(B_n\) denote balance and let \(Y\) be as in
Lemma~\ref{lem:weightedfar}. In the original boundary coordinates put
\[
 A_l=\frac{c^{(l)}-(T_l/m)\mathbf1}{n},\qquad
 V_{n,l}=\frac{T_n-T_l}{n^2}\Sigma .
\]
Here \(c^{(l)}\) is random. Write
\(\epsilon_n=n^{-1/6}(\log n)^{2d+8}\).
For \(k\ge n/(\log n)^2\) we first prove
\begin{equation}\label{eq:weightedprofile}
 n^d\E[Y\mathbf1_{B_n}]=
      \E[Yg_{V_{n,l}}(A_l)]+O_G(\epsilon_n).
\end{equation}

For the frequencies near zero, use the variables in
\eqref{eq:layer} and Lemma~\ref{lem:block} with no letters
fixed. In this indexing the first \(l\) layers give \(A_l\).
The remaining layers can be estimated with the initial factor
\(Y\exp(\mathrm i z\cdot A_l)\), which is measurable with
respect to the first \(l\) boundary variables. Thus
\[
 \E\!\left[Y e^{\mathrm i z\cdot (C-(T_n/m)\mathbf1)/n}\right]
 =\E[Y e^{\mathrm i z\cdot A_l}] e^{-z^{\mathsf T}V_{n,l}z/2}
   +O_G\big((\|z\|^2+\|z\|^4)n^{-1/6}\big).
\]
Indeed the unconditional layer variances in direction \(z\)
are \(s\sigma(z)^2/n^2\). Intersect \((l,n]\) with the dyadic
intervals \([N,2N)\) and apply the lemma in succession, using
all preceding factors as the initial factor in each application.
The error sums as in~\eqref{eq:tailcf}, here with \(w=N\|z\|/n\)
even in the first interval.

Lemma~\ref{lem:weightedfar} bounds the contribution outside
\(\|f\|_\infty\le2\sqrt m\, W_*\) by \(O_G(\epsilon_n)\).
Inside this box put \(z=n f\) using the real representatives near
zero. The integrated error from the layer estimate is
\(O_G(n^{-1/6}(nW_*)^{d+4})=O_G(\epsilon_n)\).
Since \(V_{n,l}\ge(k/(2n))\Sigma\), the Gaussian tail outside
\(\|z\|_\infty\le2\sqrt m\,n W_*\) is bounded by
\[
 C_G(n/k)^{d/2}\exp(-c_G kn W_*^2)=o_G(\epsilon_n),
\]
using \(kn W_*^2\ge(\log n)^2\). Fourier inversion now
gives~\eqref{eq:weightedprofile}.

In fact \(V_{n,l}=(a/2)(1+1/(n+l))\Sigma\).
Replacing this by \(a\Sigma/2\) costs \(O_G(a^{-d/2}/n)\)
uniformly in the density, by scaling and differentiating the
Gaussian in its scalar variance parameter. This is \(o_G(\epsilon_n)\)
since \(a\ge k/n\ge(\log n)^{-2}\).
The resulting density at \(A_l\) is
\[
 g_{a\Sigma/2}(A_l)=\gamma_m(0)a^{-d/2}
                 \exp\left(-\frac{mD_l(p)}{a n^2}\right).
\]
Divide~\eqref{eq:weightedprofile} by
\(n^d\Pr(B_n)=\gamma_m(0)(1+O_G(1/n))\), by
Theorem~\ref{thm:second}. Since \(a^{-d/2}\le(\log n)^d\),
this normalization costs \(o_G(\epsilon_n)\). Taking \(Y\)
to be the sign of the difference in~\eqref{eq:meanprofile}
proves that estimate.
\end{proof}

\subsection{Completions and total variation}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:profile}]
Write
\(\epsilon_n=n^{-1/6}(\log n)^{2d+8}\).
For any fixed \(0<\rho<1/6\), on the event
\(mD_l/n^2\le \rho a\log n\) the approximation to the ratio
is at least \(n^{-\rho}\). Thus
\begin{equation}\label{eq:missingprofile}
 \mathcal U_l\{N_G(n\mid p)=0\}
 \le \mathcal U_l\{mD_l/n^2>\rho a\log n\}
            +O_G(n^\rho\epsilon_n).
\end{equation}
Pairwise independence gives
\(\E_{\mathcal U_l}D_l=(1-1/m)T_l\). If \(k\log n/n\to\infty\),
the first probability tends to zero by Markov's inequality.

To handle the critical case, let \(S_d\) have distribution
function \(F_d\). Whenever \(l\to\infty\), under \(\mathcal U_l\)
we have
\[
 Y_l=\frac{c^{(l)}-(T_l/m)\mathbf1}{l}
       \ \Rightarrow\ \mathcal N(0,\Sigma/2).
\]
Indeed, at each fixed frequency \(z\), Proposition~\ref{prop:central}
applies at side \(l\) with the trivial character for all sufficiently
large \(l\). Its variance \(T_l\sigma(z)^2/l^2\) tends to
\(\sigma(z)^2/2\), so the continuity theorem gives the claim.
No admissibility condition on \(l\) is needed. The omitted deviation
at zero is minus the sum of the other deviations. Hence
\(\Sigma^{-1}=m(I+\mathbf1\mathbf1^{\mathsf T})\) gives
\[
 \frac{mD_l}{l^2}=Y_l^{\mathsf T}\Sigma^{-1}Y_l
          \ \Rightarrow\ S_d/2 .
\]
If \(k\sim c n/\log n\), then \(l/n\to1\), so \(mD_l/n^2\)
has the same limit in distribution. Since \(a\log n\to2c\)
and \(n^\rho\epsilon_n\to0\), continuity of \(F_d\)
in~\eqref{eq:missingprofile} gives a lower limit of at least
\(F_d(4\rho c)\) for the proportion with completions.
Letting \(\rho\uparrow1/6\) gives \(F_d(2c/3)\).

To evaluate the distance, take any sequence with \(l/n\to t<1\).
For \(t=0\), \(D_l/n^2\) tends to zero in mean. For \(0<t<1\),
the limit just proved gives \(mD_l/n^2\Rightarrow t^2 S_d/2\).
In both cases \(a\) stays bounded away from zero, so the
approximating ratios in~\eqref{eq:meanprofile} are uniformly bounded.
By~\eqref{eq:meanprofile} and convergence in distribution,
\(\tfrac12\E_{\mathcal U_l}|R_{n,l}-1|\) tends to
\(\tfrac12\E|L_t-1|\), where
\[
 L_t=(1-t^2)^{-d/2}\exp\left(-\frac{t^2S_d}{2(1-t^2)}\right).
\]
Weighting the chi-squared density by \(L_t\) gives the density
of \((1-t^2)S_d\), so \(\E L_t=1\). For \(0<t<1\) we have
\(L_t>1\) precisely when \(S_d<(1-t^2)h(t)\). Integration on
this interval gives \(\E(L_t-1)_+=\mathcal V_d(t)\).
This is the claimed limiting total variation distance.

We also have \(\mathcal V_d(t)=\E(1-L_t)_+\), continuous through \(t=1\)
by dominated convergence since \(L_t\to0\) almost surely there.
If \(l/n\to1\), projection onto the first \(\lfloor t n\rfloor\)
letters for any fixed \(t<1\) gives a lower limit at least
\(\mathcal V_d(t)\). Let \(t\uparrow1\). This proves convergence
along every sequence with a limiting proportion, hence uniformity
by compactness of \([0,1]\).
\end{proof}

\subsection{Three sharp thresholds}

\begin{corollary}\label{cor:twoscales}
For fixed \(G\), as \(n\) tends to infinity through admissible
sides, the following equivalences hold for \(0\le b_n\le n\).
\begin{align*}
 \Delta_n(b_n)\to0
   &\quad\Longleftrightarrow\quad b_n=o(n/\sqrt{\log n}),\\
 \max_{l\le b_n,\ p\in G^l}|R_{n,l}(p)-1|\to0
    &\quad\Longleftrightarrow\quad b_n=o(\sqrt n),\\
 \max_{l\le b_n}\|\nu_{n,l}-\mathcal U_l\|_{\rm TV}\to0
    &\quad\Longleftrightarrow\quad b_n=o(n).
\end{align*}
The first equivalence also holds with \(n\) ranging over all sides.
\end{corollary}
\begin{proof}
If \(b_n=o(n/\sqrt{\log n})\) then \(t_n=o(1)\) in
Theorem~\ref{thm:critical}, so \(\Delta_n(b_n)\to0\).
Otherwise, along a subsequence, lengths
\(\lfloor a n/\sqrt{\log n}\rfloor\) are allowed for some fixed
\(a>0\). At those lengths the right side of~\eqref{eq:critical}
has a positive limit since \(G\) has a character of prime order.
This argument works on either sequence of sides.

The function \(\mathcal V_d\) vanishes only at zero, since
\(L_t\) is nonconstant for \(0<t<1\). This proves the assertion
about total variation by~\eqref{eq:tvprofile} and projection.

For the pointwise assertion write \(b=b_n\). In fact for
\(b=o(n)\) we have the asymptotic formula
\begin{equation}\label{eq:worstprefix}
 \max_{\substack{l\le b\\ p\in G^l}}|R_{n,l}(p)-1|
   =1-\exp\left(-\frac{(m-1)T_b^2}{n^2}\right)+o(1).
\end{equation}
For \(b\le n^{2/3}\), the first equivalence at the balanced
vector gives
\(R_{n,l}(p)=\exp(-mD_l(p)/n^2)+o(1)\) uniformly in this range.
Since the full multiplicities are nonnegative and sum to \(T_l\),
\[
 D_l(p)\le(1-1/m)T_l^2\le(1-1/m)T_b^2 .
\]
Equality throughout holds for the zero prefix of length \(b\).
For \(n^{2/3}<b=o(n)\) that same prefix at length
\(\lfloor n^{2/3}\rfloor\) gives a lower bound \(1-o(1)\)
on the maximum. On the other hand~\eqref{eq:mixture} and
\eqref{eq:latecov} give
\[
 0\le R_{n,l}(p)\le g_\Gamma(0)/\gamma_m(0)+o(1)=1+o(1)
\]
uniformly through \(l=b\). This proves~\eqref{eq:worstprefix}.
In particular for \(b/\sqrt n\to c<\infty\) the limit is
\(1-e^{-(m-1)c^4/4}\). Whenever \(b_n\) fails to be \(o(\sqrt n)\),
a subsequence contains lengths \(\lfloor c\sqrt n\rfloor\)
for some fixed \(c>0\), which already preclude convergence to zero.
\end{proof}
\section{A Finite Test and an Exact Classification}\label{sec:finite}

Theorem~\ref{thm:main} leaves a finite decision for each group.
We count solutions by invariant factors, then specialize to cyclic
groups and use quotients to reduce the classification to
\Tab{tab:frontier}.

\subsection{A partition formula for finite abelian groups}

Let \(n\ge1\) be admissible and \(t=T_n/m\). Associate to the cell
\((i,j)\) the vector \(v_{i,j}\in\Z^n\) of coefficients of
\(X^j(1+X)^i\) in increasing degree, padding by zeros. For a set
partition \(\mathcal P\) of the cells, choose a representative in
each block. Form the integer matrix whose rows are the differences
of each nonrepresentative vector from its block representative.
Let \(r\) be its rank and \(s_1,\ldots,s_r\) its nonzero Smith
invariants. Write
\[
 D_G(\mathcal P)=m^{n-r}\prod_{\nu=1}^r |G[s_\nu]|,
 \qquad G[s]=\{u\in G:su=0\}.
\]
For the cyclic group the factor \(|G[s]|\) is \(\gcd(m,s)\).
Let \(\mathcal D_t\) consist of the partitions whose block sizes
are multiples of \(t\). For a block \(A\) of such a partition put
\(b_A=|A|/t\).

\begin{proposition}\label{prop:finite}
The number of balanced top rows in \(G^n\) is
\begin{equation}\label{eq:partitions}
 N_G(n)=F_G(n)=\sum_{\mathcal P\in\mathcal D_t}D_G(\mathcal P)
 \prod_{A\in\mathcal P}
 \frac{(-1)^{b_A-1}|A|!}{b_A(t!)^{b_A}} .
\end{equation}
\end{proposition}
\begin{proof}
The entries are constant on the blocks of \(\mathcal P\) precisely
when the corresponding system of homogeneous equations holds.
Unimodular row and column operations are invertible over \(G\).
Smith reduction thus gives exactly \(D_G(\mathcal P)\) solutions.

Start with a partition into \(m\) unlabelled blocks of size \(t\).
Among rows constant on these blocks we must count those giving
different values to all blocks. Sum over permutations of the \(m\)
blocks, weighting by the sign and imposing equality within each cycle.
For a given row, the permutations preserving the values form the
product of the symmetric groups of the equal-value classes. Their
sign sum is one for distinct values and zero otherwise. Every
balanced row has exactly one initial partition into its level sets.

Group the sum by the partition after merging each cycle. A resulting
block \(A\) can be divided into \(b_A\) unlabelled blocks in
\(|A|!/((t!)^{b_A} b_A!)\) ways. Each division permits
\((b_A-1)!\) cycles of sign \((-1)^{b_A-1}\). Multiplication gives
\eqref{eq:partitions}.
\end{proof}

For a fixed prefix \(p\) of length \(l\), split the matrix into
its first \(l\) columns \(A_0\) and the remaining columns \(A_1\).
Let \(U A_1 V\) be a Smith reduction with nonzero diagonal
\(s_1,\ldots,s_r\), and set \(b=-U A_0p\). To count completions
in~\eqref{eq:partitions}, replace \(D_G(\mathcal P)\) by
\[
 m^{n-l-r}\prod_{\nu=1}^r
 \bigl(|G[s_\nu]|\mathbf1_{\{b_\nu\in s_\nu G\}}\bigr)
 \prod_{\nu>r}\mathbf1_{\{b_\nu=0\}} .
\]
The indicators test consistency of \(A_1x=-A_0p\), the last
product running over the remaining rows. Each consistent system
has a translate of the kernel as solution set.

\begin{corollary}\label{cor:exact}
For every finite abelian group \(G\) of order \(m\ge2\) the set
\[
 E_G=\{1\le n<B(m):m\mid T_n,\ F_G(n)=0\}
\]
is finite and effectively computable from its invariant factors.
For all \(n\ge0\) a balanced triangle exists exactly when
\begin{equation}\label{eq:criterion}
 m\mid T_n\qquad\text{and}\qquad n\notin E_G .
\end{equation}
In particular it is decidable, given \(G\) alone, whether every
admissible side has a balanced triangle.
\end{corollary}
\begin{proof}
The side zero is empty. Necessity follows by counting. For a positive
admissible side below the cutoff apply Proposition~\ref{prop:finite}.
At and above the cutoff use Theorem~\ref{thm:llt} at the center.
\end{proof}

\begin{corollary}\label{cor:ultimate}
For every finite abelian group of order \(m\ge2\), the indicator
of the sides admitting a balanced triangle has least eventual period
\[
 P(m)=\begin{cases}m,&m\ {\rm odd},\\2m,&m\ {\rm even}.\end{cases}
\]
Its density is \(2^{\omega(m)}/P(m)\), where \(\omega(m)\) counts
the distinct prime divisors of \(m\). The least starting index for
this period is zero if \(E_G\) is empty and \(1+\max E_G\) otherwise.
\end{corollary}
\begin{proof}
Admissibility is equivalent to \(P(m)\mid n(n+1)\).
Each prime power exactly dividing \(P(m)\) must divide one of the
two successive integers. Thus there are \(2^{\omega(m)}\) residue
classes by the Chinese remainder theorem. Theorem~\ref{thm:main}
gives the period and density. If \(p>0\) is any eventual period,
take a sufficiently large multiple \(a\) of \(P(m)\).
The sides \(a-1,a,a+p-1,a+p\) are all admissible. Subtracting
\(T_{a+p-1}\) from \(T_{a+p}\) gives \(m\mid a+p\), so \(m\mid p\).
For even \(m\) the number \(a+p\) is even and \(a+p+1\) is coprime
to \(2m\), whence \(2m\mid a+p\). This proves minimality.
The last exception, if present, is followed one period later
by a realizable side, which proves the assertion about the start.
\end{proof}
\subsection{A single digit for cyclic groups}\label{sec:digit}

For \(m\ge2,\ n\ge1,\ m\mid T_n\), put
\begin{equation}\label{eq:digitparameters}
 t=T_n/m,\quad b=t+1,\quad k=2m-1,\quad
 U=k^{T_n-n},\quad A=m^n+1,\quad Q=Ub^m .
\end{equation}

Order the non-top cells by row, then by column, starting at zero.
Give cell \(v\) of index \(d\) weight \(w_v=k^d\).
On the top row and outside the triangle put \(w_v=0\).
Let \(w_v^+=w_{i+1,j-1}+w_{i+1,j}\) for \(v=(i,j)\), and
\(q_v=m\) on the top row, \(q_v=k\) elsewhere. Define
\begin{equation}\label{eq:singleproduct}
 \mathcal I_{m,n}=
 \prod_{v\in\T_n}
 \left(\sum_{s=0}^{q_v-1}
 A^{(k-1-s)w_v + (s\bmod m)w_v^+ + U b^{s\bmod m}}\right).
\end{equation}

\begin{theorem}\label{thm:digit}
The number of balanced words modulo \(m\) equals the base-\(A\)
digit of \(\mathcal I_{m,n}\) at position \(Q-1\), counted from zero.
In particular, a positive side \(n\) has a balanced triangle if and
only if \(m\mid T_n\) and
\begin{equation}\label{eq:digitcriterion}
 \mathcal I_{m,n}\bmod A^Q\ \ge\ A^{Q-1}.
\end{equation}
\end{theorem}

\begin{proof}
Treat \(A\) as an indeterminate. In each factor choose \(s_v\),
set \(x_v=s_v\bmod m\), and let \(p_v\) be the integer sum of
the two parent labels at a non-top cell. The exponent is
\begin{equation}\label{eq:encoded}
 E=\sum_{v:\,w_v>0}(k-1-s_v+p_v)w_v
       +U\sum_{v\in\T_n} b^{x_v}.
\end{equation}
For fixed top choices this determines every \(s_v\). Indeed
the residue of \(E\) modulo \(k\) determines the first non-top
choice, since \(p_v\) is known. Subtract \(k-1-s_v+p_v\),
divide by \(k\), and repeat. Every coefficient is therefore at most
\(m^n<A\) and survives evaluation as a digit.

For \(E=Q-1\) the first \(T_n-n\) digits in base \(k\) are
\(k-1\). At each step \(s_v=p_v\), since both lie in
\([0,k-1]\). This enforces the triangle rule without a carry.
What remains is
\[
 \sum_{a=0}^{m-1} C_a b^a=b^m-1,\qquad C_a=\#\{v:x_v=a\}.
\]
Every carry in base \(b\) lowers the digit sum by \(b-1\).
The right side has digit sum \(m(b-1)=T_n=\sum_a C_a\),
so there are no carries and every \(C_a=t\). Conversely each
balanced word has a unique choice \(s_v=p_v\) below its top
row, giving \(E=Q-1\).
\end{proof}

For \(m=3,n=2\) the digit at position \(39\) in base ten is
two, for the words \(12,21\). Restricting any top factors to
specified summands counts completions. The position \(Q-1\)
grows exponentially in \(T_n-n\) even at fixed \(m\).
Appendix~\ref{app:arithmetic} gives two alternatives using
shorter integers or successive lifts.
\subsection{One criterion for small orders and short sides}\label{sec:frontier}

Let \(\pi:G\to H\) be a surjective homomorphism and \(p\in G^l\),
\(0\le l\le n\). Projection commutes with adjacent sums. Every
label of \(H\) has \(|\ker\pi|\) preimages, so a balanced triangle
projects to a balanced triangle. Each projected suffix has exactly
\(|\ker\pi|^{n-l}\) lifts before the balance condition is imposed.
Thus
\[
 N_G(n\mid p)\le |\ker\pi|^{n-l}N_H(n\mid\pi p).
\]
For cyclic groups and the empty prefix, realizability therefore
passes to divisors of the order. Among divisors of \(T_n\) we need
only the maximal realizable orders and the minimal excluded ones,
with respect to divisibility.

\begin{theorem}\label{thm:classification}
Let \(m\ge2\), \(n\ge1\) and \(\min(m,n)\le15\).
A balanced triangle modulo \(m\) exists if and only if \(m\mid T_n\)
and no entry in the last column of \Tab{tab:frontier} at side \(n\)
divides \(m\). An unlisted side has no entry.
In particular, for \(2\le m\le15\) the only admissible failures
are \((m,n)=(14,7),(15,5)\).
\end{theorem}

\begin{table}[!htb]
\centering
\begin{tabular}{@{}rrll@{}}
\toprule
Side \(n\)& Cells \(T_n\)& Maximal realizable orders & Minimal exclusions\\
\midrule
5 & 15 & \(3,5\) & \(15\)\\
6 & 21 & \(3,7\) & \(21\)\\
7 & 28 & \(4,7\) & \(14\)\\
8 & 36 & \(9,12\) & \(18\)\\
9 & 45 & \(9,15\) & \(45\)\\
10 & 55 & \(5,11\) & \(55\)\\
11 & 66 & \(6,22\) & \(33\)\\
12 & 78 & \(6,13\) & \(26,39\)\\
13 & 91 & \(7,13\) & \(91\)\\
14 & 105 & \(15,21\) & \(35\)\\
15 & 120 & \(20,24,30\) & \(40,60\)\\
\bottomrule
\end{tabular}
\caption{Classification by divisibility for cyclic groups.
At sides \(1\) through \(4\) all divisors \(m\ge2\) of \(T_n\) occur.}
\label{tab:frontier}
\end{table}

\begin{proof}
For \(m\le15\) and arbitrary \(n\), the cases \(2,4,5,7\)
are known (see Section~\ref{app:small} for witnesses).
Theorem~\ref{thm:odd} covers \(3,9\). For the remaining orders,
a periodic word gives a progression of balanced sides once its
rows recur, its period square has uniform counts, and two
successive sides in the progression have uniform counts beyond
the initial strips. Indeed differencing the array of unit count
vectors by one period in each direction leaves only a finite
rectangle. Summing it telescopes to the period square, so the
second difference of the triangle counts is uniform
(Appendix~\ref{app:cases}).
Proposition~\ref{prop:evenorders}, Theorem~\ref{thm:primes}
and Proposition~\ref{prop:composite} supply the progressions
for \(6,8,10,12\), for \(11,13\), and for \(14,15\), respectively.
Proposition~\ref{prop:exclude} excludes the two exceptional pairs.

For \(n\le4\) every divisor is already covered. For
\(5\le n\le15\), factoring \(T_n\) shows that each divisor
\(m\ge2\) either divides an entry in the third column of its row
or is divisible by one in the fourth, and never both.
Only five maximal orders exceed fifteen.
The five words in Section~\ref{sec:shortsides} realize them.
Among the minimal exclusions above fifteen,
\Tab{tab:reverse} rules out \(21,45,55\), the binary argument
below rules out \(18\), and \Tab{tab:joint} rules out
\(26,33,35,39,40,60,91\). Projection finishes the proof.
\end{proof}

For example, at side eight the divisors of \(9\) and \(12\) give
all realizable orders greater than one. Both remaining divisors
of \(36\) are multiples of \(18\). At side twelve, \(26\) fails
even though each label is required three times.

\subsection{How a binary projection rules out a lift}\label{sec:parityproof}

For \((m,n)=(14,7),(18,8)\), set \(d=m/2\), so \(d\) is odd and \(T_n=4d\).
By the Chinese remainder theorem the projections \(u=x\bmod d\) and
\(y=x\bmod 2\) can be chosen independently. For \(x=u+dz\) as in
Appendix~\ref{sec:sieve}, \(y\equiv u+z\pmod 2\). The cell bits
\(v_{i,j}\cdot y\) involve no carries. Balance requires exactly two
ones in each four-cell class \(S_a\) modulo \(d\), hence \(Ay=0\)
over \(\mathbb F_2\) with rows \(A_a=\sum_{(i,j)\in S_a} v_{i,j}\).

If all four coefficient vectors in one class coincide modulo the row
space of \(A\), the four bits agree for every \(y\in\ker A\), which
is impossible. Scaling by units and reflecting gives seven
representatives modulo seven and \(29\) modulo nine.
The row-space test eliminates all but
\(u=(1,4,3,6,3,5,2)\) modulo seven (Section~\ref{app:binarydata}).
Its kernel has basis
\[
 (0,1,0,1,0,0,0),\qquad (1,1,0,0,1,1,0).
\]
With coordinates \(a,b\), the bits in classes \(1,6,5\) are
\((b,0,b,0),(a,0,0,a),(b,a,b,a)\), respectively.
The first two require \(a=b=1\), the last \(a\ne b\).

\subsection{Why the group structure matters}\label{sec:klein}

For \(G=\mathbb F_p^k\), a balanced triangle of positive side \(n\)
is equivalent to an ordered basis of a \(k\)-dimensional subspace
of \(\mathbb F_p^n\) whose nonzero words are all balanced modulo
\(p\). Indeed every nonzero linear combination of the coordinate
words must be balanced, so the words are independent. Conversely
the nonzero linear forms give all nontrivial characters after
exponentiation, and Fourier inversion gives uniform multiplicities.
Thus each such subspace accounts for
\(\prod_{j=0}^{k-1}(p^k-p^j)\) top rows.

\begin{theorem}\label{thm:klein}
For the Klein four-group a balanced triangle exists if and only if
\(4\mid T_n\) and \(n\ne7\). In particular the exceptional set is
different from that of the cyclic group of order four.
\end{theorem}
\begin{proof}
At side seven all balanced binary words satisfy
\(x_0+x_2+x_6=1\) (Section~\ref{app:kleindata}), so no sum of
two such words is balanced. At every other positive admissible
side, \Tab{tab:klein} gives \(U,V\) with \(U,V,U+V\) balanced.
Apply the preceding criterion. The empty word covers zero, and
admissibility suffices for the cyclic group~\cite{CE}.
\end{proof}
\section{Further Questions}\label{sec:questions}

For cyclic groups, does \(n\ge Cm\) suffice for some absolute
\(C\) whenever \(m\mid T_n\)? For odd prime powers
Theorem~\ref{thm:odd} leaves only \(m\mid n+1\), \(3\mid n\).
In this class the smallest maximum multiplicity error in the
family~\eqref{eq:threeaffine} is one
(Theorems~\ref{thm:oddgap} and~\ref{thm:oddbarrier}).
Can another construction give exact balance?

For fixed \(G\) and \(0<\alpha<1\), does every balanced prefix
of length at most \(\alpha n\) extend for all sufficiently large
admissible \(n\)? This would allow any fixed growth ratio greater
than one in Corollary~\ref{cor:nested}.

How many infinite words suffice to cover every admissible side?
For modulus six, requiring balance after each truncation by twelve
letters, two suffice through side \(46\) and three are necessary
from \(47\) onward (Theorem~\ref{thm:number}). Section~\ref{app:periods}
of the supplement also gives sharp period bounds (\Tab{tab:min}).

\clearpage
\appendix
\section{Linear Restrictions and Scattered Positions}\label{app:conditional}
The estimates near and away from the characters both allow a
linear restriction on the top row. Write \(A:G^n\to G\) for
the total-sum homomorphism in~\eqref{eq:total}. Let \(H\le G^n\)
have index \(D\), fix a word \(b\in G^n\), and write \(X\)
for the random top row. Define
\[
 w_{H,b}(c)=[G:A(H)]\,
  \mathbf1_{\{\sum_a c_a a-A(b)\in A(H)\}} .
\]

\begin{corollary}\label{cor:coset}
For \(n\ge B(m)\) and all \(c\in\Z^d\),
\[
 \left| n^d\Pr(C=c\mid X\in b+H)
       -w_{H,b}(c)\gamma_m(x(c))\right|
 \le D\gamma_m(0)n^{-1/8}.
\]
Thus if \(D<n^{1/8}\) and \(m\mid T_n\), the coset contains a
balanced word exactly when the prescribed total sum
\((T_n/m)\sum_{a\in G}a\) belongs to \(A(b)+A(H)\).
\end{corollary}
\begin{proof}
Insert \(\sum_{\psi\in H^\perp} e^{\mathrm i\psi(X-b)}\)
in the expectation, using additive characters. This is \(D\)
times the indicator of the coset. For fixed \(\psi\), the bounds
in Section~\ref{sec:bounds} still hold. In the two-translation
argument the additional character leaves only a factor of
modulus one depending on \(g\), since the top row is an invertible
linear function of the boundary. On the ellipsoid about \(\chi\), apply
Proposition~\ref{prop:central} with the character of \(X\) given
by \(\psi+\chi\circ A\). Only \(\psi=-\chi\circ A\) contributes a
main term, and this choice is available exactly when \(\chi\)
annihilates \(A(H)\). The constant factor from \(b\) then equals
\(e^{\mathrm i\chi(A(b))}\). Orthogonality gives the displayed
weight, and the error bound adds over the \(D\) characters.
At the central vector a positive weight is at least one.
The total-sum constraint is necessary at every side.
\end{proof}

For a fixed group, cancellation of the odd terms in
Theorem~\ref{thm:second} gives a considerably larger range at
the balanced vector. The positions of the prescribed letters
can be arbitrary.

\begin{corollary}\label{cor:scattered}
Fix \(G\), take \(n\) through admissible sides, and write \(\nu_n\)
for the uniform law on balanced words. Put
\(a_*=(T_n/m)\sum_{a\in G}a\) and \(\epsilon_n=(\log n)^2/n^2\).
Uniformly over \(H\le G^n\) of index \(D\) and \(b\in G^n\),
\begin{equation}\label{eq:cosetprofile}
 D\,\nu_n(b+H)=[G:A(H)]\,\mathbf1_{\{a_*-A(b)\in A(H)\}}
                      +O_G(D\epsilon_n).
\end{equation}
In particular the total-sum condition suffices for \(D=o(n^2/(\log n)^2)\).

Let \(S\) be any \(s\le n/4\) positions in the top row and
\(\nu_{n,S}\) the law on these positions. For uniform measure
\(\mathcal U_S\) on \(G^S\),
\[
 \max_{p\in G^S}|m^s\nu_{n,S}(p)-1|\ll_G m^s\epsilon_n,\qquad
 \|\nu_{n,S}-\mathcal U_S\|_{\rm TV}\ll_G m^{s/2}\epsilon_n .
\]
Thus every assignment on at most \((2-\delta)\log_m n\)
positions extends for all sufficiently large admissible \(n\),
for each fixed \(0<\delta<2\). Total variation tends uniformly
to zero through \((4-\delta)\log_m n\) positions.
\end{corollary}
\begin{proof}
For an additive character \(\psi\) on \(G^n\), we claim that
\begin{equation}\label{eq:uniformbias}
 \left|\E_{\nu_n}e^{\mathrm i\psi(X)}\right|\ll_G\epsilon_n
 \quad\text{unless }\psi=\chi\circ A\text{ for some }\chi\in\widehat G .
\end{equation}
Insert \(e^{\mathrm i\psi(X)}\) into the inversion at balance.
The outer estimates still apply as in Corollary~\ref{cor:coset}.
On every central region the resulting character is nontrivial
under the hypothesis of~\eqref{eq:uniformbias}. All estimates
in the proof of Theorem~\ref{thm:second} are uniform in this
character, since its polynomial appears only as a prescribed
right hand side. There is no constant term in the expansion,
and the odd polynomial \(P_B\) integrates to zero since the
displacement is zero. The integrated remainder is \(O_G(\epsilon_n)\).
Divide by \(n^d\Pr(C=(T_n/m)\mathbf1)\), bounded away from zero.
This proves~\eqref{eq:uniformbias}. The exceptional characters
are constant on balanced words, with value \(e^{\mathrm i\chi(a_*)}\).
As \(A\) is onto at positive admissible sides, summing over
\(H^\perp\) now gives~\eqref{eq:cosetprofile} by orthogonality.

For prescribed positions put \(H=\{X:X|_S=0\}\).
We have \(A(H)=G\) for all large \(n\). Indeed, for each prime
\(p\mid m\) put \(q=p\) if \(p\) is odd and \(q=4\) if \(p=2\).
Admissibility gives \(n+1\equiv0\) or \(1\pmod q\).
In characteristic \(p\), the expansion of \((1+X)^{n+1}\)
has support only in degrees \(0,1\bmod q\). Thus at least
\(\lfloor n/3\rfloor\) indices \(r\in[0,n-1]\) have
\(b_r\equiv-1\pmod p\) in~\eqref{eq:total}, by counting the
degrees \(1,\ldots,n\) outside these two classes.
At least one such index is free for each prime. The free
coefficients together with \(m\) have greatest common divisor
one, proving the assertion. Now \(D=m^s\) gives the first bound.
Every nonzero character on \(G^S\) lifts to a character covered
by~\eqref{eq:uniformbias}, since a character through \(A\)
vanishing on \(H\) is zero. Parseval for the density
\(m^s\nu_{n,S}\) and Cauchy--Schwarz give the second bound.
\end{proof}
\section{Two Further Tests for Cyclic Groups}\label{app:arithmetic}

\subsection{A calculation with shorter integers}\label{sec:packed}

Storing candidates in different digits of one integer lets us
apply the triangle rule to all of them simultaneously. Without
batching, the bit length grows exponentially in the side, compared
with a quadratic exponent in~\eqref{eq:digitparameters}.

Suppose \(m\ge2\), \(n\ge2\) and \(m\mid T_n\). Set
\[
 L=m^{n-1},\qquad h=2^s>T_n,\qquad \beta=2h,\qquad
 J=\frac{\beta^L-1}{\beta-1}.
\]
Take \(s\) minimal and form \(J\) as \(L\) consecutive base-\(\beta\)
digits equal to one. For \(0\le d\le h\), define
\begin{equation}\label{eq:threshold}
 P_d(X)=\frac{(X+(h-d)J)\mathbin{\wedge}(hJ)}{h},
 \qquad X\boxplus Y=X+Y-mP_m(X+Y),
\end{equation}
where \(\wedge\) denotes bitwise conjunction on nonnegative
integers. Write \([u]_m\) for the least nonnegative residue of \(u\).
For \(0\le j<n-1\) put
\[
 D_j=\sum_{r=0}^{L-1}\big[\lfloor r/m^j\rfloor\big]_m\,\beta^r.
\]
Thus \(D_j\) is made of repeated blocks in which each of
\(0,\ldots,m-1\) occurs consecutively \(m^j\) times.

Start a triangle with first row
\((D_0,0,D_1,\ldots,D_{n-2})\), omitting the terms after zero
when \(n=2\). Form every cell by \(\boxplus\). Let \(S\) be the
sum of all these cells using \(\boxplus\). Replace the zero in
the second position by
\begin{equation}\label{eq:fill}
 S\boxplus\big(\big[-t\tbinom m2\big]_m J\big),\qquad t=T_n/m,
\end{equation}
and form the triangle again, writing \(X_v\) for its cells.
Finally, using ordinary integer addition and subtraction, put
\begin{equation}\label{eq:flags}
 C_a^*=\sum_{v\in\T_n}\big(P_a(X_v)-P_{a+1}(X_v)\big),\qquad
 F=J-P_1\left(\sum_{a=0}^{m-1} P_{t+1}(C_a^*)\right).
\end{equation}

\begin{theorem}\label{thm:packed}
The number of balanced words is the number of ones in the binary
expansion of \(F\). In particular, a balanced word exists exactly
when \(F>0\).
Each integer used for simultaneous calculation has at most
\((s+1)m^{n-1}\) bits. In particular the test can be performed
in batches of \(l\) candidates using at most \((s+1)l\) bits
per such integer.
\end{theorem}

\begin{proof}
Consider \(X=\sum_r x_r\beta^r\) with \(0\le x_r<h+d\).
In the \(r\)-th digit the addition of \(h-d\) produces no carry.
The bit of value \(h\) is set precisely when \(x_r\ge d\).
The mask \(hJ\) extracts just those bits. Consequently
\(P_d(X)=\sum_r\mathbf1_{\{x_r\ge d\}}\beta^r\).
In adding two digits below \(m\), the sum is below \(h+m\).
The subtraction in \(\boxplus\) therefore reduces every digit
modulo \(m\), without borrowing.

In digit \(r\) the \(D_j\) provide all letters except the second.
As \(r\) varies these tuples occur once each. The coefficient of
the second letter in the total sum is \(T_n-1\) by~\eqref{eq:total}.
It can also be read off directly. Increasing that letter by one
adds \(i\) in column zero of row \(i\), adds one in column one
where present, and leaves all other columns unchanged. Since
\(T_n-1\equiv-1\pmod m\), formula~\eqref{eq:fill} gives the
unique second letter for which the total has the necessary
residue \(t\binom m2\).

In the new triangle each digit of \(C_a^*\) counts occurrences of
\(a\). This is at most \(T_n<h\). The inner sum in \(F\) counts
labels occurring more than \(t\) times, hence is at most \(m<h\)
in each digit. No excess is equivalent to exact balance since the
counts sum to \(mt\). Each digit of \(F\) is therefore zero or
one, with one precisely for a balanced word. All intermediate
digits are below \(\beta\). The argument applies to any sublist
of the \(L\) indices by using its own repunit \(J\) and packing
only its entries.
\end{proof}

For example, at \(m=6,n=8\) there are \(6^7=279936\) indices.
Seven bits per digit suffice. There are \(532\) balanced words,
in agreement with the independent lifting calculation in
Section~\ref{app:binarydata} of the supplement. For a fixed batch size the memory
used by one integer is small, but the number of batches may be
very large.
\subsection{Lifting through prime factors}\label{sec:sieve}

The digit in Theorem~\ref{thm:digit} can be far out of reach.
We give a criterion using small fields only. At a step from
\(d\) to \(dp\), the prime \(p\) may divide \(d\).
The test begins with a linear system. The remaining conditions
have a sharp degree bound which depends on the required multiplicity.

\subsubsection{A short test for equal multiplicities}

Let \(p\) be prime and let \(t\ge1\). Write
\[
 \mathcal J(p,t)=\{r p^j:1\le r\le p-1,\quad j\ge0,\quad p^j\le t\},
 \qquad q=p^{\lfloor\log_p t\rfloor}.
\]
For a multiset \(Y\) of \(pt\) elements of \(\mathbb F_p\), put
\(H_Y(Z)=\prod_{y\in Y}(1+yZ)\) and \(H_*(Z)=(1-Z^{p-1})^t\).

\begin{theorem}\label{thm:sparse}
The multiset \(Y\) contains each element \(t\) times if and only if
\begin{equation}\label{eq:sparse}
 [Z^a]H_Y(Z)=[Z^a]H_*(Z)\qquad(a\in\mathcal J(p,t)).
\end{equation}
If the multiplicities are unequal, the first differing coefficient
has index in \(\mathcal J(p,t)\). The maximum index \((p-1)q\)
is best possible for arbitrary multisets of size \(pt\).
\end{theorem}

\begin{proof}
Over \(\mathbb F_p\) the identity
\(\prod_{a\ne0}(1+aZ)=1-Z^{p-1}\) follows by factoring
\(X^{p-1}-1\). This proves necessity. For the converse write
\(\Delta_a=\#\{y\in Y:y=a\}-t\). If some difference is nonzero,
let \(p^j\) be the largest power of \(p\) dividing all differences.
At least one difference is negative since they sum to zero,
so \(p^j\le t\). Set \(e_a=\Delta_a/p^j\).
Some \(e_a\) with \(a\ne0\) is nonzero modulo \(p\), again
by the zero sum. In \(\mathbb F_p[[Z]]\) define
\[
 F(Z)=\prod_{a\ne0}(1+aZ)^{e_a},\qquad H_Y/H_*=F(Z)^{p^j}.
\]
Negative powers are allowed since every factor has constant term
one. The logarithmic derivative satisfies
\[
 [Z^{r-1}]\frac{F'}{F}=(-1)^{r-1}\sum_{a\ne0} e_a a^r .
\]
For \(1\le r\le p-1\) the matrix \((a^r)_{r,a\ne0}\) is a
Vandermonde matrix with its columns multiplied by nonzero scalars.
Hence some displayed coefficient is nonzero. It follows that the
least degree of \(F-1\) is some \(r\in[1,p-1]\). By Frobenius,
\(F^{p^j}-1=(F-1)^{p^j}\). Multiplying by \(H_*\) leaves the
least degree unchanged, so the first discrepancy is at \(rp^j\).

For sharpness take every nonzero element \(t-q\) times and zero
\(t+(p-1)q\) times. Here \(H_Y/H_*=(1-Z^{(p-1)q})^{-1}\),
so all smaller coefficients agree.
\end{proof}

\subsubsection{The lifting criterion}

Let \(dp\mid T_n\), \(t=T_n/(dp)\) and \(n>0\). A balanced
word modulo \(dp\) reduces to a balanced word modulo \(d\), since
each label has \(p\) preimages. Let \(u\) be such a reduced word,
using representatives in \([0,d-1]\). For a cell \(v=(i,j)\), write
\(L_v(X)=v_{i,j}\cdot X\), using the integer coefficient vectors
of Section~\ref{sec:finite}. Define the carry \(c_v\) and the
class \(S_a\) by
\[
 c_v=\lfloor L_v(u)/d\rfloor\bmod p,\qquad
 S_a=\{v:L_v(u)\equiv a\pmod d\}\quad(0\le a<d).
\]
Each \(S_a\) has \(pt\) elements.

\begin{corollary}\label{cor:lifting}
The balanced lifts of \(u\) are in bijection with the vectors
\(z\in\mathbb F_p^n\) satisfying, for every \(a\) and
\(r\in\mathcal J(p,t)\),
\begin{equation}\label{eq:liftpoly}
 [Z^r]\prod_{v\in S_a}\big(1+(c_v+L_v(z))Z\big)
   =[Z^r](1-Z^{p-1})^t .
\end{equation}
There are \(d(p-1)(1+\lfloor\log_p t\rfloor)\) equations.
The equations for \(r=1\) give the system
\begin{equation}\label{eq:liftlinear}
 \left(\sum_{(i,j)\in S_a}v_{i,j}\right)\cdot z
     =t\binom p2-\sum_{v\in S_a}c_v\pmod p\qquad(0\le a<d).
\end{equation}
If this system is consistent and has rank \(\rho\), at most
\(p^{n-\rho}\) candidates remain, with \(\rho\ge1\).
\end{corollary}
\begin{proof}
Every lift is uniquely \(u+dz\) modulo \(dp\). At a cell in \(S_a\)
its label is \(a+d(c_v+L_v(z))\) modulo \(dp\). Theorem~\ref{thm:sparse}
now gives~\eqref{eq:liftpoly}, including the first coefficient
\eqref{eq:liftlinear}. The sum of the linear rows is the vector in
\eqref{eq:total}. Its penultimate entry is \(T_n-1\equiv-1\pmod p\).
Here \(n\ge2\) since \(p\mid T_n\). This proves the rank bound.
\end{proof}

Start from the unique word modulo one and adjoin the prime factors
of \(m\), with repetition, in any order. The resulting test is exact
at every step. A prescribed prefix fixes the corresponding digits
of \(z\). One may test the remaining candidates by counting their
labels directly. The bound on the number of candidates at each lift
also gives \(N_{\Z/m\Z}(n)\le m^{n-1}\) for positive admissible sides.

When \(p=2,t=1\) the linear system suffices. For \(p=3,t=1,2\)
the only indices are one and two, so linear and quadratic equations
suffice. More generally, for \(p\ge5\) the first two conditions
imply vanishing sums of the labels and of their squares over
each class, since \(1,2<p-1\).

\subsubsection{Eliminating whole affine subspaces}\label{sec:flats}

Counting the \(p^{n-\rho}\) candidates of a consistent system
individually can still be expensive. We exploit the fact that an
excess of just one occurrence in a single class is enough to rule
out a lift. The following argument also applies when linear
conditions, such as fixed letters, have already been imposed.

\begin{theorem}\label{thm:flats}
Suppose the linear system at a lift to \(dp\) leaves \(h\) free
coordinates. Put \(t=T_n/(dp)\) and let \(\lambda=\lambda_{p,t}\)
be the unique positive solution of
\begin{equation}\label{eq:branch}
 (p-1)\sum_{i=1}^{t}\lambda^{-i}=1 .
\end{equation}
The balanced lifts can be counted, or a word found when one exists,
using polynomial space and at most \(\lambda^h\) terminal subspaces.
The work per node is polynomial in \(T_n\).
Here \(1\le\lambda<p\), with \(\lambda_{2,1}=1\) and
\(\lambda_{2,2}=(1+\sqrt5)/2\).
\end{theorem}

\begin{proof}
Write the label in the second coordinate of each cell of \(S_a\)
as an affine form \(b_v\cdot z+c_v'\) in the \(h\) coordinates
left after elimination. Each class must give every field element
\(t\) times. For any common slope \(b\) we may cancel a complete
set of constants \(0,\ldots,p-1\), reducing the target of that
class by one. These cells already supply one copy of every element
at every point. If more than the reduced target of the remaining
forms in a class are identical, discard the entire space.

After all possible cancellations a class is uniform at every point
exactly when it is empty. To see this, let \(\zeta\) be a primitive
\(p\)-th root of unity. Uniformity for all \(z\) makes
\[
 \sum_v \zeta^{k(b_v\cdot z+c_v')}=0
       \qquad(1\le k<p).
\]
Orthogonality in \(z\) gives
\(\sum_{v:b_v=b}\zeta^{k c_v'}=0\) for each \(b\) and \(k\).
Fourier inversion in the constant then gives equal multiplicities
of all constants at each slope. Conversely such forms cancel.

If every class is empty, count all \(p^h\) points at once. Otherwise
choose a nonempty class with reduced target \(t'\). Find a point
where uniformity fails by fixing one coordinate at a time. Among
its \(p\) values at least one leaves a class which fails to be
uniform somewhere. The cancellation test detects such a value in
polynomial time. Keep the original forms during this auxiliary
search. At the resulting point some \(t'+1\) forms coincide.

Their simultaneous equality defines a nonempty affine subspace
on which no solution is possible. Subtract the first form from the
others and take a basis \(f_1,\ldots,f_b\) of the resulting
equations. Consistency gives independent linear parts. If \(b=0\)
the whole space is excluded. Otherwise \(b\le\min(h,t')\).
Partition the complement disjointly according to
\begin{equation}\label{eq:split}
 f_1=\cdots=f_{i-1}=0,\qquad f_i=c,\qquad
 1\le i\le b,\quad c\in\mathbb F_p^\times .
\end{equation}
Each child has dimension \(h-i\). Restrict the forms to it and
repeat. By induction the number of leaves is at most
\((p-1)\sum_{i=1}^b\lambda^{h-i}\le\lambda^h\). The depth is at
most \(h\), so a depth-first traversal needs only polynomial
space. Finally the left side of~\eqref{eq:branch} is decreasing on
the positive axis. It is at least one at \(1\) and equals
\(1-p^{-t}\) at \(p\).
\end{proof}

A useful first test needs only the rows of the linear system.
Write it as \(Az=b\) before eliminating variables. Two affine
forms agree everywhere on its nonempty solution space if and
only if their coefficient difference, including the constant
term, belongs to the row space of \((A\mid-b)\). Indeed, their
linear difference must annihilate \(\ker A\), and evaluating at
one solution fixes the constant term. Thus \(t+1\) cells in one
class with the same reduced form exclude the projection, regardless
of the number of free parameters.

The bound is for the final lift. The preceding words modulo \(d\)
still have to be generated. For example, the total-sum constraint
allows one to try at most \(d^{n-1}\) such words for \(n\ge2\).
Together with \(\rho\ge1\) this gives the bound
\((d\lambda_{p,t})^{n-1}\) up to polynomial factors.
The gain depends strongly on the ranks and on \(t\).
For large \(t\), \(\lambda_{p,t}\) approaches \(p\).
\section{A Finite Test for Periodic Constructions}\label{app:cases}

For doubly periodic binary arrays, Chappelon
\cite[Proposition~4.1]{C17} requires \(4\mid p\) and tests the initial
triangle, the \emph{multiset difference} of the next triangle and the
initial one, and a period block. His definition allows a discrepancy of
one for odd areas. For example, repeating \digits{000110101011} gives
period twelve in both directions and block counts \((72,72)\). The
counts at sides \(1,13,25\) are \((1,0),(45,46),(161,164)\), respectively.
Although the first two triangles pass individually, their difference
\((44,46)\) fails the criterion. Under exact equality, the difference of
two constant count vectors is again constant.

\subsection{Two initial strips}\label{sec:criterion}

For an infinite array \(a\) over a finite alphabet, write \(C(n)\) for
its vector of symbol counts on \(\T_n\). Fix \(p\in\N_{>0}\) and
\(h,s\in\N\). Assume that
\begin{equation}\label{eq:periods}
 a_{i+p,j}=a_{i,j}\quad(i\ge h),\qquad
 a_{i,j+p}=a_{i,j}\quad(j\ge s).
\end{equation}
The first equality holds in every column and the second in every row.
We call \(h\) and \(s\) the vertical and horizontal \emph{delays},
respectively. Let \(Q\) count the symbols on the integer points of
\([h,h+p)\times[s,s+p)\).

\begin{lemma}\label{lem:diff}
For every integer \(n\ge0\) with \(n+1\ge h+s\), we have
\begin{equation}\label{eq:perioddiff}
                 C(n+2p)+C(n)=Q+2C(n+p).
\end{equation}
If the array also satisfies \Eq{eq:rule} and the delays are
minimal for this \(p\), then \(\max\{0,h+s-1\}\) is the least
nonnegative integer from which \Eq{eq:perioddiff} holds for all \(n\).
\end{lemma}
\begin{proof}
Let \(e_{i,j}\) be the unit vector of the symbol \(a_{i,j}\).
Set \(e_{i,j}=0\) if either index is negative. Put
\[
 B_{i,j}=e_{i,j}-e_{i-p,j}-e_{i,j-p}+e_{i-p,j-p}.
\]
Summing \(B_{i,j}\) over \(\T_{n+2p}\) gives
\(C(n+2p)-2C(n+p)+C(n)\) by translation. By \Eq{eq:periods}
the support of \(B\) lies in the rectangle
\([0,h+p)\times[0,s+p)\). Summing over this rectangle telescopes
first in one coordinate and then in the other, leaving precisely
the square \([h,h+p)\times[s,s+p)\), with count vector \(Q\).
The largest index sum in the rectangle is \(h+s+2p-2\), so the
triangle contains the rectangle when \(n+1\ge h+s\).

Suppose now that \Eq{eq:rule} holds, the delays are minimal
and \(h+s\ge2\). At \(n=h+s-2\) the triangle omits exactly the
corner \((I,J)=(h+p-1,s+p-1)\) of the rectangle. We show that
\(B_{I,J}\) has a positive coordinate at the symbol \(a_{I,J}\).

If \(h>0\), put \(\alpha_j=a_{I,j}-a_{h-1,j}\).
Rows \(I+1\) and \(h\) agree, so
\(\alpha_{j+1}=-\alpha_j\). Minimality of \(h\) excludes the zero
sequence, whence \(a_{I,J}\ne a_{I-p,J}\).
If \(s>0\), put \(\beta_i=a_{i,J}-a_{i,s-1}\). Columns \(J+1\)
and \(s\) agree, giving \(\beta_{i+1}=\beta_i\).
Minimality of \(s\) gives \(a_{I,J}\ne a_{I,J-p}\).
For a zero delay the corresponding subtracted vector is zero by
convention. Thus neither negative term cancels the contribution
of \(e_{I,J}\). The sum is \(Q-B_{I,J}\ne Q\), proving sharpness.
When \(h+s\le1\) the identity already holds from zero.
\end{proof}

When \(h=s=0\), the period square and two translates of \(\T_{n+p}\)
cover \(\T_{n+2p}\). The translates overlap in a copy of \(\T_n\)
shifted by \((p,p)\). Figure~\ref{fig:cut} illustrates this
inclusion--exclusion proof of \Eq{eq:perioddiff}.

\begin{figure}[!htb]
\centering
\includegraphics[width=\linewidth]{cut.pdf}
\caption{The identity for \(p=3\) and \(n=4\). Each diamond is counted
twice on each side.}\label{fig:cut}
\end{figure}

\subsection{Propagation from two sides}

A first row \(uv^\infty\) consists of a prefix \(u\) of length \(s\)
followed by repetitions of a block \(v\) of length \(p\). By
\Eq{eq:rule}, the horizontal period from column \(s\) propagates to
every row. Thus, the first \(s+p\) entries determine any row. To obtain
the vertical period it suffices to compare those entries in rows \(h\)
and \(h+p\), since equal rows have equal successors.

\begin{corollary}\label{cor:cert}
Let \(0\le r<p\) and let \(b\) be the first member of \(r+p\N\) with
\(b\ge h+s\). Suppose the row comparison succeeds, all coordinates of
\(Q\) coincide, and the triangles of sides \(r,r+p,\ldots,b,b+p\) are
balanced. It follows that the triangle of side \(r+kp\) is balanced
for every \(k\ge0\).
\end{corollary}
\begin{proof}
For any two symbols, the difference of their counts has second
difference zero by \Eq{eq:perioddiff}, starting at \(b\). It vanishes at \(b\)
and \(b+p\), so it vanishes thereafter. The hypothesis covers the earlier
sides separately.
\end{proof}

Lemma~\ref{lem:diff} also allows \(b\) to be the first size with
\(b+1\ge h+s\). We keep the stated choice for the numerical tables.
The full count vector at every later size is
\[
 C(b+kp)=C(b)+k\bigl(C(b+p)-C(b)\bigr)+\binom{k}{2}Q.
\]

For \(h=s=b=0\) this is the multiplicity decomposition used by
Chappelon \cite[Proposition~5.2]{C25}. His sloping period block
takes \(p\) consecutive entries in each row, so it has the counts
\(Q\). For \(m\mid p\) when \(m\) is odd, or \(2m\mid p\) when \(m\)
is even, his criterion tests two distinct positive multiples of \(p\).
Here \Eq{eq:perioddiff} also allows initial strips and propagation backwards
in a nonzero class.

In particular, if the first row repeats a block of length \(P\)
from its first position, the horizontal delay is zero. Write \(D\)
for cyclic adjacent addition on this block. The following form
will be convenient when a progression has to start beyond a
single forbidden side.

\begin{corollary}\label{lem:period}
If \(D^{h+P}x=D^h x\) for the initial block \(x\), \(r\ge h\) and
the vectors \(Q,C(r),C(r+P)\) are uniform, every side \(r+qP\)
is balanced for \(q\ge0\), even if \(r\ge P\).
\end{corollary}
\begin{proof}
The return condition gives vertical period \(P\) from row \(h\).
Apply \eqref{eq:perioddiff} starting at \(r\) and proceed by induction.
\end{proof}
\section{Scope of the Formal Proofs}\label{app:verification}

The Lean proofs establish eventual existence for every finite
abelian group by the independent comparison in
Section~\ref{app:comparison} of the supplement. They also establish
the digit formulas, the periodic counting identity, the cyclic
classification for \(2\le m\le15\) at every side and for every
modulus through side eight, and the Klein group classification.
All five further positive examples in Section~\ref{sec:shortsides}
are formally verified. Thirteen exclusions at sides nine through
fifteen use finite calculations and quotient arguments outside Lean.

The sharper cutoff in Theorem~\ref{thm:main}, the local limit theorem,
the correction term and the prefix results in
Sections~\ref{sec:long}--\ref{sec:profile} have mathematical proofs
in the text and have not been formalized. Section~\ref{supp:verification}
of the supplement specifies the coverage of the remaining results.

\clearpage
\acknowledgements{Comments on earlier drafts suggested the sharp endpoint in Lemma~\ref{lem:diff}, the
period-twelve classification, the short counts in \Tab{tab:shortchecks}
and the cyclic boundary correction in Section~\ref{app:twelve}.}

\AIdeclaration{Under a user's direction, OpenAI Codex developed the
arguments, searched for finite constructions, produced the formal
proofs and drafted the manuscript. The contributor has checked and understood the full work. Independent
review and assessment of priority remain outstanding.}

\FloatBarrier
\par\bigskip
\pdfbookmark[1]{References}{references}

\clearpage
\pdfbookmark[0]{Electronic supplement}{supplement}
\setcounter{section}{0}
\setcounter{theorem}{0}
\setcounter{lemma}{0}
\setcounter{proposition}{0}
\setcounter{corollary}{0}
\setcounter{definition}{0}
\setcounter{remark}{0}
\setcounter{example}{0}
\setcounter{equation}{0}
\setcounter{table}{0}
\setcounter{figure}{0}
\renewcommand{\thesection}{S\arabic{section}}
  \renewcommand{\thetheorem}{S\arabic{theorem}}
  \renewcommand{\thelemma}{S\arabic{lemma}}
  \renewcommand{\theproposition}{S\arabic{proposition}}
  \renewcommand{\thecorollary}{S\arabic{corollary}}
  \renewcommand{\thedefinition}{S\arabic{definition}}
  \renewcommand{\theremark}{S\arabic{remark}}
  \renewcommand{\theexample}{S\arabic{example}}
  \renewcommand{\theequation}{S\arabic{equation}}
  \renewcommand{\thetable}{S\arabic{table}}
  \renewcommand{\thefigure}{S\arabic{figure}}
\begin{center}
 {\bfseries\boldmath ELECTRONIC SUPPLEMENT TO\\
 MOLLUZZO'S PROBLEM FOR FINITE ABELIAN GROUPS\par}
 \vspace{20pt}{\smallit Electronic supplement, version 5, December 14, 2026\par}
\end{center}\vspace{16pt}

\noindent
This supplement uses the notation of Definition~\ref{def:triangle}
of the article. Statements, sections, equations and tables here
carry the prefix \(\mathrm S\). Unprefixed references point to
the article. The periodic constructions use the count identity
of Lemma~\ref{lem:diff} and the tests of Corollaries~\ref{cor:cert}
and~\ref{lem:period} in Appendix~\ref{app:cases}.

\begin{center}
\begin{tabular}{@{}clr@{}}
\toprule
Section & Contents & Page\\
\midrule
\ref{sec:odd} & Odd orders and the remaining residue class & \pageref{sec:odd}\\
\ref{supp:cases} & Constructions and finite exclusions & \pageref{supp:cases}\\
\ref{app:periods} & Minimum periods and covers & \pageref{app:periods}\\
\ref{app:comparison} & Independent proof of eventual existence & \pageref{app:comparison}\\
\ref{app:cert} & Periodic certificates and word tables & \pageref{app:cert}\\
\ref{supp:verification} & Scope of the formal proofs & \pageref{supp:verification}\\
\bottomrule
\end{tabular}
\end{center}

\section{A Direct Construction for Odd Orders}\label{sec:odd}

Arithmetic and interlaced progressions give several infinite
families~\cite{supp-C08,supp-C11}. In particular \cite[Theorem~1.3]{supp-C11}
covers \(m\mid n\) or \(3m\mid n+1\). The rotation below also
covers \(m\mid n+1\) with \(n\equiv1\pmod3\).

Let \(G=\Z/m\Z\). Write \(i+j+k=n-1\) with \(i,j,k\)
nonnegative. Row \(i\) is read in increasing \(j\). Index triples
of values from zero, and put
\begin{equation}\label{eq:labelling}
 \begin{split}
 c&=(2j+k)\bmod 3,\qquad
 g_u(i,j,k)=(j-k,\ k-i+u,\ i-j-u)_c,\\
 a_{i,j}&=(-1)^i g_u(i,j,k)\pmod m .
 \end{split}
\end{equation}
The parameter \(u\) will be either zero or one.

\begin{theorem}\label{thm:odd}
For odd \(m\ge3\), formula~\eqref{eq:labelling} gives a balanced
Steinhaus triangle in both cases below.
\begin{enumerate}
\item \(m\mid n\), with \(u=1\) if \(3\mid n\) and \(u=0\) otherwise,
\item \(m\mid n+1\) and \(3\nmid n\), with \(u=0\).
\end{enumerate}
\end{theorem}

\begin{proof}
We may assume \(n\ge1\). For any integer \(u\),
\[
 g_u(i+1,j,k)+g_u(i,j+1,k)+g_u(i,j,k+1)=0.
\]
Indeed the three subscripts are \(c,c+2,c+1\) modulo three, and
substitution in each of the three cases gives zero. Thus the row
signs give the ordinary adjacent-sum rule. Interchanging \(j,k\)
changes \(c\) to \(-c\) modulo three and negates \(g_u\). Each row
therefore has the same multiset with or without its sign.

Suppose first that \(3\nmid n\). Under the rotation
\((i,j,k)\mapsto(j,k,i)\) the subscript changes by \(n-1\)
modulo three, and the list of differences itself advances one
place. Hence the selected difference in the original list advances
by \(n\) modulo three. On a three-element orbit the values of
\(g_0\) give exactly the three values of \(j-k\) around that orbit.
At a fixed point both sides vanish. It follows that the multiset
of entries is the multiset of \(j-k\) for \(j+k<n\).

Let \(H(r)\) be the multiplicity of \(r\) in this last multiset.
It satisfies \(H(-r)=H(r)\). The rectangle
\(0\le j<n,\ 0\le k\le n\) is the disjoint union of the triangle and
its image under \((j,k)\mapsto(n-1-j,n-k)\). The image difference is
\(-1-(j-k)\). Since one side of the rectangle is divisible by \(m\),
\[
 H(r)+H(r+1)=n(n+1)/m .
\]
Thus \(H(r)=H(r+2)\), giving uniformity for odd \(m\).

Finally let \(n=3t\) with \(m\mid n\). The identity
\(g_1(i+1,j,k)=g_0(i,j,k)\) identifies the triangle below the first
row with the preceding construction at side \(n-1\), with signs
ignored. It is balanced since \(3\nmid n-1\) and \(m\mid n\).
In the first row, the entries at \(3q,3q+1,3q+2\), for \(0\le q<t\),
are congruent to
\[
 -3q-1,\qquad 6q+3,\qquad -3q-2.
\]
The middle entries have the distribution of \(-3q\). In fact the
order of \(3\) in the additive group divides \(t\), is odd, and
both progressions run through the subgroup generated by \(3\)
equally often. The row therefore has the distribution of
\(0,-1,\ldots,-(n-1)\), as required.
\end{proof}

For \(m\) a power of three the theorem recovers all admissible
sides. For any power of an odd prime other than three, there are
six admissible classes modulo \(3m\), three with \(m\mid n\) and
three with \(m\mid n+1\). Formula~\eqref{eq:labelling} covers five
of them. The remaining class has \(m\mid n+1\) and \(3\mid n\).

\subsection{An exact error formula for the remaining class}\label{sec:oddgap}

Suppose now that \(m>1\) is odd, \(m\mid n+1\) and \(3\mid n\).
Then \(m\equiv\pm1\pmod6\). The same construction with \(u=1\)
misses exact balance by at most one in every coordinate. In fact
the error does not depend on which of these sides we use.

\begin{theorem}\label{thm:oddgap}
For the preceding parameters, let \(D_a\) be the multiplicity of
\(a\) in~\eqref{eq:labelling} with \(u=1\), less \(T_n/m\).
For the least representative \(0\le a<m\) the errors are
\[
\begin{array}{c|rrrrrr}
 &\multicolumn{6}{c}{a\bmod6}\\
 m\bmod6&0&1&2&3&4&5\\ \hline
 1&0&0&-1&1&1&-1\\
 5&0&1&-1&-1&1&0
\end{array}
\]
In particular for every odd prime power and every admissible side,
one of \(u=0,1\) yields multiplicities within one of the target.
\end{theorem}
\begin{proof}
Write \(n=3t\). By the proof of Theorem~\ref{thm:odd}, the
multiset below the first row, ignoring the signs by symmetry,
is the multiset of \(j-k\) on \(j+k<n-1\). On \(j+k<n\) that
difference is uniform by the rectangle argument. Thus we need
only compare the actual top row with \(2j-n+1\), \(0\le j<n\).

Work in \(\Z[X,X^{-1}]/(X^m-1)\), so an occurrence of \(a\)
contributes \(X^a\). The row \(2j-n+1\) and the row \(-j-1\)
have the same multiset. Indeed, appending position \(j=n\) to
each gives a uniform row ending in zero. The actual top row
agrees modulo \(m\) with \(-j-1\) except at \(j=3q+1\), where
it equals \(6q+4\). Hence
\[
 D(X)=\sum_{a=0}^{m-1}D_a X^a
       =\sum_{q=0}^{t-1}(X^{6q+4}-X^{-3q-2}).
\]
In particular \(D_0=0\) as each pair of exponents agrees on
divisibility by \(m\). Multiplication by \(1-X^6\) and
\(X^{3t+1}=1\) give
\[
 (1-X^6)D(X)=X-2X^2+2X^4-X^5.
\]
For \(6\le a<m\) this gives \(D_a=D_{a-6}\). At the remaining
positive indices use \(a-6+m\) on the left. When \(m\equiv1\)
this has residue \(a+1\) modulo six, and when \(m\equiv5\)
it has residue \(a-1\). Starting from \(D_0=0\) gives the two
rows displayed above, also for \(m=5\) where only the first
five columns are used. The last assertion follows since every
odd prime power dividing \(T_n\) divides \(n\) or \(n+1\).
\end{proof}

\subsection{An obstruction to changing the three progressions}\label{sec:oddbarrier}

The parameters in the preceding construction have considerable
freedom if one only requires the triangle rule. We show that none
of this freedom can correct the last unit of error within a
natural family. Other forms of the first row remain possible.

\begin{theorem}\label{thm:oddbarrier}
Let \(m>1\) be odd with \(m\mid n+1\) and \(3\mid n\). Suppose
the first row is of the form
\begin{equation}\label{eq:threeaffine}
 x_j=u_c+jv_c,\qquad c=(j-1)\bmod3,\qquad
 \sum_{c=0}^2u_c=\sum_{c=0}^2v_c=0\quad\text{in }\Z/m\Z .
\end{equation}
It cannot be balanced. Consequently the minimum, over this family,
of the largest absolute multiplicity error is exactly one.
\end{theorem}

\begin{proof}
Reduce modulo a prime \(p\mid m\). We have \(p\ge5\). Any balanced
row would remain balanced. Work in \(\mathbb F_p\), and put
\(c=(k-j)\bmod3\) at \(i+j+k=n-1\). Let \((x,y,z)\) be
\((i,j,k)\) rotated to the left by \(c\) places. The array
generated by~\eqref{eq:threeaffine} is
\begin{equation}\label{eq:threevalues}
 (-1)^i\{A(y-z)+B(y+z-2x)+C_c\},\qquad C_0+C_1+C_2=0 .
\end{equation}
Indeed the three unsigned expressions on neighboring triples
sum to zero by substitution, as in~\eqref{eq:labelling}. In
the first row the slopes in order of \(c\) are
\(2A,-A-3B,-A+3B\), so take \(A=v_0/2,\ B=(v_2-v_1)/6\).
The intercepts before adding \(C_c\) are
\((n-1)(-A+B,A+B,-2B)\), with sum zero. This gives exactly
the asserted parametrization.

Write \(S_d\) for the sum of the \(d\)-th powers of the entries.
Balance forces \(S_d=0\) for \(1\le d<p-1\). Rotation of the
original triple decreases \(c\) by one modulo three, leaving
\((x,y,z)\) unchanged. Each orbit has three elements, as
\(3\nmid n-1\). For even \(d\) signs disappear, so
\begin{equation}\label{eq:eventhree}
 S_d=\sum_{a=0}^d\binom da M_a\sum_{c=0}^2 C_c^{d-a},\qquad
 M_a=\sum_{\substack{j+k<n\\j\equiv k\ (3)}}
    \big(A(j-k)+B(3(j+k)-2(n-1))\big)^a .
\end{equation}
Here \(M_0=T_n/3=0\) in the field. The low moments are
\begin{align}
 S_1&=\begin{cases}
 2nB,& n\equiv0\pmod6,\\
 2C_0-(2n+8)B,& n\equiv3\pmod6 ,
 \end{cases}\label{eq:oddlinear}\\
 M_2&=2(A^2-3B^2)/9,\qquad S_2=3M_2. \label{eq:oddsquare}
\end{align}
In the formula for \(M_2\) we used \(n=-1\) in the field.

For clarity, all polynomial evaluations in this proof can be
obtained by the following finite summation rule. To compute
\(M_a\), write \(n=3t,\ j=3b+e,\ k=3d'+e\), with \(e=0,1,2\).
The bound on \(b+d'\) is \(t-1\) for \(e=0,1\) and \(t-2\)
for \(e=2\). The result is a polynomial in \(t\) of degree
at most \(a+2\). This follows by expanding a summand in binomial
polynomials and using
\[
 \sum_{b+d'\le l}\binom b f\binom{d'}g
 =\binom{l+2}{f+g+2}.
\]
Thus for \(p>a+2\) one can evaluate at \(t=-1/3\) by summing the
values at \(t=0,\ldots,a+2\) with weights
\(\prod_{0\le j\le a+2,\ j\ne t}(-1/3-j)/(t-j)\).
For signed moments split \(j,k\) into residues modulo six and
write \(n=6s\) or \(6s+3\). The same degree bound holds in \(s\),
since both the sign and the color are constant on each class.
For example, the four evaluations of \(S_1\) at \(s=0,1,2,3\)
give~\eqref{eq:oddlinear}.

If \(B=0\), then \(S_2=0\) forces \(A=0\). The labels are then
among \(\{\pm C_0,\pm C_1,\pm C_2\}\). One \(C_c\) must vanish
to supply zero, leaving at most three distinct labels. Hence
\(B\ne0\), and after scaling assume \(B=1\). We must have
\(A^2=3\), impossible for \(p=5,7\). Also \(n\equiv3\pmod6\)
and \(C_0=3\) by~\eqref{eq:oddlinear}.

Now \(p\ge11\). For \(B=1,\ A^2=3\), the same summation gives
\[
\begin{array}{c|rrrrrr}
 a&1&2&3&4&5&6\\ \hline
 M_a&2/3&0&-20&104/3&1864&-9568
\end{array}
\]
Let \(u=C_0C_1+C_1C_2+C_2C_0,\ v=C_0C_1C_2\).
By~\eqref{eq:eventhree},
\[
 S_4=8v+104,\qquad S_6=-20uv-1040u-1200v-28704.
\]
Thus \(v=-13\), and \(C_0=3\) gives \(u=v/3-9=-40/3\).
It follows that \(S_6=-52^2\), leaving only \(p=13\).
In that field \(A=\pm4\), and \((C_1,C_2)\) equals
\((0,-3)\) or \((-3,0)\). We have \(n=6s+3\) with
\(s\equiv8\pmod{13}\). The degree bound for \(S_5\) is seven.
We may therefore evaluate at \(s=8\), that is, \(n=51\).

Take \(A=4\). In the unique representative with \(c=0\) of each
rotation orbit, put \(j=3b+e,\ k=3d'+e\) as above and \(r=b+d'\).
The common linear expression in~\eqref{eq:threevalues} is
\[
 M=4(j-k)+3(j+k)-100\equiv10r-2b+6e+4\pmod{13}.
\]
The first coordinates in order of color \(0,1,2\) are \(i,k,j\).
Thus the three contributions to \(S_5\) from this orbit are
\[
 (-1)^r(M+3)^5,\qquad (-1)^{d'+e}(M+C_1)^5,\qquad
 (-1)^{b+e}(M+C_2)^5 .
\]
Sum first over \(0\le b\le r\) with \(d'=r-b\), then over
\(0\le r\le16\) for \(e=0,1\) and \(0\le r\le15\) for \(e=2\).
The column sums modulo thirteen are
\[
 \begin{array}{c|rrr|r}
  (C_1,C_2)&c=0&c=1&c=2&S_5\\ \hline
  (0,-3)&7&8&7&9\\
  (-3,0)&7&2&0&9
 \end{array}
\]
For \(A=-4\), interchanging \(b,d'\) exchanges the last two
colors and their constants. Hence \(S_5=9\) in all four cases,
contradicting balance.
Theorem~\ref{thm:oddgap} attains error one within the family,
with \(A=1,\ B=0,\ (C_0,C_1,C_2)=(0,1,-1)\).
\end{proof}

\section{Constructions and Finite Exclusions}\label{supp:cases}

We supply the constructions and exclusions used in
Theorem~\ref{thm:classification}. Each positive construction covers
a progression of sides or a single maximal order in
\Tab{tab:frontier}. Each negative test rules out an order together
with all its multiples. Section~\ref{app:kleindata} treats the
Klein group separately.

\subsection{Periodic blocks and their initial rows}\label{sec:families}
\begin{proposition}\label{prop:evenorders}
For \(m\in\{6,8,10,12\}\) every admissible side admits a balanced
triangle modulo \(m\).
\end{proposition}

We use words periodic from the first position, so \(u\) is empty.
For one of the four moduli \(m\) and an admissible side \(n\), take
\(p\) from \Tab{tab:overview} and put \(r=n\bmod p\). Select row \(r\)
of the indicated table. Repeat \(v\) and keep the first \(n\) letters.
The digits
\digits{A} and \digits{B} denote \(10\) and \(11\), respectively.

\begin{table}[!htb]
\centering
\begin{tabular}{@{}ccrcccl@{}}
\toprule
Modulus & Period & Words & \multicolumn{2}{c}{Delay \(h\)} & Count in \(Q\) & Blocks\\
\cmidrule(lr){4-5}
\(m\) & \(p\) & & \(h=0\) & \(1\le h\le4\) & \(p^2/m\) & \\
\midrule
6 & 24 & 8 & 8 & 0 & 96 & \Tab{tab:six}\\
8 & 96 & 12 & 6 & 6 & 1152 & \Tab{tab:eight}\\
10 & 120 & 24 & 12 & 12 & 1440 & \Tab{tab:ten}\\
12 & 96 & 16 & 8 & 8 & 768 & \Tab{tab:twelve}\\
\bottomrule
\end{tabular}
\caption{The complete covers and their per-symbol square counts.}\label{tab:overview}
\end{table}

\begin{proof}[Proof of Proposition~\ref{prop:evenorders}]
Necessity follows by counting cells. In each construction \(2m\mid p\),
so \(2m\mid n(n+1)\) if and only if \(2m\mid r(r+1)\). The tables
list exactly those \(r\) in the range \(0\le r<p\), with \(h\le r\).

For clarity, the finite computation can be specified without a
recurrence on triangles. For the repeated word \(v\), the binomial
theorem applied to the sum of the identity and left shift gives
\[
 a_{i,j}=\sum_{\ell=0}^{i}\binom{i}{\ell}v_{(j+\ell)\bmod p}
       \quad\text{in }\Z/m\Z.
\]
For each tabulated word, compare the values with \(i=h\) and
\(i=h+p\) for \(0\le j<p\). Count these residues on \(\T_r\),
\(\T_{r+p}\), and the square \([h,h+p)\times[0,p)\). All 60 row
comparisons give equality. The \(1728\) scalar counts, three for each
symbol of each word, are
\[
 C_d(r)=T_r/m,\qquad C_d(r+p)=T_{r+p}/m,\qquad Q_d=p^2/m.
\]
As \(s=0\) and \(h\le r\), Corollary~\ref{cor:cert} applies with \(b=r\).
\end{proof}
\subsection{Pairs of short words over a prime field}\label{sec:primes}

We use two short periodic words to describe each of the required
infinite top rows. The construction works over any odd prime field
whenever the stated finite hypotheses hold.

\begin{lemma}\label{lem:orbit}
Let \(p\) be an odd prime, \(d'=p-1\), \(P=pd'\), and take
\(U,W\in\mathbb F_p^{d'}\), extended periodically to all integer
indices. Let \(D=I+S\) on these words, where \((SV)_j=V_{j+1}\).
Suppose
\begin{equation}\label{eq:nonzero}
 (D^i W)_j\ne0\qquad(0\le i\le d',\ 0\le j<d').
\end{equation}
For \(r\ge2\) put
\begin{equation}\label{eq:affine}
 x_j=U_j+(2j-r+1)W_j\qquad(j\ge0).
\end{equation}
If the first \(r\) terms generate a balanced triangle, then the
first \(r+qP\) terms do so for every \(q\ge0\).
\end{lemma}
\begin{proof}
In the array generated by~\eqref{eq:affine}, induction gives
\begin{equation}\label{eq:orbit}
 a_{i,j}=(D^iU)_j+(2j-r+1)(D^iW)_j+2i(D^{i-1}W)_{j+1},
\end{equation}
where the last term is omitted for \(i=0\).
In characteristic \(p\), \(D^p=I+S^p=I+S=D\) on words of
period \(d'\). Thus \(D^{i+d'}=D^i\) for \(i\ge1\). The whole
array has horizontal period \(P\), and the part with \(i\ge2\)
also has vertical period \(P\).

Each horizontal segment of length \(P\) is uniform, since increasing
\(j\) by \(d'\) adds the nonzero increment \(2d'(D^iW)_j\).
In the part \(i\ge2\), increasing \(i\) by \(d'\) adds
\(2d'(D^{i-1}W)_{j+1}\). Increasing \(i\) by \(d'\) while decreasing
\(j\) by \(d'\) adds
\[
 2d'\big((D^{i-1}W)_{j+1}-(D^iW)_j\big)
 =-2d'(D^{i-1}W)_j .
\]
All increments are nonzero by~\eqref{eq:nonzero}, and each is
unchanged upon repeating its step. In each of the three directions
a segment of length \(P\) splits into \(d'\) progressions of length
\(p\). This proves uniformity in all three directions for \(i\ge2\).

Translate a side-\(P\) triangle within the doubly periodic part by
one place horizontally or vertically. The two differences of the
cell sets are full segments of length \(P\), each uniform. The
histogram is consequently independent of the translation. Its average
over a period square is uniform, by horizontal uniformity applied
at each cell. Hence every such side-\(P\) triangle is balanced.

Passing from side \(s\ge2\) to \(s+P\) adds \(P\) cells to each of
the first \(s\) rows and a side-\(P\) triangle starting at row \(s\).
All these additions are balanced. Induction gives the result.
\end{proof}

\begin{theorem}\label{thm:primes}
For \(p=11\) and \(p=13\), there exists a balanced Steinhaus triangle
of side \(n\) modulo \(p\) if and only if \(n\equiv0,-1\pmod p\).
\end{theorem}
\begin{proof}
The two classes are necessary since \(p\) is odd and prime.
Theorem~\ref{thm:odd} covers \(p\mid n\). In the other class write
\(n=kp-1+qP\), \(1\le k\le p-1\), \(q\ge0\). For \(p=13\), if
\(k\not\equiv1\pmod3\), then \(3\nmid n\) and
Theorem~\ref{thm:odd} applies again. All remaining pairs \((p,k)\)
are listed in Table~\ref{tab:orbits}.
For each row take \(r=kp-1\). Repeated cyclic adjacent addition
gives~\eqref{eq:nonzero}. Ordinary adjacent addition starting with
the first \(r\) entries of~\eqref{eq:affine} gives multiplicity
\(kr/2\) for each element. Details of these finite checks are in
Section~\ref{app:cert}. Apply Lemma~\ref{lem:orbit}.
\end{proof}

\begin{table}[!htb]
\centering
\begin{tabular}{@{}rrrcc@{}}
\toprule
Prime \(p\) & \(k\) & Side \(r\) & Word \(U\) & Word \(W\) \\
\midrule
11 & 1 & 10 & \digits{2002839009} & \digits{1616AA6161}\\
11 & 2 & 21 & \digits{0538209386} & \digits{1827545728}\\
11 & 3 & 32 & \digits{291545676A} & \digits{116A4224A6}\\
11 & 4 & 43 & \digits{5063810A38} & \digits{1515555555}\\
11 & 5 & 54 & \digits{5A16440077} & \digits{1221234432}\\
11 & 6 & 65 & \digits{3407826059} & \digits{1464178787}\\
11 & 7 & 76 & \digits{8892339922} & \digits{1611617227}\\
11 & 8 & 87 & \digits{3730848000} & \digits{1137311373}\\
11 & 9 & 98 & \digits{5532986656} & \digits{1962269155}\\
11 & 10 & 109 & \digits{101902A0A0} & \digits{1111111111}\\
\midrule
13 & 1 & 12 & \digits{9889B4924554} & \digits{1321B77B1231}\\
13 & 4 & 51 & \digits{A0377A20B366} & \digits{191987AAA789}\\
13 & 7 & 90 & \digits{05B28019764C} & \digits{14664192CC29}\\
13 & 10 & 129 & \digits{93CB021A4A03} & \digits{1353635316A6}\\
\bottomrule
\end{tabular}
\caption{Pairs in~\eqref{eq:affine}. The letters \digits{A},
\digits{B}, \digits{C} denote \(10,11,12\). Indices begin at zero.}
\label{tab:orbits}
\end{table}
\subsection{Mixed residue classes}\label{sec:composite}

\begin{proposition}\label{prop:composite}
For \(m=14,15\), all admissible sides occur except \(7,5\),
respectively.
\end{proposition}
\begin{proof}
In each construction below the coefficients in the Chinese
remainder decomposition select the two indicated projections.
For the specified \(P,h\), the tests in Section~\ref{app:cert}
verify the return and all three histograms of
Corollary~\ref{lem:period}. The starting sides determine the cover.

For \(m=14\) and every \(r\) in Tables~\ref{tab:lift0} and~\ref{tab:lift1},
take the listed words \(U\) over \(\Z/2\Z\) and \(V\) over
\(\Z/7\Z\), each of length \(48\). With \(l=j\bmod48\), use
\begin{equation}\label{eq:14}
 x_j=7U_l+8\left(V_l+5\lfloor j/48\rfloor\right)\pmod{14}.
\end{equation}
The increment after \(48\) places gives period \(P=336\).
With \(h=16\) the square multiplicity is \(8064\).
The admissible classes modulo \(28\) are \(0,7,20,27\).
The starting sides are exactly the admissible integers in
\([20,343]\), one for each class modulo \(336\). Only \(7\)
is missed among positive admissible sides.

For \(m=15\), both \(15\mid n\) and \(15\mid n+1\) are covered by
Theorem~\ref{thm:odd}, since in the second case \(3\nmid n\).
The two remaining classes are \(5,9\) modulo \(15\).
For the initial sides in Table~\ref{tab:fifteen}, use
\begin{equation}\label{eq:15}
 x_j=10u_j+6v_j\pmod{15}.
\end{equation}
Here \(u_j\) is specified modulo three and \(v_j\) modulo five.
Let \(A,B\) denote the two words in the table. For \(P=120\), set
\[
 u_j=2j-r+1+A_{j\bmod8},\qquad
 v_j=2j-r+1+B_{j\bmod24}.
\]
For \(P=360\) use instead
\[
 \begin{split}
 u_j&=2j-r+1+\mathbf1_{\{r\ne365\}}+(-1)^j A_{j\bmod9},\\
 v_j&=\begin{cases}
 B_{j\bmod24}+48\lfloor j/24\rfloor,&r=125,245,\\
 B_{j\bmod60},&r=365 .
 \end{cases}
 \end{split}
\]
The term \((-1)^j A_{j\bmod9}\) is annihilated by nine adjacent
additions in characteristic three, since \((I+S)^9=I+S^9\)
there. The square multiplicities for \(P=120,360\) are \(960,8640\),
respectively. The rows of period \(120\) cover both mixed classes
apart from \(n\equiv5\pmod{120}\). The three rows of period \(360\)
start at \(125,245,365\), leaving only \(5\). Both failures follow
from Proposition~\ref{prop:exclude}.
\end{proof}

\subsection{A common recursion for the two exceptional pairs}

For a target side \(n\ge1\) with \(t=T_n/m\) integral, start with
the empty word. A prefix of length \(j\) has a last diagonal
\((b_0,\ldots,b_{j-1})\), read from top to bottom along \(i+k=j-1\).
Appending the letter \(x\) gives the next diagonal by
\begin{equation}\label{eq:advance}
 u_0=x,\qquad u_{i+1}=b_i+u_i\quad(0\le i<j).
\end{equation}
Retain the new prefix if no residue occurs more than \(t\) times
after adding this diagonal to the histogram.

\begin{lemma}\label{lem:decider}
At depth \(n\) the retained words are precisely the balanced top
rows. With a prescribed prefix, following only its letters at the
corresponding steps counts each balanced completion once.
The test is valid over every finite abelian group.
\end{lemma}
\begin{proof}
Equation~\eqref{eq:rule} gives~\eqref{eq:advance}. The previous
cells stay fixed, so no rejected prefix can have a balanced
extension. Conversely the \(m\) final counts are at most \(t\) and
sum to \(mt\). All must be \(t\). A word specifies a unique
path of successive letters, also when some initial choices are
fixed. In fact the proof works for any binary operation on a
finite alphabet, by using that operation in~\eqref{eq:advance}.
\end{proof}

\begin{proposition}\label{prop:exclude}
No balanced triangle exists at \((m,n)=(14,7)\) or \((15,5)\).
\end{proposition}
\begin{proof}
Table~\ref{tab:prefix} gives the complete counts of retained prefixes
from Lemma~\ref{lem:decider}. Each step uses all \(m\) choices of the
next letter. The last column for each side is zero.

\begin{center}
\begin{tabular}{@{}ccrrrrrrrr@{}}
\toprule
& & \multicolumn{8}{c}{Prefix length \(j\)}\\
\cmidrule(l){3-10}
\(m\) & \(t\) & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 \\
\midrule
14 & 2 & 1 & 14 & 195 & 2556 & 25050 & 106326 & 46692 & 0\\
15 & 1 & 1 & 15 & 182 & 1152 & 552 & 0 & \multicolumn{2}{c}{---}\\
\bottomrule
\end{tabular}
\par\smallskip
\refstepcounter{table}\label{tab:prefix}
{\small Table \thetable. Retained prefixes before any symmetry reduction.}
\end{center}

For an independent reduction of the larger check, multiplication
by a unit modulo \(14\) preserves the rule and permutes the labels.
Write \(F=\{0,7\}\) and \(R=\{0,1,2,7\}\).
For the first two letters it suffices to take
\[
 \big(\{1,2\}\times\Z/14\Z\big)\ \cup\ (F\times R).
\]
Indeed a residue outside \(F\) can be moved to \(1\) or \(2\) by a
unit, and both elements of \(F\) are fixed. The same recursion on
the remaining five letters gives no surviving extension for any of
these \(36\) pairs. The exclusion for fifteen was already known
\cite[Section~1]{supp-C25}.
\end{proof}
\subsection{The five additional positive witnesses}\label{sec:shortsides}

The following words realize all maximal orders greater than
fifteen in \Tab{tab:frontier}. Their histograms follow directly
from~\eqref{eq:rule}.
\begin{center}
\small
\begin{tabular}{@{}rrrl@{}}
\toprule
Order \(m\)& Side \(n\)& Copies \(t\)& First row\\
\midrule
22 & 11 & 3 & \(12,2,17,13,1,3,7,3,8,1,16\)\\
21 & 14 & 5 & \(3,18,9,3,10,9,10,12,14,14,0,14,15,19\)\\
20 & 15 & 6 & \(0,0,4,12,17,12,15,13,0,5,8,11,8,6,11\)\\
24 & 15 & 5 & \(12,4,20,12,10,17,16,13,9,12,16,14,7,19,5\)\\
30 & 15 & 4 & \(6,0,4,27,25,21,22,13,27,19,20,9,2,26,27\)\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Apex and total sum}

Call a triangle \emph{perfect} if it contains every label exactly
once. In a perfect triangle zero must be at the apex. Otherwise
a neighbour of zero in its row is repeated one row below.

\begin{proposition}\label{prop:apex}
Let \(n\ge3\), \(m\mid T_n\), and let \(G\) be any abelian group of
order \(m\). Each prescribed pair consisting of the apex and the
sum of all entries occurs for exactly \(m^{n-2}\) words in \(G^n\).
In particular there are at most \(m^{n-2}\) perfect words if \(m=T_n\).
\end{proposition}
\begin{proof}
Changing the last letter by \(z\) changes the apex by \(z\).
To vary the total without changing the apex, add to letter \(j\)
the term
\[
 (-1)^j y\quad(n\text{ odd}),\qquad
 (-1)^j j y\quad(n\text{ even}).
\]
In the odd case the perturbation vanishes after the first row and
the total increases by \(y\). In the even case write \(n=2a\).
The changes in the first row sum to \(-ay\), and the second row
has alternating changes starting and ending at \(-y\). The next
row is unchanged. Thus the change in total is \(-(a+1)y\).
Since \(\gcd(a+1,a(2a+1))=1\), multiplication by \(a+1\) is
invertible on \(G\). This proves surjectivity of the homomorphism
onto \(G^2\) and the claimed fibre size. For a perfect word both
outputs are fixed.
\end{proof}

For the small perfect cases start with the row \((0)\). Given a
current uppermost row \(a_0,\ldots,a_{j-1}\), put a new row above it
by choosing \(b_0\) and setting \(b_{i+1}=a_i-b_i\) modulo \(m\).
Reject any repeated label, including repeats in the new row.
In the first extension it suffices to choose a positive proper
divisor of \(m\) for \(b_0\). Indeed units act transitively on the
residues with each fixed greatest common divisor with \(m\), as is
seen prime power by prime power. The numbers of retained arrays are
given in Table~\ref{tab:reverse}. At every later extension all
\(m\) choices are used. Any perfect triangle would survive after
multiplication by a suitable unit.

\begin{table}[!htb]
\centering
\small
\begin{tabular}{@{}rrl@{}}
\toprule
\(m\)& \(n\)& Retained arrays at lengths \(1,\ldots,n\)\\
\midrule
21&6&\(1,3,46,182,24,0\)\\
45&9&\(1,5,196,5130,53150,159586,41504,116,0\)\\
55&10&\(1,3,146,4970,88152,596092,744800,55070,14,0\)\\
\bottomrule
\end{tabular}
\caption{Extension from the apex, with only the first choice normalized.}
\label{tab:reverse}
\end{table}

\subsection{Binary projection counts}\label{app:binarydata}

Use the matrix \(A\) of Section~\ref{sec:parityproof}.
For odd prime powers \(d\) normalize the first unit of \(u\) to
one. Keep the smaller of this word and the normalized reflection,
including ties. A unit occurs since a balanced triangle cannot
lie in the subgroup of multiples of the underlying prime.
The ranks below refer to normalized representatives.
\begin{center}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
\(m\)& \(d\)& All words & Representatives & Rank \(n\)&
 Rank \(n-1\)& Rank \(n-2\)\\
\midrule
14 & 7 & 78 & 7 & 2 & 4 & 1\\
18 & 9 & 306 & 29 & 16 & 13 & 0\\
\bottomrule
\end{tabular}
\end{center}
For every representative of rank \(n\) or \(n-1\), the row-space
test gives a constant class. The only remaining word after
normalization is \(u=(1,4,3,6,3,5,2)\) modulo seven at side seven.

Here are details for reproducing the projection lists. At orders
seven and three, solve the equation on the total sum over the
prime field. In the kernel keep one vector on each line, choosing
its first nonzero free coordinate to be one. The zero word cannot
be balanced. At side seven there are \((7^6-1)/6=19608\) lines
before reflection and the frequency test. At side eight there
are \((3^7-1)/2=1093\) lines and \(56\) balanced representatives
modulo three after reflection. For each of these write the lift as
\(u+3z\) and impose~\eqref{eq:liftlinear}. Set \(z_j=0\) at the
first nonzero position \(j\) of \(u\). This is possible and unique
under the three multipliers \(1+3k\) modulo nine, which add \(ku_j\)
to that digit. The systems now give \(4374\) vectors in total.
Test the frequencies and normalize by simultaneous reversal.
Each retained word has \(\varphi(d)\) distinct unit multiples,
and its orbit under both operations has twice that size unless
the normalized reflection coincides with the word.

\subsubsection{An independent check by lifting}

The seven rows below the first contain \(T_7=28\) cells.
Including the eight letters of the first row gives
\(T_8=8+28=36=2\cdot18\). Apply Corollary~\ref{cor:lifting} successively
at orders \(2,6,18\). At the first step the linear condition
leaves \(128\) binary words, of which \(40\) are balanced.
At the second step all \(40\) systems have rank two, leaving
\(40\cdot3^6=29160\) candidates, of which \(532\) are balanced
modulo six. At the last step the linear systems give
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
Rank & Inconsistent systems & Consistent systems & Candidate lifts\\
\midrule
4&8&4&324\\
5&102&38&1026\\
6&0&380&3420\\
\midrule
Total&110&422&4770\\
\bottomrule
\end{tabular}
\end{center}
None of the \(4770\) vectors gives two of each label. All counts
here use the full lists, without identifying scalar multiples or
reversals. Section~\ref{supp:verification} describes an independent
formal exclusion.

\subsection{Simultaneous projections}

Let \(m=dp\) with \(d\ge2\) and \(p\ge5\) prime, \(p\nmid d\).
A word modulo \(m\) is an arbitrary pair of words modulo \(d,p\).
For the first projection use one representative of every balanced
word modulo \(d\) under multiplication by units and reversal.
For prime \(d\), normalize the first nonzero letter to one, do
the same to the reversed word and keep the lexicographically
smaller of the two, including ties. Reversal reflects every row.
For the perfect case require zero at the apex in both projections.
We describe the composite first projections below.

Fix such a first word and let \(S_a\) be its class of cells with
value \(a\). For the second word \(y\in\mathbb F_p^n\), impose
\begin{equation}\label{eq:moments}
 \sum_{v\in S_a}L_v(y)=0,\qquad
 \sum_{v\in S_a}L_v(y)^2=0\qquad(0\le a<d).
\end{equation}
Indeed each class must contain \(t\) copies of the field, whose
first two power sums vanish. The equations for the second
projection are homogeneous. Reduce the linear equations to a
basis of the kernel, including the apex equation at order \(91\).
Take one vector on each projective line in this kernel by making
its first nonzero coordinate one. The zero vector cannot be used,
and multiplication by a nonzero scalar in this projection is
independent of the first normalization.

Table~\ref{tab:joint} gives the counts. In its last column
we test the surviving pairs by counting the ordered pairs of
labels in the two triangles. This test is necessary and sufficient
by the Chinese remainder theorem. For instance at order \(91\)
there are \(6245(13^5-1)/12=193226545\) lines before imposing
the quadratic equations. Just four remain thereafter.

\begin{table}[!htb]
\centering
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
Order & \(d\) & \(p\)& First words & Rank & After quadratics & Balanced\\
\midrule
26&2&13&205&2&\(14\,925\,099\,966\)&0\\
33&3&11&571&3&\(9\,193\,183\)&0\\
35&5&7&96451&5&\(38\,605\,399\)&0\\
39&3&13&1477&2, 3&\(646\,618\,227\)&0\\
40&8&5&1148201&7, 8&\(57\,173\)&0\\
60&12&5&621133&11, 12&39&0\\
91&7&13&6245&8&4&0\\
\bottomrule
\end{tabular}
\caption{Normalized representatives in the first projection and
surviving projective lines in the second. Rank refers to the linear constraints
over \(\mathbb F_p\). At orders \(39,40,60\) the lower ranks occur
\(2,8,1250\) times and the higher ranks \(1475,1148193,619883\)
times, respectively.}
\label{tab:joint}
\end{table}

Direct enumeration of the lines works in every case, including
order \(91\). The following optional lookup uses any two kernel
coordinates \(u,v\) when the dimension is at least two. Fix the
remaining coordinates. Two of the restricted equations then read
\[
 Q_i(u,v)+a_i u+b_i v=-c_i,\qquad i=0,1,
\]
where the homogeneous parts \(Q_i\) are independent of the fixed
coordinates. For each tuple \((a_0,b_0,a_1,b_1)\) that occurs,
group the \(p^2\) pairs by their two left sides. The entry indexed
by \((-c_0,-c_1)\) gives exactly the pairs passing both tests.
For Table~\ref{tab:joint} retain only nonzero vectors with first
nonzero coordinate one in the chosen basis, then check the other
equations and the exact multiplicities.

If one restricted form has a nonsingular two-by-two principal
minor, use it as the first form and take the corresponding two
coordinates last. Subtract suitable multiples of their basis
vectors from the others to make them orthogonal to this pair
for the first form. Then \(a_0=b_0=0\) and only \((a_1,b_1)\)
is needed to select a table. The linear ranks in
Table~\ref{tab:joint} impose no such condition on the forms.

\subsection{Reversing the order of projection}\label{sec:reflect}

At sides eleven and twelve we can start with the larger prime.
This gives exact counts, including the multiplicities of all
representatives. Here is a useful reduction for the first step.
For an odd prime \(q\ge7\), write the top row uniquely as
\(S+A\), where \(S\) is symmetric and \(A\) is antisymmetric under
reflection. Use the same letters with subscripts for their cells.
For a balanced projection, the first four power sums vanish modulo
\(q\). Terms odd in \(A\) cancel in reflected pairs, giving
\begin{align}
 &\sum_v S_v=0,\qquad
   \sum_v(S_v^2+A_v^2)=0,\notag\\
 &\sum_v(S_v^3+3S_v A_v^2)=0,\qquad
   \sum_v(S_v^4+6S_v^2 A_v^2+A_v^4)=0. \label{eq:reflect}
\end{align}
For fixed \(S\) the second and third sums are both quadratic in
\(A\). Moreover, the quadratic part of the second can have much
smaller rank than the side suggests.

\begin{proposition}\label{prop:gram}
For a prime \(q\ge5\) and \(n=q-1\), the rank over \(\mathbb F_q\)
of the quadratic form \(\sum_v L_v(x)^2\) equals
\[
 r_q=\begin{cases}
 (q-1)/3,&q\equiv1\pmod3,\\
 (q+1)/3,&q\equiv2\pmod3 .
 \end{cases}
\]
Its restrictions to the symmetric and antisymmetric subspaces
each have rank \(r_q/2\).
\end{proposition}
\begin{proof}
Let \(D=q-2\), \(V(X)=(1,X,\ldots,X^D)^{\mathsf T}\) and \(M\)
be the matrix of this quadratic form. With \(a=X+Y+XY\),
\(b=XY-1\), summing the two geometric progressions gives
\[
 V(X)^{\mathsf T}M V(Y)=
 \sum_{i+j<q-1}(1+a)^i(1+b)^j
 =\frac{a^{q-1}-b^{q-1}}{a-b}.
\]
For the last equality use
\(\sum_{j=1}^{q-1}(1+a)^j=a^{q-1}-1\) in characteristic \(q\).

Work over a splitting field and take a primitive cube root \(\omega\).
Replace \(V(X)\) by
\[
 W(z)=(1-z)^D V\left(\frac{\omega-\omega^2 z}{1-z}\right)
\]
and \(V(Y)\) by \(W(w)\). The coefficient vectors of \(W\) form
a basis since the linear fractional transformation is invertible.
After multiplying by \((1-z)(1-w)\), the two polynomials \(a,b\)
become \((\omega-1)(1+\xi zw)\) and
\((\omega-1)(\xi+zw)\), respectively, where \(\xi=-\omega^2\).
The transformed kernel is therefore a nonzero constant times
\[
 \frac{(1+\xi zw)^{q-1}-(\xi+zw)^{q-1}}{1-zw}.
\]
It is diagonal in the coefficient basis. Since
\(\binom{q-1}{j}=(-1)^j\) in the field, the diagonal entry at
\(k\) is proportional to
\(\sum_{j=0}^k(\omega^{2j}-\omega^{2(q-1-j)})\).
For \(q\equiv1\pmod3\) this is nonzero exactly at
\(k\equiv1\pmod3\), and for \(q\equiv2\pmod3\) exactly at
\(k\equiv0\pmod3\). Counting these indices gives \(r_q\).

Reversal sends \(W(z)\) to
\((-\omega^2)^D z^D W(\omega^2/z)\). Thus it interchanges the
basis vectors at \(k,D-k\) up to nonzero scalars. There are no
fixed indices, since \(D\) is odd. Each nondegenerate pair
contributes one dimension of each sign. The two signs are
orthogonal because the form is invariant under reversal.
Ranks are unchanged by extending the field.
\end{proof}

For side twelve the antisymmetric rank is thus two.
At side eleven the first two antisymmetric coordinates
\(A_0,A_1\) give a diagonal two by two minor with entries
\(-2,2\) in the second moment, by summing the coefficient vectors
modulo eleven.
In each case enumerate symmetric rows satisfying the first
equation of~\eqref{eq:reflect}. When \(S\ne0\) normalize its first
nonzero free coordinate to one and identify \(A\) with \(-A\).
For \(S=0\) take one vector from each line of antisymmetric words.
Thus a nonzero pair has weight \(2(q-1)\) if both components
are nonzero and \(q-1\) otherwise.

For each fixed \(S\) apply the two-coordinate lookup to the
second and third sums of~\eqref{eq:reflect}, using the preceding
normalization of \((S,A)\). In particular, when \(S\ne0\) we
cannot rescale \(A\) independently. The term \(\sum_v A_v^4\)
in the fourth sum may be tabulated once.
Test the full histogram of each surviving row. The counts are
\begin{center}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
\(q\)& \(n\)& Through degree 3 & Through degree 4 & Representatives & Words\\
\midrule
11&11&\(10\,720\,980\)&\(975\,032\)&492&9800\\
13&12&\(473\,281\,475\)&\(36\,410\,487\)&1001&23724\\
\bottomrule
\end{tabular}
\end{center}
In the last lift, to \(qp\) with \(p=2,3\), use the independent
coordinate modulo \(p\) with zero carries. Solve the class sums
and exclude any class with more than \(t\) identical affine forms.
The first three numerical counts partition the representatives.
\begin{center}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Order & Inconsistent & Forced excess & Remaining & Successful & Words\\
\midrule
22 & 208 & 251 & 33 & 3 & 60\\
33 & 0 & 491 & 1 & 0 & 0\\
26 & 600 & 384 & 17 & 0 & 0\\
39 & 0 & 1001 & 0 & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}
In all four rows the consistent systems have dimension at most
two. Theorem~\ref{thm:flats} counts their lifts. Each successful
projection is counted in the preceding column of remaining cases.
Weighting its lifts by the orbit size gives the final column,
since all projections in an orbit have the same number of lifts.
In particular there are exactly \(60\) balanced words of side
eleven modulo \(22\). For order \(26\) this order of projection
replaces the final histogram tests on almost fifteen billion
lines in Table~\ref{tab:joint} by the smaller field calculations
above. The enumeration of the first projections is still needed.

\subsubsection{Composite first projections at side fifteen}

Here \(T_{15}=120\). We detail the first projections used for
orders \(40\) and \(60\). For each of \(d=3,4\), normalize the
first unit to one and compare the result with the normalized
reflection. A balanced word must contain a unit in these prime
power moduli, since otherwise its entire triangle is divisible
by the underlying prime. The numbers after these two reductions
are \(25581\) and \(165563\), respectively. They may be found by
appending letters as in Lemma~\ref{lem:decider}. For a shorter
enumeration, choose the final letter in advance of the penultimate
one. At both orders the required sum of all entries vanishes, so
\eqref{eq:total} determines the penultimate letter uniquely.

For \(d=12\), combine the order-four words with all \(50990\)
normalized ternary words before reversal. Require ten occurrences
of each of the twelve ordered pairs. For \(d=8\), lift each
order-four word \(u\) to \(u+4z\) with \(z\) binary. Let \(j\)
be the least index for which \(u_j\) is odd and impose \(z_j=0\).
Indeed multiplication by \(5\) modulo eight fixes \(u\) modulo
four and interchanges the two lifts of each odd entry.
The high bit in each cell is the sum modulo two of
the carry and the binary cell generated by \(z\), as in
Corollary~\ref{cor:lifting}. In each of the four classes exactly
fifteen of the thirty bits must be one.

In both enumerations the order-four word fixes the orientation
unless its normalized reflection equals itself. In that case
compare the remaining normalized words with their reflections
and retain the smaller, allowing equality. These reductions preserve
a representative of every solution. In particular the two components
at order twelve are never reversed independently. Apply
\eqref{eq:moments} with \(p=5\) to the resulting words as in
Table~\ref{tab:joint}. At order \(60\) the kernel has dimension
three or four, so direct enumeration of lines suffices.
\subsection{Binary coordinates for the Klein group}\label{app:kleindata}

Write \((u,v)\) as \(u+2v\) with \(u,v\in\mathbb F_2\).
At side seven there are only twelve balanced binary words. Written
as the integers \(\sum_{j=0}^6 2^j x_j\), they are
\[
 9,\ 20,\ 30,\ 33,\ 43,\ 60,\ 66,\ 72,\ 95,\ 106,\ 119,\ 125.
\]
For a direct check, take \(s_0\) from zero through \(127\).
For each \(i=0,\ldots,5\), take \(s_{i+1}\) to be the lowest
\(6-i\) bits of the bitwise exclusive or of \(s_i\) and
\(\lfloor s_i/2\rfloor\). The sum of the numbers of one bits of
\(s_0,\ldots,s_6\) is fourteen precisely for the displayed inputs,
by binary adjacent addition. All twelve satisfy
\[
 x_0+x_2+x_6=1\quad\text{in }\mathbb F_2.
\]
For the construction, the admissible sides are \(0,7\) modulo
eight. For each row of Table~\ref{tab:klein}, read both binary
words \(U,V\) in hexadecimal with the most significant bit first,
keeping initial zeros. Repeat their pairs with the given period.
Apply the finite test of Corollary~\ref{lem:period} to the words
\(U,V,U+V\) separately, using the evaluations
\eqref{eq:check1}--\eqref{eq:check3} with \(m=2\). All three
have square multiplicity \(P^2/2\) and triangle multiplicities
\(T_r/2,T_{r+P}/2\) for the listed \(r\)'s. The first two rows
cover all the positive admissible sides outside the class of seven
modulo \(24\). The last two cover that class starting at \(31\).

\begin{table}[!htb]
\centering
\begin{tabular}{@{}rrccc@{}}
\toprule
Period \(P\) & Delay \(h\) & Starting sides \(r\) & Word \(U\) & Word \(V\)\\
\midrule
24 & 8 & \(8,16,24\) & \digits{2341A1} & \digits{12246C}\\
24 & 8 & \(15,23\) & \digits{3EEA5A} & \digits{09E90E}\\
48 & 16 & \(31\) & \digits{9DF012F2FB38} & \digits{6B7D933F95B3}\\
48 & 16 & \(55\) & \digits{DD195B87B43F} & \digits{F46BB7E8461F}\\
\bottomrule
\end{tabular}
\caption{Binary coordinates of the four periodic words for
the Klein group. Each starting side gives the progression \(r+qP\).}
\label{tab:klein}
\end{table}
\section{Optimal Periods and Covers}\label{app:periods}

\subsection{Strong balance modulo six}\label{sec:six}

\begin{definition}\label{def:strong}
For even \(m\), a word of length \(n\) is \emph{strongly balanced}
if its prefix of length \(n-2mt\) generates a balanced triangle for every
integer \(t\ge0\) with \(2mt\le n\).
\end{definition}

For modulus six, the four residue classes can be covered by three
words. Here the truncation step is twelve.

\begin{theorem}\label{thm:strong}
For every admissible side \(n\) modulo six, one of the infinite words in
\Tab{tab:strong} has a strongly balanced prefix of length \(n\).
The same word works for all lengths in each indicated class.
\end{theorem}

\begin{table}[!htb]
\centering
\begin{tabular}{@{}cclccc@{}}
\toprule
Word & Prefix \(u\) & Repeated block \(v\) & \(h\) & \(s\) & \(n\bmod12\)\\
\midrule
\(A\) & \digits{2113} & \digits{355410355410} & 1 & 4 & \(0,8\)\\
\(B\) & \(\varnothing\) & \digits{234204501204} & 4 & 0 & \(3\)\\
\(C\) & \digits{0412} & \digits{155442152445} & 3 & 4 & \(11\)\\
\bottomrule
\end{tabular}
\caption{Three infinite words \(uv^\infty\) and their delays.}\label{tab:strong}
\end{table}

\begin{proof}
In all three cases \(p=12\). The comparison of rows \(h\) and \(h+12\)
succeeds, and every symbol occurs \(24\) times in the interior square.
The remaining counts are in \Tab{tab:bases}. An entry \(n\mapsto c\)
means that each of the six symbols occurs \(c\) times at side \(n\).
Corollary~\ref{cor:cert} gives balance throughout each class.
Decreasing the side by twelve stays in that class and uses a prefix of
the same word.
\end{proof}

\begin{table}[!htb]
\centering
\begin{tabular}{@{}ccrlll@{}}
\toprule
Word & \(r\) & \(b\) & Early side & First base & Second base\\
\midrule
\(A\)&0 &12 & \(0\mapsto0\) & \(12\mapsto13\) & \(24\mapsto50\)\\
\(A\)&8 & 8 & & \(8\mapsto6\) & \(20\mapsto35\)\\
\(B\)&3 &15 & \(3\mapsto1\) & \(15\mapsto20\) & \(27\mapsto63\)\\
\(C\)&11&11 & & \(11\mapsto11\) & \(23\mapsto46\)\\
\bottomrule
\end{tabular}
\caption{Per-symbol counts at the initial sides for modulus six.}\label{tab:bases}
\end{table}

For instance, word \(B\) starts with \(234\), giving successive rows
\(51\) and \(0\). Since \(3<h+s\), we check side three separately to
apply Corollary~\ref{cor:cert}. It also follows from the endpoint
\(3+1=h+s\) of Lemma~\ref{lem:diff}. Indeed, for every symbol \(d\),
\[
 C_d(3)=2\cdot20+24-63=1,\qquad C_d(39)=2\cdot63+24-20=130.
\]
\subsection{Lower and upper bounds for a common period}\label{sec:minimum}

The least eventual period in Corollary~\ref{cor:ultimate} concerns
existence, allowing a new word at each side. Requiring the same
array throughout a progression leads to a different minimum.

\begin{definition}\label{def:common}
For even \(m\), call an integer \(p>0\) a \emph{common period} if an array
satisfying~\eqref{eq:rule} is periodic with step \(p\) down each
column from row \(h\) and along each row from column \(s\), and
is balanced at every side \(r+kp\) for some \(r\ge0\) and all
\(k\ge0\). Let \(P_m(d)\) be the least such \(p\) with \(h,s\le d\).
The starting side \(r\) is unrestricted.
\end{definition}

\begin{theorem}\label{thm:minimum}
For \(m\in\{6,8,10,12\}\), the least common period for at least one
balanced progression is given by \Tab{tab:min}. The first row is
attained with \(h=s=0\). The second row gives the minima even among
all finite delays.
\end{theorem}

\begin{table}[!htb]
\centering
\begin{tabular}{@{}lrrrr@{}}
\toprule
Delay bound \(d\) & \(P_6(d)\)& \(P_8(d)\) & \(P_{10}(d)\) & \(P_{12}(d)\)\\
\midrule
\(0\le d\le3\) & 24 & 96 & 120 & 48\\
\(d\ge4\) & 12 & 48 & 60 & 24\\
\bottomrule
\end{tabular}
\caption{Least common periods when both delays are at most \(d\).}\label{tab:min}
\end{table}

For \(h=s=0\), the progression \(n=kp\) attains each minimum in the
first row of \Tab{tab:min}. For \(m=6,8,10\), allowing \(h,s\le3\) gives a witness for
each admissible class modulo the indicated \(p\). For \(m=12\), we use
\(p=48\) for \(n=48k\) and \(p=96\) for the complete cover.
For instance, the modulus-eight words at \(r=15,16\) in the full
cover have \(h=1,2\), respectively. The shorter period \(48\) for this
modulus is attained at \(r=47\) with \(h=4\).

\subsubsection{A divisibility obstruction}

For even \(m\), Chappelon \cite[Proposition~5.1]{supp-C25} showed that
every multiple of \(p\) is admissible if and only if \(2m\mid p\).
The necessity extends to arbitrary starting offsets.

\begin{proposition}\label{prop:width}
Every common period for an even modulus satisfies \(2m\mid p\).
If \(h,s\le3\), then \(4m\mid p\).
\end{proposition}
\begin{proof}
Take three successive balanced sizes \(n,n+p,n+2p\) with
\(n+1\ge\max(h,s)\). The second difference of \(T_n\) at step \(p\) is \(p^2\),
so \(m\mid p^2\). The first difference gives
\begin{equation}\label{eq:increment}
    2(T_{n+p}-T_n)=p(2n+1)+p^2\equiv0\pmod{2m}.
\end{equation}
Since \(m\mid T_n\), we have \((2n+1)^2=1+8T_n\equiv1\pmod{4m}\).
Thus, \(2n+1\) is a unit modulo every divisor of \(4m\).
Reducing \Eq{eq:increment} modulo \(m\) gives \(m\mid p\). Now \(p\)
is even, so \(2m\mid p^2\). Applying \Eq{eq:increment} again gives
\(2m\mid p\).

Assume \(h,s\le3\). Write \(S(n)\) for the sum of the least nonnegative
representatives of entries in \(\T_n\). In the following boundary calculation
work in \(\Z/m\Z\). Define
\[
 R_i=\sum_{j=s}^{s+p-1} a_{i,j},\qquad
 L_j=\sum_{i=h}^{h+p-1} a_{i,j}.
\]
On the diagonal \(i+j=d\), use \(a_{i,j}=a_{i+1,j}-a_{i,j+1}\). The sum
telescopes to \(a_{d+1,0}-a_{0,d+1}\). Consequently
\begin{equation}\label{eq:mass}
 S(n)=\sum_{i=0}^{n} a_{i,0}-\sum_{j=0}^{n}a_{0,j},
 \qquad S(n+p)-S(n)=L_0-R_0.
\end{equation}
Periodicity gives \(R_{i+1}=2R_i\) and \(L_{j+1}=0\) by summing
\Eq{eq:rule} over the appropriate period. Balance gives
\(2S(n)=(m-1)T_n\) over the integers, and hence \(2S(n)=0\) in
\(\Z/m\Z\). The same holds at \(n+p\), so
\begin{equation}\label{eq:twice}
                            2L_0=2R_0 .
\end{equation}

We claim that \(R_0=R_p\) and \(3L_0=0\). Write \(p=2q\), so \(m\mid q\).
First let \(d_i(j)=a_{i,s+j}-a_{i+p,s+j}\).
Here \(d_3=0\), so \(d_2(j+1)=-d_2(j)\).
The relation \(d_1(j+1)=d_2(j)-d_1(j)\) gives
\(d_1(2k)=d_1(0)-2k\,d_2(0)\). Pairing the entries of \(d_0\) yields
\[
 R_0-R_p=\sum_{k=0}^{q-1}d_1(2k)=q\,d_1(0)-q(q-1)d_2(0)=0 .
\]
Next set \(e_j(i)=a_{h+i,j}-a_{h+i,j+p}\). We have \(e_3=0\) and
\(e_{j+1}(i)=e_j(i+1)-e_j(i)\), so
\[
 e_0(i)=e_0(0)+i\,e_1(0)+\binom{i}{2}e_2(0).
\]
After summing and multiplying by three, we obtain
\[
 3(L_0-L_p)=6q\,e_0(0)+3q(2q-1)e_1(0)+q(2q-1)(2q-2)e_2(0)=0 .
\]
Since \(L_p=0\), this proves the claim without division in the ring.

By \Eq{eq:twice}, \(3R_1=6R_0=6L_0=0\), so \(3R_p=0\) by doubling.
Thus, \(3R_0=0\). Since both two and three annihilate \(L_0-R_0\),
it vanishes. Now \Eq{eq:mass} and the integer identity for balance give
\[
                 (m-1)(T_{n+p}-T_n)\equiv0\pmod{2m}.
\]
As \(m\) is even, \(\gcd(m-1,2m)=1\). Hence, the right hand side of
\Eq{eq:increment} is divisible by \(4m\). So is \(p^2\), since
\(2m\mid p\). Cancelling the unit \(2n+1\) proves \(4m\mid p\).
\end{proof}

\subsubsection{An obstruction from two powers of two}
\begin{lemma}\label{lem:frob}
If \(p\mid 2^a+2^b\) for a common period \(p\) and nonnegative integers \(a,b\)
that may coincide, then \(3\mid p\).
\end{lemma}
\begin{proof}
Reduce \Eq{eq:rule} modulo two. Repeated squaring gives
\(a_{i+q,j}=a_{i,j}+a_{i,j+q}\) for each power of two \(q\).
Fix \(i\ge h\) and \(j\ge s\) and write \(x_t=a_{i,j+tq}\bmod 2\) for
\(q=2^a\), with \(t\) cyclic modulo \(p\). Compose the jumps \(q\) and \(2^b\).
The total vertical shift is a period and \(2^b\equiv-q\bmod p\), so
\(x_t=x_t+x_{t+1}+x_{t-1}+x_t=x_{t+1}+x_{t-1}\).
Applying the recurrence twice gives \(x_{t+3}=x_t\). If \(3\nmid p\), the sequence is constant and hence
zero. The symbol \(1\) occurs at most \((h+s)n\) times in \(\T_n\), less than
\(T_n/m\) as \(n\) grows along \(r+kp\), a contradiction.
\end{proof}
\noindent
If \(3\nmid m\) and \(m\mid 2^a+2^b\), then \(p\ge6m\). If also
\(h,s\le3\), we have \(p\ge12m\). Lemma~\ref{lem:frob} excludes every \(2^t m\)
by shifting both exponents by \(t\). This rules out the first two positive
multiples of the respective divisors in Proposition~\ref{prop:width}.
\begin{proof}[Proof of Theorem~\ref{thm:minimum}]
Apply these bounds to \(8=4+4\) and \(10=2+8\).
Proposition~\ref{prop:width} suffices for six and twelve.
Section~\ref{sec:families} attains the first row for six, eight, and ten
with \(r=h=s=0\). For the remaining bounds apply
Corollary~\ref{cor:cert} to \Tab{tab:short}. Its first row reuses
\(B\), and all other rows have \(b=r\). The last gives \(3,44,48\)
copies per symbol at sides \(8,32\) and in the square, respectively.
\end{proof}

\begingroup
\setlength{\intextsep}{6pt}
\begin{table}[!htb]
\centering
\footnotesize
\renewcommand{\wordgap}{\addlinespace[1.3pt]}
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}rrrrcl@{}}
\toprule
\(m\)&\(p\)&\(r\)&\(h\)&Prefix \(u\)&Repeated block \(v\)\\
\midrule
6 & 12 & 3 & 4 & \(\varnothing\) & \digits{234204501204} \\
\wordgap
8 & 48 & 47 & 4 & \(\varnothing\) & \digits{237757500154 536275373104 075153162534 370031311560} \\
\wordgap
10 & 60 & 15 & 4 & \(\varnothing\) & \digits{8243289012 8768229386 4914390733 1925531597 5581977301 7691642718} \\
\wordgap
12 & 48 & 0 & 0 & \(\varnothing\) & \digits{A803AAB08341 523467223648 4869AA5689A7 B89401229042} \\
\wordgap
12 & 24 & 8 & 3 & \digits{7BA4} & \digits{524814B27277 584874B87217} \\
\bottomrule
\end{tabular}
\caption{Additional witnesses for the minima in \Tab{tab:min}.}\label{tab:short}
\end{table}
\endgroup

\FloatBarrier
\subsubsection{An infinite family of sharp minima}
\begin{corollary}\label{cor:general}
Let \(m\ge2\) be even with \(3\nmid m\) and \(m\mid 2^a+2^b\) for some
nonnegative integers \(a,b\). For each \(d\in\{0,1,2,3\}\) the least common period
of a single balanced progression under \(h,s\le d\) is \(12m\).
This includes \(m=2^u\) for every \(u\ge1\).
\end{corollary}
\begin{proof}
The lower bound follows from Proposition~\ref{prop:width} and Lemma~\ref{lem:frob}
as above. For the upper bound use the block of length \(12m\) from
\cite[Theorem~13.1 and Corollary~13.5]{supp-C25}. It is antisymmetric by
\cite[Proposition~4.13]{supp-C25}, since its interlaced progressions have difference
vector \(A\mathbf{X}_{24}\) in that paper's notation. Its array uses negative
adjacent sums. Multiplying row \(i\) by \((-1)^i\) gives \Eq{eq:rule} and
preserves both periods since \(12m\) is even. At side \(12mk\) the first row
is a repetition of the block and hence equals the negative of its reversal.
Every subsequent row has this same symmetry, so negating a row preserves
its multiplicities \cite[Proposition~2.10 and Corollary~2.11]{supp-C25}.
This gives \(r=h=s=0\). For \(2^u\) take \(a=b=u\).
The argument gives a lower bound on \(p\), without asserting \(12m\mid p\).
\end{proof}
\subsection{The minimum number of words modulo six}\label{sec:number}

For each nonnegative integer \(N\), let \(F(N)\) denote the least
number of infinite words over \(\Z/6\Z\) such that every positive
admissible \(n\le N\) occurs as the length of a strongly balanced
prefix of one of the words. At a given \(n\), one word must account
for all truncations \(n-12t\). No periodicity is assumed.

\begin{theorem}\label{thm:number}
The minimum number of words is
\[
 F(N)=
 \begin{cases}
 0 & \text{if }0\le N<3,\\
 1 & \text{if }3\le N<11,\\
 2 & \text{if }11\le N<47,\\
 3 & \text{if }47\le N.
 \end{cases}
\]
In particular, three words are necessary and sufficient to cover
all positive admissible sides.
\end{theorem}

The jump from \(F(46)=2\) to \(F(47)=3\) concerns simultaneous
coverage. The word \(C\) in \Tab{tab:strong} alone covers side
\(47=11+3\cdot12\).

\begin{proof}
There is no positive admissible side below three. For the next two
ranges, use \(U\) alone, then \(V\) and \(W\) together, where each
word is obtained by repeating the corresponding block in
\Tab{tab:finite}. Direct counts give balance at the indicated sides.
Each list is closed under subtracting twelve whenever the result is
positive. Theorem~\ref{thm:strong} supplies the final upper bound.

\begin{table}[!htb]
\centering
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}cll@{}}
\toprule
Word & Repeated block & Balanced sides used\\
\midrule
\(U\) & \digits{13502550} & \(3,8\)\\
\(V\) & \digits{234145540001342444522450124005531434045} & \(3,12,15,24,27,36,39\)\\
\(W\) & \digits{32343351400502010115515144540412044032212313} & \(8,11,20,23,32,35,44\)\\
\bottomrule
\end{tabular}
\caption{Witnesses for the one-word and two-word upper bounds.}\label{tab:finite}
\end{table}

\FloatBarrier
For the lower bounds, let \(0=n_0<n_1<\cdots<n_q\) be the sides
at which we require ordinary balance. Start with the singleton \(E_0\)
containing the empty word. To form \(E_j\), append every possible
suffix of length \(n_j-n_{j-1}\) to each word in \(E_{j-1}\), keeping
exactly the extensions balanced at \(n_j\). Inductively, this retains
precisely the words satisfying the first \(j\) requirements.

Each appended letter adds the diagonal in~\Eq{eq:advance} and leaves
earlier cells fixed. Thus an extension of a
balanced prefix by \(g\) letters succeeds if and only if every symbol
occurs \((T_{n+g}-T_n)/6\) times on the new diagonals.
This gives \Tab{tab:obstructions}, counting words without any symmetry
identifications.

\begingroup
\setlength{\intextsep}{7pt}
\begin{table}[!htb]
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Strong sides & Prefix lengths \(n_1,\ldots,n_q\) & Counts \(|E_1|,\ldots,|E_q|\)\\
\midrule
\(3,8,11\) & \(3,8,11\) & \(4,10,0\)\\
\(39,44\) & \(3,8,15,20,27,32\) & \(4,10,82,14,26,0\)\\
\(39,47\) & \(3,11,15,23,27,35,39\) & \(4,350,38,476,12,46,0\)\\
\(44,47\) & \(8,11,20,23,32,35,44,47\) & \(532,30,2466,26,664,4,28,0\)\\
\bottomrule
\end{tabular}
\caption{Surviving prefixes. Each list stops at the first empty set.}\label{tab:obstructions}
\end{table}
\endgroup

Truncation forces every side in the second column. For instance,
\(39\) forces \(3,15,27,39\) and \(44\) forces \(8,20,32,44\).
Their combined requirements already fail at \(32\). The first row
excludes a single word through \(11\). The remaining rows rule out
each pair from \(39,44,47\), with first empty sets at \(32,39,47\),
respectively. A cover of these three sides by two words would assign
two of them to one word. Monotonicity of \(F\) completes the proof.
\end{proof}

\subsubsection{Reduction of the finite counts}\label{sec:joint}

At side three, a balanced triangle with top row \(a,b,c\) has total
\(3a+5b+3c\equiv15\pmod6\), so \(3\mid b\). If \(b=0\), then \(a+b=a\)
repeats a symbol. Thus \(b=3\). The pairs \(a,a+3\) and \(c,c+3\)
avoid \(0\), since it would be paired with another \(3\). They exhaust
\(1,2,4,5\), leaving \(0\) at the bottom. Hence \(c=-a\). Conversely,
each of \(a=1,2,4,5\) works, giving the first count in \Tab{tab:obstructions}.

\begin{samepage}
For a gap \(g\le9\), suppose the new diagonals contain \(6t\)
cells. Test the \(2^g\) binary and \(3^g\) ternary suffixes separately,
requiring each symbol to occur \(3t\) and \(2t\) times, respectively.
Combine surviving suffixes \(u,v\) by \(3u+4v\bmod6\). The resulting
\(2\times3\) table of joint counts has row sums \(3t\) and column sums
\(2t\). If two entries in its first row equal \(t\), its third entry
also equals \(t\), and the column sums force the second row. Every
balanced extension survives both projections, and the two entries
therefore suffice to recover the exact counts.\par
\end{samepage}

\subsubsection{Classification at common period twelve}\label{sec:fixed}

Consider infinite words \(x\) whose arrays satisfy \Eq{eq:periods}
with \(p=12\) and arbitrary finite delays. Write \(C_x(n)\) for the
count vector at side \(n\). We first classify words with
\(R(x)\ne\varnothing\), where
\[
 R(x)=\{r\in\{0,3,8,11\}: C_x(r+12k)
     \text{ has equal coordinates for all }k\in\N\}.
\]
This condition includes the first side in each indicated class.
The calculation is independent of Theorem~\ref{thm:number}.

Let \(X\) denote left shift and put \(D=1+X\). Over each of
\(\mathbb F_2\) and \(\mathbb F_3\), the first row is annihilated by
\[
 X^s(X^{12}-1)\qquad\text{and}\qquad D^h(D^{12}-1).
\]
By B\'ezout's identity it is annihilated by their greatest common
divisor. In characteristic two the second polynomial has a zero of
multiplicity four at zero, so the greatest common divisor divides
\(X^4(X^{12}-1)\). In characteristic three both twelfth-power
differences are cubes of fourth-power differences. Since
\(\gcd(X^4-1,D^4-1)=X-1\), the only possible additional roots
are \(0\) and \(-1\), each of multiplicity at most three. Thus the
greatest common divisor divides \(X^3(X-1)^3(X+1)^3=X^3(X^6-1)\).

Conversely, the two candidate families have the required vertical
period by the identities
\[
 \begin{aligned}
 D^4(D^{12}-1)&=X^4(X^{12}-1) &&\text{over }\mathbb F_2,\\
 D^3(D^{12}-1)&=X^3(X^6-1)(X^2-X-1)^3 &&\text{over }\mathbb F_3.
 \end{aligned}
\]
For the first, raise \(D^3-1=X(X^2+X+1)\) to the fourth power and
multiply by \(D^4\). For the second, cube \(D^4-1=X(X-1)(X^2-X-1)\)
and multiply by \(D^3\). Thus a binary prefix of length four followed
by a repeated block of length twelve gives \(2^{16}\) candidates.
The ternary prefix and block have lengths three and six, giving
\(3^9\) candidates. By the Chinese remainder theorem every joint word
satisfies \Eq{eq:periods} with \(h=s=4\). Its first sixteen letters
determine it uniquely.

For any \(r\ge0\), \Eq{eq:perioddiff} at \(n=r+12\) gives
\[
 Q=C_x(r+36)+C_x(r+12)-2C_x(r+24).
\]
Thus testing balance at \(r,r+12,r+24\) and in the period square
at \((4,4)\) is equivalent to testing the four consecutive sides
\(r,r+12,r+24,r+36\). For \(r\in\{0,3,8,11\}\) these tests are
necessary and sufficient for \(r\in R(x)\) by Corollary~\ref{cor:cert}.

In this order of \(r\), the binary tests leave \(172,130,202,114\)
words and the ternary tests leave \(58,6,38,20\). Counting again on
the joint words gives \(26,4,22,2\), respectively. Only two words occur
twice, for \(0\) and \(8\). This gives \(26+4+22+2-2=52\) distinct
words, grouped by their exact class sets in \Tab{tab:profiles}.

\begin{table}[!htb]
\centering
\begin{tabular}{@{}lccccc@{}}
\toprule
Class set & \(\{0\}\) & \(\{3\}\) & \(\{8\}\) & \(\{11\}\) & \(\{0,8\}\)\\
\midrule
Number of words & 24 & 4 & 20 & 2 & 2\\
\bottomrule
\end{tabular}
\caption{The 52 words with \(R(x)\ne\varnothing\), grouped by \(R(x)\).}\label{tab:profiles}
\end{table}

\begin{corollary}\label{cor:covers}
Among words satisfying \Eq{eq:periods} with \(p=12\) and arbitrary
finite delays, there are exactly \(16\) unordered optimal covers of
the positive admissible sides by strongly balanced prefixes, or
\(96\) ordered triples. Words are counted without identifying a
word with its negative.
\end{corollary}
\begin{proof}
Fix an admissible residue \(r\) modulo twelve. In a finite cover
some word \(x\), possibly depending on \(r\), covers arbitrarily
large sides in this class. Truncation gives \(r\in R(x)\). By
\Tab{tab:profiles}, in a cover of size three the classes \(3\) and
\(11\) each require a separate word. The third word must cover both
\(0\) and \(8\). Conversely, one choice of each type
suffices, since every required truncation stays in the same class.
The types distinguish the three words, giving \(4\cdot2\cdot2=16\)
sets and \(3!\cdot16=96\) orderings.
\end{proof}

\subsubsection{Arbitrary starting offsets}\label{sec:offset}

Definition~\ref{def:common} permits an initial side larger than the
period. For period twelve this changes the count.

\begin{proposition}\label{prop:offset}
Exactly \(56\) infinite words modulo six admit common period twelve
in the sense of Definition~\ref{def:common}, with arbitrary finite
delays. Of these, exactly four have \(R(x)=\varnothing\), namely
\[
 x=\digits{2014}(\digits{250314223341})^\infty,\qquad
 y=\digits{2320}(\digits{441120144423})^\infty
\]
and their termwise negatives modulo six. Each is balanced at every
side \(15+12k\), \(k\in\N\), but fails at side \(3\).
\end{proposition}

\begin{proof}
For a balanced progression \(b+12k\) we may take \(h=s=4\)
by Section~\ref{sec:fixed}. Three consecutive sides beyond \(7\)
give equal coordinates of \(Q\) by \Eq{eq:perioddiff}. Solving for
\(C_x(n)\) propagates balance back to every \(n\ge7\) in this class.
This reaches \(8,11,12\) in their respective classes. The empty
triangle is balanced, leaving only side \(3\) in doubt.

From \(15\), the \(130\) binary and \(12\) ternary survivors give
\(1560\) pairs. Exactly eight pass at \(15,27,39\). These sides
determine \(Q\) by \Eq{eq:perioddiff} and suffice for induction, so \(51\)
is an extra check. For \(x,y\) the per-symbol counts at \(15,27\)
and in the square are \(20,63,24\), respectively. The prefixes
\digits{201425031422} and \digits{232044112014} give \Tab{tab:shortchecks}.

\begin{table}[!htb]
\centering
\begin{tabular}{@{}lrrrr@{}}
\toprule
Side \(n\) & \(3\) & \(8\) & \(11\) & \(12\)\\
\midrule
Required \(T_n/6\) & 1 & 6 & 11 & 13\\
\(C_{x,1}(n)\) & 2 & 8 & 13 & 14\\
\(C_{y,1}(n)\) & 0 & 10 & 12 & 14\\
\bottomrule
\end{tabular}
\caption{Counts of the symbol \(1\) for the two exceptional words.}\label{tab:shortchecks}
\end{table}

Each count misses its target, with \(12\) excluding the class of
zero. For the negatives use \(5\) in place of \(1\). All four class
sets are therefore empty. The four words in the \(\{3\}\) column
of \Tab{tab:profiles} also work from side \(15\), exhausting the
eight possibilities. This gives \(52+4=56\).
\end{proof}

\subsubsection{An example at the boundary}\label{sec:sharp}

The vector \(C_x(3)=(1,2,2,1,0,0)\) has projections \((3,3)\)
and \((2,2,2)\), explaining the joint test in Section~\ref{sec:joint}.
The delays \(h=s=4\) are only upper bounds. Indeed, let
\(u=(D^{12}-1)x\). Modulo two, \(u_j=x_{j+4}+x_{j+8}+x_{j+12}\)
starts with four zeros. Modulo three, \(u_j=x_{j+3}+x_{j+9}+x_{j+12}\)
starts with \(2,1,2\). Section~\ref{sec:fixed} gives \(D^4u=0\)
modulo two and \(D^3u=0\) modulo three. Thus \(u_{j+4}=u_j\)
modulo two and \(u_{j+3}=-u_j\) modulo three, giving \(u_j=2(-1)^j\)
modulo six. Since \(u\ne0\) and \(Du=0\), the minimum vertical delay
is \(1\). The minimum horizontal delay is \(4\) since \(x_3=4\ne1=x_{15}\).
At \(n=3=h+s-2\), just below the bound of Lemma~\ref{lem:diff},
\[
 C_x(27)+C_x(3)-2C_x(15)-Q=(0,1,1,0,-1,-1).
\]
\subsection{The upper bound for even moduli}\label{app:even}

We verify the upper bound in Corollary~\ref{cor:general}
\cite[Theorem~13.1]{supp-C25}. Modulo eight, \(b\) begins Chappelon's
example \(A_8\) following his Corollary~13.6.

Write \(m=2H\), with \(H=\mu 2^s\) and \(\mu\) odd. Choose \(q\in\Z\)
with \(\mu\mid1+16q\). At cell \((i,j)\) put \(t=(j-i)\bmod3\).
Index the triples \(U,V\) from zero, where
\[
 U=(-2,4,-2),\qquad V=(2,2,-4).
\]
Using the blocks in \Tab{tab:seed}, define the top rows of \(B,G\) by
\[
 B_{0,j+24x}=b_j+xU_{j\bmod3},\qquad G_{0,j+24x}=g_j
 \quad(0\le j<24,\ x\in\N).
\]
Form successive rows over \(\Z\) by \(L=-(1+X)\). Set \(A=B+4qG\).

\begin{table}[!htb]
\centering
\small
\setlength{\tabcolsep}{4.1pt}
\begin{tabular}{@{}l*{12}{r}@{}}
\toprule
\(j\)&0&1&2&3&4&5&6&7&8&9&10&11\\
\midrule
\(b_j\)&0&4&7&7&6&1&6&6&4&2&\(-4\)&\(-3\)\\
\(b_{j+12}\)&1&8&\(-4\)&\(-6\)&\(-2\)&\(-8\)&\(-3\)&\(-2\)&\(-9\)&\(-9\)&0&\(-2\)\\
\(g_j\)&0&15&29&29&21&6&26&19&19&11&\(-23\)&\(-8\)\\
\(g_{j+12}\)&8&23&\(-11\)&\(-19\)&\(-19\)&\(-26\)&\(-6\)&\(-21\)&\(-29\)&\(-29\)&\(-15\)&0\\
\bottomrule
\end{tabular}
\caption{The two initial blocks for the even-modulus construction.}\label{tab:seed}
\end{table}

\subsubsection{The increments}
Since each triple sums to zero, the two arrays of increments
\(U_t\) and \(V_t\) obey the same rule. Thus, \(A_{i,j+24}=A_{i,j}+U_t\).
We claim that for every \(k\ge0\),
\begin{equation}\label{eq:drift}
 A_{i+24\cdot2^k,j}\equiv A_{i,j}+2^k V_t\pmod{8\mu 2^k}.
\end{equation}
To start the induction, put \(W=G_0-4B_0\) and also write \(V\)
for the periodic repetition of its triple. From \Tab{tab:seed} and
the horizontal increments,
\[
 (W_{3a},W_{3a+1},W_{3a+2})=(a,-2a-1,a+1)\qquad(a\ge0).
\]
Thus \(W\) is Chappelon's universal sequence \cite{supp-C11} restricted
to nonnegative indices. Direct summation gives \(L^3W=W-V/2\)
and \(L^3V=V\). Hence \(L^{24}W=W-4V\), whence
\[
 (L^{24}-1)G_0=4\big((L^{24}-1)B_0-V\big)=32R_0,
 \qquad R_0=\frac{B_{24}-B_0-V}{8}.
\]
Here \(B_{24}-B_0\) has period \(24\), since both rows have the same
horizontal increment. Substituting the first \(48\) entries of \(B_0\)
gives \(B_{24}-B_0\equiv V\pmod8\) at \(0\le j<24\). Thus \(R_0\)
is integral. The three blocks of eight in \(g\) sum to zero componentwise.
As \(1+X^8+X^{16}\) commutes with \(L\), it annihilates \(32R_0\)
and hence \(R_0\) over \(\Z\).

Extend \(R\) by \(L\). The error in \Eq{eq:drift} at \(k=0\) is
\(8(1+16q)R\). At level \(k\), write the error as \(8\mu 2^k E^{(k)}\).
Starting with \(E^{(0)}=(1+16q)R/\mu\), adding two consecutive
increments gives
\[
 E^{(k+1)}_{i,j}=
 \frac{E^{(k)}_{i,j}+E^{(k)}_{i+24\cdot2^k,j}}{2}.
\]
Suppose \(E^{(k)}\) is integral, follows the rule \(L\), has horizontal
period \(24\) and satisfies the three-term relation. Modulo two,
\(L^{24}=1+X^8+X^{16}+X^{24}\) fixes each of its rows by these last
two properties. The numerator is even, and the average inherits all
four properties. This proves \Eq{eq:drift} by induction. Iterating it
at \(k=s\) exactly \(\mu\) times gives vertical period \(24H=12m\)
modulo \(m\), since \(V_t\) is even. The same horizontal period
follows from the even entries of \(U\).

\subsubsection{Sums on the edges}
Let \(N=H\lambda\), with \(\lambda\) a positive integer, and let
\(w\colon\Z\to\Z\) have period \(m\). Suppose \(f\colon\N\to\Z\)
satisfies
\[
 f(y+2^k)\equiv f(y)+d2^k\pmod{8\mu 2^k}
 \quad(y,k\ge0),\qquad d\in\{2,-2,4,-4\}.
\]
We have
\begin{equation}\label{eq:edges}
 \sum_{y=0}^{N-1} w(f(y))=\sum_{y=0}^{N-1} w(f(0)+dy).
\end{equation}
For one block of length \(H\), allow any weight of period \(|d|H\).
When \(s=0\), the congruence for \(k=0\) gives \(f(y)\equiv f(0)+dy\)
modulo \(8\mu\) by summation. For \(s>0\), iterating the congruence
for \(k=s-1\) exactly \(\mu\) times gives
\[
 f(y+H/2)-f(y)\equiv dH/2\pmod{4H}.
\]
Since \(|d|H\mid4H\), pairing halves replaces \(w\) on both sides by
\(\widetilde w(x)=w(x)+w(x+dH/2)\). Translation by \(dH/2\) swaps
the terms, giving period \(|d|H/2\). Induction on \(s\) proves the
one-block identity. Iterating at \(k=s\) exactly \(\mu\) times gives
period \(H\) for both weight sequences. As \(m\mid |d|H\), summing
over \(\lambda\) blocks proves \Eq{eq:edges}.

\subsubsection{Counting the triangle}
Split \(\T_{24N}\) by the two indices modulo \(24\). For fixed
\(0\le i,j<24\), put \(f(y)=A_{i+24y,j}\), \(u=U_t\), and \(d=V_t\).
The entries of this part are \(f(y)+ux\) with \(x+y<z\), where
\(z=N\) if \(i+j<24\) and \(z=N-1\) otherwise. Let \(S(w)\) be their
total weight. Translating by one column gives
\[
 S(w)-S(w(\,\cdot+u))=
 \sum_{y=0}^{N-1}\bigl(w(f(y))-w(f(y)+u(z-y))\bigr).
\]
For \(z=N-1\) the last summand vanishes. By \Eq{eq:drift} and
\Eq{eq:edges} the two sums on the right are sums over progressions
of steps \(d,d-u\) starting at \(f(0),f(0)+uz\), of the same parity.

For \(u=4\) the steps are \(2,-2\), so both edges visit each residue
of that parity \(N/H=\lambda\) times. Thus \(S(w)=S(w(\,\cdot+4))\).
For \(u=-2\) the absolute steps are \(2,4\). Add the identities for
\(w\) and \(w(\,\cdot-2)\). With step \(\pm2\) each progression
contributes \(\lambda\) visits per residue of the given parity. For
either sign, the \(2N\) terms \(c\pm4y\) and \(c\pm4y-2\),
\(0\le y<N\), reorder into a single progression of step two. Each
residue of the parity of \(c\) thus occurs \(2N/H=2\lambda\) times,
even when \(H\) is odd. The paired sums cancel, giving
\(S(w)=S(w(\,\cdot-4))\). Substituting \(w(\,\cdot+4)\) gives
\(S(w)=S(w(\,\cdot+4))\) here too.

Apply this equality to residue indicators and sum over the parts.
The orbits of translation by four are the classes modulo
\(\delta=\gcd(4,m)\), so multiplicities are constant within each class. To compare totals,
use \(A\equiv B\pmod\delta\). From \Tab{tab:seed}, \(B\) modulo two
has period \(24\) in both directions, with \(150\) copies per symbol
at side \(24\) and \(288\) in the square. Modulo four, period \(48\)
gives the counts \(294\) and \(576\). By \Eq{eq:perioddiff} all multiples
of the respective periods are balanced. The side \(24H\lambda\) is a
multiple of \(24\) if \(\delta=2\), and of \(48\) if \(\delta=4\)
since then \(H\) is even. Thus the \(\delta\) class totals are equal.
Each class contains \(m/\delta\) residues, so each residue occurs
\(T_{24H\lambda}/m\) times.

Finally, \(b_j+b_{23-j}=U_{j\bmod3}\) and \(g_j+g_{23-j}=0\) for
\(0\le j<24\). Under reversal the first \(24H\) letters pair to give
sums \(HU_{j\bmod3}\equiv0\pmod m\). The sign change in
Corollary~\ref{cor:general} gives ordinary adjacent sums.
\section{A Finite Comparison with Independent Sampling}\label{app:comparison}

We give a second proof that the set of admissible exceptions is
finite. A larger cutoff permits the use of finite averages
throughout. The accompanying Lean files verify the comparison,
the cutoff and the limit. Here \(G\) is a finite abelian group
of order \(m\ge2\).

Let \(I_m(t)\) be the probability that \(t\) independent uniform
draws from \(G\) contain each element \(t/m\) times, for \(m\mid t\).
The probability for a triangle of side \(n\) is \(P_G(n)=N_G(n)/m^n\).
Set
\[
 H_0=2^{40}m^{12},\qquad P=8m+20,\qquad A=10P .
\]
\begin{theorem}\label{thm:independent}
For integers \(H\ge H_0\) and \(H^A\le n\le H^{2A}\) with
\(m\mid T_n\),
\begin{equation}\label{eq:compare}
 H\,|P_G(n)-I_m(T_n)|\le I_m(T_n).
\end{equation}
Thus \(P_G(n)>0\) for all admissible \(n\ge H_0^A\). Along these
sides the ratio \(P_G(n)/I_m(T_n)\) tends to one.
\end{theorem}

Indeed, given \(n\ge H_0^A\), take the largest \(H\) with
\(H^A\le n\). Then \(n<(H+1)^A\le H^{2A}\) and \(H\to\infty\).
The factor \(I_m(T_n)\) is positive. The usual multinomial formula
and Stirling's formula applied to it give the same leading term as
in Theorem~\ref{thm:main}. The comparison itself uses only the
counting definition of \(I_m\).

\subsection{Averaging a single column}

In this section \(f\) takes values on the complex unit circle.
Write
\[
 F_n(w)=\prod_{i+j<n} f((\Delta^j w)_i),\qquad
 \phi_n(f)=\E_w F_n(w),\quad \mu=\E_a f(a),\quad v=1-|\mu|^2 ,
\]
where \(w\) is the uniform left boundary of~\eqref{eq:diff}.
For any centered complex weight \(h\), pairwise independence gives
\[
 \E\left|\sum_{i+j<n}h((\Delta^j w)_i)\right|^2=T_n\E|h|^2 .
\]
In particular the expected sum over all \(a\in G\) of
\((C_a-T_n/m)^2\) equals \((1-1/m)T_n\). We next compare
\(\phi_n(f)\) with the characteristic function \(\mu^{T_n}\)
of independent sampling.

\begin{lemma}\label{lem:independent}
If \(D\ge1\) is an integer, \(D^{10}\le n\), \(z\ge0\) and
\(n^2v\le z^2\), then
\[
 |\phi_n(f)-\mu^{T_n}|\le 2z^2(1+z)/D .
\]
\end{lemma}
\begin{proof}
For \(s\le n\) put \(L_s(w)=\prod_{i<s} f(w_i)\). For
\(1\le b\le n\) let \(g_i=\sum_{j<b}\binom ij c_j\), with
independent uniform \(c_j\in G\). Any \(b\) consecutive \(g_i\)
are independent and uniform. At zero the evaluation matrix is
triangular with diagonal one, and moving one step to the right
replaces \(c_j\) by \(c_j+c_{j+1}\) with \(c_b=0\).
Set \(U_b(w)=\E_g L_s(w+g)-\mu^s\). We claim
\begin{equation}\label{eq:smear}
 \|U_b\|_2^2\le sv\,\frac{2nv}{\sqrt b},\qquad
 \|U_1\|_2\le sv .
\end{equation}
For \(a=|\mu|^2\) and \(\rho(x)=\E_y f(y+x)\overline{f(y)}\),
the left hand side is \(\E_g\prod_{i<s}\rho(g_i)-a^s\).
Indeed, the difference of two independent shifts has the original
shift law. Each \(\rho(g_i)-a\) has mean zero and modulus at most
\(v\) by centering and Cauchy--Schwarz. For \(k\le s\) put
\(S_k=\sum_{i<k}(\rho(g_i)-a)\). Splitting into groups of at most
\(b\) consecutive terms gives
\(\E|S_k|\le\lceil n/b\rceil\sqrt b\,v\le 2nv/\sqrt b\).
For \(b=1\) use \(|S_k|\le sv\). Subtracting the constant and
linear terms in the product gives the remainders
\[
 R_k=\prod_{i<k}\rho(g_i)-a^k-a^{k-1}S_k,\qquad k\ge1 .
\]
We have \(R_1=0\) and
\(R_{k+1}=\rho(g_k)R_k+a^{k-1}(\rho(g_k)-a)S_k\).
Taking absolute expectations proves~\eqref{eq:smear}.

Write \(Y(w)=F_{s-1}(\Delta w)\). Translating \(w\) by a fixed
\(g\) as above changes only the first \(b\) columns. Each column
product on \(r\) cells has variance \(1-|\mu|^{2r}\le rv\),
since its entries are independent. Its change has second norm
at most \(2\sqrt{nv}\) by comparison with the common mean.
Telescoping the products of modulus one gives
\begin{equation}\label{eq:columnchange}
 \|F_s(w+g)-F_s(w)\|_2\le2b\sqrt{nv},\qquad
 \|Y(w+g)-Y(w)\|_2\le2(b-1)\sqrt{nv}.
\end{equation}
In \(\phi_s-\mu^s\phi_{s-1}=\E[(L_s-\mu^s)Y]\) translate \(w\)
by \(g\) and split \(Y(w+g)\) into \(Y(w)\) and its change.
The first term is bounded by \(\|U_b\|_2\). The change is
invariant under constant shifts of \(w\), so the other term is
at most \(\|U_1\|_2\,2(b-1)\sqrt{nv}\) by Cauchy--Schwarz.
Since \(|\mu|\le1\), summing over \(s\le n\) bounds the error by
\[
 n^2v\left(2b^{-1/4}+2(b-1)\sqrt{nv}\right).
\]
Take \(b=D^4\) and use \(D^5\le\sqrt n\).
\end{proof}

\subsection{Three estimates by translation}

Write \(\partial_a F(x)=F(x+a)\overline{F(x)}\) and
\(D_{a,b}F=\partial_b\partial_a F\). Use the same notation for
functions on words. Set
\[
 \tau=\max_{a,b,c,x}|\partial_c D_{a,b} f(x)-1|,
 \qquad \lambda=\max_{a,b,x}|D_{a,b} f(x)-1|.
\]
These distances are chord lengths. For two independent copies of
a random translation let \(g\) be their difference. By the
Cauchy--Schwarz argument in~\eqref{eq:cauchy},
\begin{equation}\label{eq:finitecs}
 |\phi_n(f)|^2\le \E_g|\E_w\partial_g F_n(w)|.
\end{equation}
When \(\Delta^{u+1}g=0\), only cells on intervals of order at
most \(u\) occur in \(\partial_g F_n\). Consequently one may
multiply uniform bounds on averages over separated sets of
coordinates. More precisely, choose sets at pairwise distances
greater than \(u\), with independent random shifts supported on
them. No contributing cell meets two sets. For fixed \(w\) the
average after all shifts is the original product times the
product of the separate averages of the ratios to that product.
Now average over \(w\). In particular \(k\) blocks of length \(4u\)
allow one such set in each, using the first \(2u\) positions.

For a function \(K(X,Y)\) of modulus one, two applications of
Cauchy--Schwarz give
\begin{equation}\label{eq:fourcopy}
 |\E K|^4\le \Re\E\left[
 K(X,Y)\overline{K(X',Y)K(X,Y')}K(X',Y')\right],
\end{equation}
for independent uniform \(X,Y\) and their independent copies.
We apply this inequality to the separate averages just described.

\smallskip
\noindent\textit{Large third differences.}
If \(b+1\le n,\ 4bk\le n\), then
\begin{equation}\label{eq:finiteone}
 |\phi_n(f)|^2\le e^{-k\tau^2/(8m^4)}+e^{-b/2}.
\end{equation}
Choose \(z\) such that a second difference of \(\partial_z f\)
attains distance \(\tau\) from one. Draw the coefficients
\(c_1,\ldots,c_b\) independently from \(0,z\) with equal
probabilities, using \(c_0=0\) in the binomial shifts above.
We may suppose \(\tau>0\). Except when the two bit strings agree,
an event of probability \(2^{-b}\), the highest unequal position
\(j\) gives \(\Delta^j g=\pm z\) everywhere and \(\Delta^{j+1}g=0\).
Either sign gives the same maximum by translation and conjugation.
In each block of length \(4b\) choose the two positions at offsets
\(0,j\). Only their common interval survives in the four factors
of~\eqref{eq:fourcopy}. Its endpoint coefficients are units, so
at least one of the \(m^4\) choices of their shifts and copies
gives distance \(\tau\). For a unit complex number \(Z\),
\(\Re Z=1-|Z-1|^2/2\). Thus the fourth power is at most
\(1-\tau^2/(2m^4)\). Multiplication over blocks proves the bound.

\smallskip
\noindent\textit{Intermediate third differences.}
Suppose \(\tau<1\), \(q\tau\le1/(2048m^3)\), \(8kq\le n\),
and \(q\ge1\). Then
\begin{equation}\label{eq:finitetwo}
 |\phi_n(f)|^2\le
 \exp\left(-k(q\tau)^2/(128m^5)\right)+kq\,e^{-q/(4m)} .
\end{equation}
Use uniform coefficients of degrees \(0,\ldots,u\) with \(u=2q\).
The difference has the same law. In each block of length \(4u\)
take the first \(u\) positions for \(X\), the next \(u\) for \(Y\).
Index the left positions outwards from the cut by \(r=0,\ldots,u-1\)
and the right ones by \(s=0,\ldots,u-1\). Only intervals joining
these positions survive in~\eqref{eq:fourcopy}, since their length
in steps is at most \(u\). The joining interval has order
\(r+s+1\). Write \(c_{rs}\) for the value of the corresponding
difference of \(g\) at its start.

For each \(r<q\), the \(q\) shifts \(c_{rs}\), \(s<q\), are
independent uniform by triangularity of the differences of \(g\)
at a fixed start. For the same \(z\) as above, the chance of fewer
than \(q/(4m)\) occurrences of \(z\) is at most \(e^{-q/(4m)}\).
Indeed if \(B\) counts them then
\(\E e^{-B}=(1-(1-e^{-1})/m)^q\le e^{-q/(2m)}\).
Except for probability at most \(kq e^{-q/(4m)}\), each block has
at least \(q^2/(4m)\) such intervals.

Let \(V_{rs}\) be the principal argument of the four factors for
one interval. Then \(|V_{rs}|\le2\tau\), since their product is
a second difference of \(\partial_{c_{rs}}f\). Its mean given all
variables except the left endpoint and its copy is zero. Indeed
the pair of contributions from the two left words is uniform on
\(G^2\) after adding the fixed interior contributions, and
interchanging the pair conjugates the product. Its argument has
absolute value less than \(\pi\). The same holds at the right
endpoint. For \(V=\sum_{r,s}V_{rs}\), we obtain
\[
 \E V^2=\sum_{r,s}\E V_{rs}^2\ge q^2\tau^2/(4m^5),
 \qquad \|V\|_4^2\le 16u^2(2\tau)^2 .
\]
For the first bound use orthogonality at the outermost differing
endpoint. When \(c_{rs}=z\), the four endpoint choices attain
the maximum chord length with probability at least \(m^{-4}\).
For the second bound, adding a martingale difference \(D'\) to a
previous sum \(S'\) increases the squared fourth norm by at most
\(4\|D'\|_4^2\). This follows by expanding the fourth power,
using \(\E (S')^3D'=0\), Cauchy--Schwarz and
\(4S'(D')^3\le2(S')^2(D')^2+2(D')^4\). Apply the inequality first
within each row, revealing right endpoints outwards with all left
positions given, then to the row sums revealing left endpoints
outwards with all right positions given.
By \(\cos V\le1-V^2/4+V^4\), the fourth power in
\eqref{eq:fourcopy} is at most
\[
 1-(q\tau)^2/(16m^5)+65536(q\tau)^4
 \le 1-(q\tau)^2/(32m^5).
\]
This proves~\eqref{eq:finitetwo}.

\smallskip
\noindent\textit{Small third differences with a large second difference.}
If \(b+1\le n\), \(4(b+1)k\le n\) and
\(4(b+1)^3\tau\le v_*\le\lambda/2\), then
\begin{equation}\label{eq:finitethree}
 |\phi_n(f)|^2\le e^{-kv_*^2/8}+e^{-b/2}.
\end{equation}
Choose \(z,a\) with \(|D_{z,a}f(x)-1|=\lambda\) somewhere.
Use the binary translations of~\eqref{eq:finiteone}. For a
noncoincident pair let \(j\le b\) be the highest unequal index,
so that \(\Delta^j g\) is the constant \(z\) or \(-z\).
For either sign there is a choice of \(a\) giving the same
maximum. We may suppose \(\lambda>0\).

We claim that if \(t\ge j,\ t+2j<n\), there is a shift \(y\)
supported on \([t,t+j]\), independent of \(w\), with
\begin{equation}\label{eq:localprobe}
 \lambda\le |D_{g,y}F_n(w)-1|+4(j+1)^3\tau
 \qquad\text{for every }w .
\end{equation}
For \(j=0\) use \(a\) at position \(t\). The second difference
varies by at most \(\tau\) with its base point. For \(j>0\)
use induction on \(\Delta g\), of length \(n-1\), giving a shift
\(y'\) supported on \([t,t+j-1]\). Put \(y^+=(0,y')\),
\(y^-=(y',0)\) and \(y=y^+-y^-\). Write \(v=w-y^-\), and
use subscript 1 for deletion of the first letter, 0 for deletion
of the last. Multiplicative differencing gives
\[
 D_{g,y}F_n(w)=
 D_{g_1,y'}F_{n-1}(v_1)
 \overline{D_{g_0,y'}F_{n-1}(v_0)} .
\]
Indeed no interval of order at most \(j\) meeting the translated
support can reach the deleted endpoint in either factor. Replacing
\(v_1\) by \(v_0\) changes at most \((2j+1)(j+1)\) relevant
factors, by at most \(\tau\) each. The resulting expression is
\(D_{\Delta g,y'}F_{n-1}(v_0+g_0)\), by interchanging the
directions of differencing. As
\(4j^3+(2j+1)(j+1)\le4(j+1)^3\), the claim follows.

In a block of length \(4(b+1)\) take \(t\) at offset \(b+1\).
The two values of \(\partial_g F_n\) at \(w,w+y\) have distance
at least \(v_*\). Their average has squared modulus at most
\(1-v_*^2/4\). Multiplying these bounds for independent binary
shifts in the blocks proves~\eqref{eq:finitethree}.

\subsection{Reduction to characters}

Put \(W_*=H^2/n\) and \(E_*=(n+1)e^{-H}\). We show that
\begin{equation}\label{eq:nearcase}
 |\phi_n(f)|^2>E_* \quad\Longrightarrow\quad
 \tau\le W_*,\quad\lambda<1/m .
\end{equation}
For~\eqref{eq:finiteone} and~\eqref{eq:finitethree} use \(b=2H\)
and \(k=H^{10}\). There is room since \(n\ge H^{12}\).
The first estimate excludes \(\tau\ge H^{-4}\), since
\(H^2/(8m^4)\ge H\). With \(\tau<H^{-4}\) the third estimate
excludes \(\lambda\ge1/m\), on taking \(v_*=1/(2m)\) and using
\(4(2H+1)^3H^{-4}\le1/(2m)\).
For \(W_*\le\tau<H^{-4}\) take
\(q=\lfloor1/(2048m^3\tau)\rfloor,\ k=H^2\) in~\eqref{eq:finitetwo}.
Here \(q\ge4mH\), \(8kq\le n\), \(q\tau\ge1/(4096m^3)\) and
\(k(q\tau)^2/(128m^5)\ge H\), proving~\eqref{eq:nearcase}.

Normalize \(f(0)=1\), which preserves the absolute comparison
error. Call \(f\) close if
\[
 |\partial_a f(x)-f(a)|\le2W_*\qquad(a,x\in G).
\]
For unit \(Z\) with \(|Z-1|\le1/m\), the principal argument
has modulus at most \(2/m\), so \(m|Z-1|\le2|Z^m-1|\).
All \(m\) factors \(D_{a,b}f(x+jb)\), \(0\le j<m\), are within
\(\tau\) of \(D_{a,b}f(x)\), and their product is one since
\(mb=0\). Hence~\eqref{eq:nearcase} implies \(\lambda\le2W_*\),
so \(f\) is close.

For a close \(f\) the same telescoping applied to
\(\partial_a f\) gives \(|f(a)^m-1|\le2mW_*\).
Multiplying \(f(a)\) by
\(\exp(-\mathrm i\arg(f(a)^m)/m)\) gives an \(m\)-th root
\(\chi(a)\) within \(4W_*\) of \(f(a)\). Its multiplicative
defect has modulus at most \(14W_*\le1/m\), hence vanishes by
the preceding chord bound. Thus \(\chi\) is a character.
If it is trivial, \(v\le16W_*^2\), and Lemma~\ref{lem:independent}
with \(D=H^P,\ z=4H^2\) gives error at most \(H^{7-P}\).
For nontrivial \(\chi\) choose \(a\) with \(|\chi(a)-1|\ge1\),
using its zero mean. The shift \(g_i=ia\) changes the total
sum by \((T_n-1)a=-a\). Indeed its first difference is constant
and its second difference vanishes. Apply~\eqref{eq:columnchange}
to \(f\overline\chi\), of variance at most \(16W_*^2\), to get
\[
 |\phi_n(f)|\le |\chi(a)-1|\,|\phi_n(f)|\le16\sqrt n\,W_* .
\]
Also \(|\mu|\le4W_*\). Their combined error is at most \(H^{7-P}\).

For \(f\) outside the close set, each \(|f(x)-\mu|\le\sqrt{mv}\)
gives \(|f(x)-1|\le2\sqrt{mv}\), so \(W_*^2\le16mv\) by
the triangle inequality. Consequently
\(|\mu|^{2T_n}\le e^{-vT_n}\le e^{-H}\).
Together with~\eqref{eq:nearcase} this bounds the comparison
error by \(2\sqrt{E_*}\) outside the close set.

\subsection{A finite Fourier grid}

\begin{proof}[Proof of Theorem~\ref{thm:independent}]
Take \(L=mn^2+1>T_n\) and let each \(f(a)\) independently range
over the \(L\)-th roots of unity. For either sampling law, multiply
the characteristic function by \(\prod_a\overline{f(a)}^{T_n/m}\)
and average over this grid. Orthogonality gives the central
probability exactly, since no two possible counts differ by \(L\).

Condition on \(f(0)\). After division by this value, closeness
requires that for each other coordinate the \(m\)-th power lie
within \(2mW_*\) of one. The power map permutes the grid since
\(L\equiv1\pmod m\). A disk of radius \(r\) meets at most
\(2(Lr+1)\) grid points. Split the arguments into two half
circles. Within either half, indices at distance \(s\) have
chord length at least \(2s/L\), so the indices in the disk span
at most \(Lr\). The grid fraction in the close set is thus at most
\((2(2mW_*+1/L))^{m-1}\le(H^3/n)^{m-1}\). We have proved
\begin{equation}\label{eq:finiteerror}
 |P_G(n)-I_m(T_n)|\le2\sqrt{E_*}+(H^3/n)^{m-1} H^{7-P}.
\end{equation}

For the independent draws the balanced vector maximizes the
probability. If \(c_a>c_b+1\), mark an occurrence of \(a\) and
replace it by \(b\), keeping the mark. This injection implies
that the new count of words is at least \(c_a/(c_b+1)\) times
the old count. At a maximum all coordinates therefore agree by
divisibility. Moreover the expected squared deviation summed
over \(a\) is \((1-1/m)T_n\le n^2\), so with probability at least
\(1/2\) every count is within \(2n\) of \(T_n/m\). There are at
most \((4n+1)^{m-1}\) such vectors. This proves
\(I_m(T_n)\ge1/(2(5n)^{m-1})\).

Finally set \(r_0=2A(2m+6)\). Then
\((2r_0)^2\le H\), whence
\(e^H\ge(H/(2r_0))^{2r_0}\ge H^{r_0}\ge n^{2m+6}\).
It follows that \(\sqrt{E_*}\le n^{-m-2}\). Each of the two
terms on the right of~\eqref{eq:finiteerror}, multiplied by
\(4H(5n)^{m-1}\), is at most one. For the first use
\(5^{m-1}\le n\) and \(8H\le n^2\). For the second use
\(4H\le H^2,\ 5H^3\le H^4\) and \(P=8m+20\).
This proves~\eqref{eq:compare}.
\end{proof}

\subsection{The law of the first letters}\label{sec:formprefix}

Choose a word uniformly from the \(N_G(n)\) balanced words.
The following estimate concerns the distribution of its beginning.
The first assertion of Corollary~\ref{cor:twoscales} conditions
in the opposite direction.

\begin{corollary}\label{cor:prescribedformal}
Under the assumptions of Theorem~\ref{thm:independent}, let
\(l^{10}\le n^9\), let \(S\subseteq G^l\) and let \(N_S(n)\)
count balanced words starting with a member of \(S\). Put
\(u=|S|/m^l\). Then
\begin{align}
 H\left|m^{-n}N_S(n)-u I_m(T_n)\right|&\le I_m(T_n),
 \label{eq:jointformal}\\
 \left|\frac{N_S(n)}{N_G(n)}-u\right|&\le\frac1{H-1}.
 \label{eq:tvformal}
\end{align}
In particular the total variation distance to the uniform law
tends to zero uniformly for \(l\le n^{9/10}\).
Also \(N_S(n)>0\) whenever \(H|S|>m^l\).
\end{corollary}

\begin{proof}
Reflection of the triangle preserves every count. We may therefore
use the last \(l\) letters of the top row, in reverse order. For
a triangle of side \(s\) let \(V_s(w)\) be the indicator that
these letters form a member of \(S\). They are independent and
uniform before conditioning, so \(\E V_s=u\). We compare
\(\E(V_n F_n)\) with \(u\mu^{T_n}\).

The letters tested by \(V_s\) are \((\Delta^{s-1-i}w)_0\) for
\(0\le i<l\). Thus \(V_s(w)=V_{s-1}(\Delta w)\) for \(s>l\),
and every translation killed by \(\Delta^{s-l}\) leaves \(V_s\)
unchanged. As \(l\le n/2\), this includes all translations used
in~\eqref{eq:finitecs} at side \(n\) in the reduction to characters.
After averaging over the translation we can discard \(V_n\) by
Cauchy--Schwarz in~\eqref{eq:finitecs}, since \(|V_n|\le1\).
The shift \(g_i=ia\) at a nontrivial character also preserves
\(V_n\). The estimates outside the close set and at nontrivial
characters therefore apply without change.

For the trivial character put \(D=H^P,\ b=D^4,\ z=4H^2\), so
\(lD\le n,\ bD\le n\). Apply the proof of
Lemma~\ref{lem:independent} down to side \(s_0=l+b\).
In each step \(s>s_0\) the averaging translations preserve \(V_s\),
and multiplying \(Y\) by \(V_s\) does not increase either norm
used in the step. The summed error is at most \(2z^2(1+z)/D\).
To bound the remainder, the same column argument with \(b=1\)
gives \(|\phi_s-\mu^{T_s}|\le2s^2v\) for every \(s\).
Expanding a square now gives
\[
 \|F_s-\mu^{T_s}\|_2^2
 \le 1-|\mu|^{2T_s}+2|\phi_s-\mu^{T_s}|
 \le 5s^2v .
\]
At \(s=s_0\) the error is at most \(3s_0\sqrt v\le6z/D\).
Consequently the total is at most
\((6z+2z^2(1+z))/D\le H^{7-P}\), as needed on the close set.
The finite grid argument gives~\eqref{eq:jointformal}.

Write \(a=m^{-n}N_S(n)\), \(p=P_G(n)\) and \(I=I_m(T_n)\).
Using~\eqref{eq:jointformal} for \(S\) and its complement, we get
\[
 |a-up|=\left|(1-u)(a-uI)-u\bigl(p-a-(1-u)I\bigr)\right|
 \le I/H .
\]
Since \(p\ge(1-1/H)I\), this gives~\eqref{eq:tvformal}.
The positivity statement follows directly
from~\eqref{eq:jointformal}.
\end{proof}

\subsection{A relative estimate for individual prefixes}

The absolute error in~\eqref{eq:jointformal} can exceed the main
term for a singleton. For shorter prefixes we can control the
relative error directly.

\begin{theorem}\label{thm:formalcompletion}
Under the hypotheses of Theorem~\ref{thm:independent}, if
\(4ml\le H\), then for every \(p\in G^l\)
\[
 H\left|\,\frac{N_G(n\mid p)}{m^{n-l}}-I_m(T_n)\right|
 \le I_m(T_n).
\]
Consequently all such prefixes extend at every admissible
\(n\ge(\max\{H_0,4ml\})^A\). For fixed \(G\) the ratio of the
conditional probability to \(I_m(T_n)\) tends to one uniformly
over \((4ml)^A\le n\) and all \(p\in G^l\).
\end{theorem}

\begin{proof}
Replace the first \(l\) letters of a uniform word by \(p\), keeping
the remaining letters. If \(q\) was the original prefix, the
left boundary changes from \(w\) to \(w'=w+g\), where
\[
 g_i=\sum_{j<l}\binom ij(p_j-q_j).
\]
The first \(l\) columns are the only ones affected. For a unit
function \(h\) with \(|h-1|\le r\), put \(v_h=1-|\E h|^2\).
We claim
\begin{equation}\label{eq:coupling}
 \E |F_n(w';h)-F_n(w;h)|
 \le l\bigl(4lr+2\sqrt{n v_h}\bigr),
\end{equation}
where the extra argument indicates the function used in \(F_n\).

Consider first the product down the left boundary. Resample all
but the first \(l\) entries of \(w\) by adding independent
uniform increments. This preserves the joint law, since those
first entries determine \(q\) and hence \(g\). For the comparison
only, add independent uniform increments at the first \(l\)
positions as well, to both boundaries, keeping \(g\) fixed.
Each of the two products changes by at most \(2lr\). With all
increments present, each boundary is uniform conditional on the
original pair. Its product has mean \((\E h)^n\) and variance
at most \(nv_h\), giving the claimed cost for one column.
Taking a difference deletes the first letter of each prefix
and replaces the uniform boundary by a uniform boundary of
length \(n-1\). Iterating and telescoping proves~\eqref{eq:coupling}.

On the close set use \(h=f\overline\chi\) and \(r=4W_*\) after
normalization. Since \(v_h\le r^2\), \(l\le H\) and
\(D=H^P\le\sqrt n\), the right side of~\eqref{eq:coupling}
is at most \(24H^4/D\). For the trivial character we add this
to the error of Lemma~\ref{lem:independent} with \(z=4H^2\).
For a nontrivial character, replacing \(F_n(w';h)\) by
\(F_n(w;h)\) leaves the expectation
\[
 \E\bigl[F_n(w;f) F_n(g;\chi)\bigr].
\]
The second factor has modulus one and depends only on \(q\).
By reflection the nontrivial character estimate in the preceding
proof holds with this factor, since its argument only used the
bound one on the prefix weight. Its contribution together with
\(|\mu|^{T_n}\) is at most \(20H^2/D\).
Both close-set errors are therefore at most \(H^{7-P}\).

Outside the close set, condition by multiplying the indicator of
\(q=p\) by \(m^l\). The previous argument bounds the comparison
error by \(2m^l\sqrt{E_*}\). In the grid estimate replace \(r_0\)
by \(2r_0\), permissible since \(4r_0\le20000m^2\le\sqrt H\).
This gives \(e^H\ge n^{4m+12}\). Also \(m^{4l}\le e^H\), so
\(m^{2l}n^{2m+6}\le e^H\) and \(m^l\sqrt{E_*}\le n^{-m-2}\).
The proof of~\eqref{eq:compare} now applies. Taking the largest
integer \(H\) with \(H^A\le n\) proves both consequences.
\end{proof}
\FloatBarrier
\section{Periodic Certificates and Word Tables}\label{app:cert}

All word entries are indexed from the left, beginning at zero.
The following finite evaluations suffice to check the periodic
constructions in Table~\ref{tab:check}. For each listed block, form the first \(P\) letters of
the specified top row and call this block \(w^{(0)}\). Use cyclic
adjacent addition to obtain
\[
 w^{(i+1)}_j=w^{(i)}_j+w^{(i)}_{(j+1)\bmod P}\pmod m .
\]
Writing \([E]\) for the indicator of a statement, for each \(0\le a<m\)
the evaluations give
\begin{align}
 w^{(h+P)}&=w^{(h)},\label{eq:check1}\\
 \sum_{i=h}^{h+P-1}\sum_{j=0}^{P-1}[w^{(i)}_j=a]&=P^2/m,\label{eq:check2}\\
 \sum_{i=0}^{s-1}\sum_{j=0}^{s-1-i}[w^{(i)}_{j\bmod P}=a]
     &=T_s/m\qquad(s=r,r+P).\label{eq:check3}
\end{align}
Table~\ref{tab:check} gives the parameters. For the prime cases
these checks give a second proof of the progression step via
Corollary~\ref{lem:period}. A shorter check uses only \(s=r\) in
\eqref{eq:check3} and the nonvanishing in~\eqref{eq:nonzero}.
For example, the first pair in Table~\ref{tab:orbits} has \(r=10\).
Its two triangle multiplicities modulo eleven are \(5\) and \(660\),
and each symbol occurs \(1100\) times in the square.

\begin{table}[!htb]
\centering
\begin{tabular}{@{}rrrrr@{}}
\toprule
Modulus \(m\) & Period \(P\) & Delay \(h\) & Blocks & Copies per square\\
\midrule
11 & 110 & 2 & 10 & 1100\\
13 & 156 & 2 & 4 & 1872\\
14 & 336 & 16 & 48 & 8064\\
15 & 120 & 1 & 15 & 960\\
15 & 360 & 9 & 3 & 8640\\
\bottomrule
\end{tabular}
\caption{Data for~\eqref{eq:check1}--\eqref{eq:check3}. The last
column gives the multiplicity of each individual residue.}
\label{tab:check}
\end{table}

\FloatBarrier
\subsection{Witnesses for the smaller moduli}\label{app:small}

Table~\ref{tab:small} gives compact witnesses for the known cases
needed to complete the range \(2\le m\le15\). Each top row is
\(uv^\infty\). The words in the two rows for modulus four are
\(S_1,T_3\) of Chappelon and Eliahou~\cite[Theorem~1]{supp-CE}, with the
periodic part begun earlier by matching letters. For each word
apply the two-strip test in Appendix~\ref{app:cases}, with
\(s=|u|\) and \(p=|v|\). The first \(s+p\) entries of rows \(h\)
and \(h+p\) coincide, and the counts on the interior square and
the two triangles at \(r,r+p\) are \(p^2/m,T_r/m,T_{r+p}/m\)
per residue. In every row \(h+s\le r\).

\begin{table}[!htb]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rrrrcl@{}}
\toprule
\(m\) & \(p\) & \(h\) & Starting sides \(r\) & Prefix \(u\) & Repeated block \(v\)\\
\midrule
2 & 24 & 0 & \(3,11,19,20\) & \(\varnothing\) & \digits{100001000010000110100101}\\
2 & 24 & 0 & \(0,4,7,8,12,15,16,23\) & \(\varnothing\) & \digits{010101100001100001001110}\\
\midrule
4 & 24 & 4 & \(8,16,24\) & \digits{0122} & \digits{023221211322003023231120}\\
4 & 24 & 4 & \(7,15,23\) & \digits{12} & \digits{002102201012220322221030}\\
\midrule
5 & 20 & 2 & \(4\) & \(\varnothing\) & \digits{22330011334411224400}\\
5 & 20 & 2 & \(9,19\) & \(\varnothing\) & \digits{24130241302413024130}\\
5 & 20 & 2 & \(14\) & \(\varnothing\) & \digits{33221100443322110044}\\
\midrule
7 & 42 & 2 & \(6\) & \(\varnothing\) & \digits{242535020313505161353}\\
 & & & & & \digits{646131424616202464050}\\
\wordgap
7 & 42 & 2 & \(27\) & \(\varnothing\) & \digits{206431054216532064310}\\
 & & & & & \digits{542165320643105421653}\\
\bottomrule
\end{tabular}
\caption{Additional progressions \(r+kp\). For modulus seven
concatenate the two lines of each block.}
\label{tab:small}
\end{table}

For two and four this covers every positive admissible side.
For five the table treats all sides with \(5\mid n+1\). For
seven it treats the sides with \(7\mid n+1\) and \(3\mid n\).
Theorem~\ref{thm:odd} supplies all remaining sides for these
two primes and every admissible side for three and nine.
\FloatBarrier
\setlength{\intextsep}{6pt plus 1pt minus 1pt}
\setlength{\textfloatsep}{8pt plus 2pt minus 1pt}
\setlength{\floatsep}{7pt plus 1pt minus 1pt}
\renewcommand{\wordgap}{\addlinespace[1.4pt]}
\subsection{Words for moduli six and eight}\label{app:sixeight}

All words in Sections~\ref{app:sixeight}--\ref{app:twelve} have empty prefix. Spaces group digits.
For each \(r\), concatenate the lines of \(v\) in order, retaining
leading zeros. The two covers are given in \Tab{tab:six} and
\Tab{tab:eight}.

\begin{table}[!htb]
\centering
\footnotesize
\begin{tabular}{@{}rrl@{}}
\toprule
Residue \(r\) & Delay \(h\) & Repeated block \(v\)\\
\midrule
0 & 0 & \digits{044314250320 103525230014} \\
\wordgap
3 & 0 & \digits{135200244514 350032243100} \\
\wordgap
8 & 0 & \digits{502501230205 522452003105} \\
\wordgap
11 & 0 & \digits{051222302314 454340042513} \\
\wordgap
12 & 0 & \digits{333532421340 221022333414} \\
\wordgap
15 & 0 & \digits{010004524035 020005112034} \\
\wordgap
20 & 0 & \digits{335100522551 315212001304} \\
\wordgap
23 & 0 & \digits{253445013032 242135242144} \\
\bottomrule
\end{tabular}
\caption{Modulus six with common period \(24\).}\label{tab:six}
\end{table}

\begin{table}[!htb]
\centering
\footnotesize
\renewcommand{\arraystretch}{.97}
\begin{tabular}{@{}rrl@{}}
\toprule
\(r\) & \(h\) & Repeated block \(v\), two lines per word\\
\midrule
0 & 0 & \digits{730273175476 646033461272 052142156622 274153330053} \\
 &  & \digits{530055537416 662237647630 616724550242 214317516051} \\
\wordgap
15 & 1 & \digits{131037246150 757147371375 742120105205 061371715123} \\
 &  & \digits{153655444332 537567371715 720306307067 641315715147} \\
\wordgap
16 & 2 & \digits{442536731561 720025440364 515354302107 151540740216} \\
 &  & \digits{620536357161 742663240540 737354324107 173706140072} \\
\wordgap
31 & 0 & \digits{510421714531 122066775347 176407357111 543434773333} \\
 &  & \digits{554021752575 124046731363 176043355551 145454377713} \\
\wordgap
32 & 0 & \digits{527114605626 603175022623 024771634713 346350037536} \\
 &  & \digits{765512623404 401177044045 626733212531 500352455714} \\
\wordgap
47 & 1 & \digits{436646651507 006627670754 310121622001 037322422546} \\
 &  & \digits{236400233347 060061650374 150327200201 455560042562} \\
\wordgap
48 & 2 & \digits{316754205762 465704011211 332334045760 265742075631} \\
 &  & \digits{352354641726 025340015651 376734401724 625306071271} \\
\wordgap
63 & 0 & \digits{472336365013 650336133156 056273701516 230237557255} \\
 &  & \digits{032570325255 614534573750 012031305750 670031513453} \\
\wordgap
64 & 0 & \digits{210342315502 561206543535 003115100737 750035354320} \\
 &  & \digits{672360337564 507660565157 065177562311 732013732302} \\
\wordgap
79 & 1 & \digits{532506570235 525032751405 740367754374 707410141543} \\
 &  & \digits{112504130473 165036335601 320365310132 343454565707} \\
\wordgap
80 & 2 & \digits{266654310777 435601147514 170102404352 274310522710} \\
 &  & \digits{402434530375 033467105554 310766620710 276136524354} \\
\wordgap
95 & 0 & \digits{276106353355 341435367342 013431167253 335510210120} \\
 &  & \digits{670760733555 361277545706 451253547453 355352072160} \\
\bottomrule
\end{tabular}
\caption{Modulus eight with common period \(96\).}\label{tab:eight}
\end{table}

\FloatBarrier
\subsection{Words for modulus ten}\label{app:ten}

In \Tab{tab:ten}, each block occupies two lines of 60 digits.

\begin{table}[!htb]
\centering
\footnotesize
\renewcommand{\arraystretch}{.86}
\renewcommand{\wordgap}{\addlinespace[1.3pt]}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrl@{}}
\toprule
\(r\) & \(h\) & Repeated block \(v\), two lines per word\\
\midrule
0 & 0 & \digits{1807413529 6302963524 1307413024 6852463024 1852463029 1357413524} \\
 &  & \digits{6857963579 1807468529 6807468524 6807963079 6857418074 1857963029} \\
\wordgap
4 & 2 & \digits{1694551543 1030562449 0664819806 1234952647 6945111890 5759765950} \\
 &  & \digits{6149506098 6080567444 0169819306 1234957647 1995611390 5254210400} \\
\wordgap
15 & 0 & \digits{6529785052 3185411549 6529780057 8635911099 6529280552 3635461094} \\
 &  & \digits{1529780002 3185961094 6574785502 8185411099 1574235002 3185416599} \\
\wordgap
19 & 1 & \digits{0135466845 6244657900 5185911840 6294107450 5635461890 1749152405} \\
 &  & \digits{0130466395 1744607905 0685916390 1294657450 5630961840 6299152950} \\
\wordgap
20 & 2 & \digits{0134952889 6773061245 0134402884 6278061795 5639902884 1223061795} \\
 &  & \digits{5639457384 1728016290 0684952334 1773566290 0684957839 1773511245} \\
\wordgap
24 & 0 & \digits{5320499866 9551442116 0875651657 8877192113 1554794864 3322309409} \\
 &  & \digits{5320994366 4006447611 0875106107 8877642613 6559799819 3322354954} \\
\wordgap
35 & 1 & \digits{1524235507 8630916549 1074230557 8685916044 6524235002 8635416094} \\
 &  & \digits{1524730507 8680461594 6024230507 3685961049 6574280057 8685466049} \\
\wordgap
39 & 0 & \digits{1789017890 6784517890 1239562340 1239012390 6784012395 1784517890} \\
 &  & \digits{6734512840 1739562840 6284517390 6289567340 1239562395 1789062340} \\
\wordgap
40 & 0 & \digits{6807918024 6302963029 1807418074 6802913024 6852413574 6302963579} \\
 &  & \digits{6802963579 6852968524 6852418524 1357418024 1357418074 6357968524} \\
\wordgap
44 & 2 & \digits{6383481830 4367849390 9146562617 8921527471 2729203759 1234108208} \\
 &  & \digits{6388436885 4367894390 4691562167 8921077921 7729753754 1234608253} \\
\wordgap
55 & 0 & \digits{6079780007 8135461094 1579285052 8135961094 6579230002 3130411549} \\
 &  & \digits{6574285052 3635461549 1524785052 3685916594 6574785052 8635416599} \\
\wordgap
59 & 1 & \digits{6739017890 6239517840 1739062345 6784017390 6239517840 1239017345} \\
 &  & \digits{1289567340 6239012340 6734017345 6739067340 6789017840 6734512895} \\
\wordgap
60 & 2 & \digits{1802463524 1807968074 6357913029 6352468029 1857968574 1302913574} \\
 &  & \digits{1307913574 1307963074 6852968024 1357963079 1852968524 1802468524} \\
\wordgap
64 & 0 & \digits{1699006093 6580567999 5669864351 1289957642 1445111345 0254710400} \\
 &  & \digits{1149556548 6530067494 0169864851 1739952642 1490616340 0754265455} \\
\wordgap
75 & 1 & \digits{6524780502 3130916099 6524235002 8135466544 6579280057 8685411049} \\
 &  & \digits{1079780502 3685466094 1029730502 3130911599 1079780507 3180961044} \\
\wordgap
79 & 0 & \digits{6239012345 6789567390 6289567895 6784567840 6234562345 1234512840} \\
 &  & \digits{1734512345 6789017845 1289562395 1739562390 1784517395 1784512895} \\
\wordgap
80 & 0 & \digits{1357418524 1857963074 6357463074 1352918079 1302918579 6307463574} \\
 &  & \digits{6307413529 6852963579 6852468029 1302418029 1802968079 1802468524} \\
\wordgap
84 & 2 & \digits{1275529781 1239928180 5339151914 9957564726 8057938190 8066146404} \\
 &  & \digits{6220574736 6234478630 0834656914 4902064721 8507438195 3561146909} \\
\wordgap
95 & 0 & \digits{6029230557 3680961549 1529285557 8635961594 6029785052 3180461594} \\
 &  & \digits{1574235552 8185916594 1024735507 8180466099 6579780002 3135411044} \\
\wordgap
99 & 1 & \digits{6789567390 6284012340 1239062845 1239067890 1239517895 1239517890} \\
 &  & \digits{1234017895 6284017890 6789062840 1734512340 1739062345 6784017390} \\
\wordgap
100 & 2 & \digits{6302418579 1807963579 6807963524 1357463524 6802413074 1852413579} \\
 &  & \digits{1302918024 1302968579 6802968574 6807413529 1857913029 6352468074} \\
\wordgap
104 & 0 & \digits{0262929631 3985057179 7963134850 0212479636 8935552179 7463139855} \\
 &  & \digits{5712474136 8980052679 7413139350 5217974181 8480552129 2918189855} \\
\wordgap
115 & 1 & \digits{0861865831 9167612752 7124037082 0134880834 4399642254 7997557535} \\
 &  & \digits{5311365886 4117667202 2679082037 0689385389 4349197254 2942002580} \\
\wordgap
119 & 0 & \digits{6284517890 1734567340 6284567390 6784067395 1784517340 6239062840} \\
 &  & \digits{6284017840 6739562395 1734062340 1734562840 6734567390 1239562840} \\
\bottomrule
\end{tabular}
\caption{Modulus ten with common period \(120\).}\label{tab:ten}
\end{table}

\FloatBarrier
\subsection{Words for modulus twelve}\label{app:twelve}

In \Tab{tab:twelve} each block spans two lines of \(48\) digits, with
\digits{A} and \digits{B} denoting \(10\) and \(11\). For instance, the
prefix \digits{A7206A58} gives three copies of each residue.

\begin{table}[!htb]
\centering
\small
\renewcommand{\arraystretch}{.94}
\begin{tabular}{@{}rrl@{}}
\toprule
\(r\) & \(h\) & Repeated block \(v\), two lines per word\\
\midrule
0 & 0 & \digits{6444A672B959 0A3115685523 9471A67B5326 319745088820} \\
 &  & \digits{0A44407853B9 6A971562B583 9A77467BB920 3731A5628886} \\
\wordgap
8 & 4 & \digits{A7206A588467 280816742957 4A293A88B13A 8505404AB62A} \\
 &  & \digits{A7206A588A67 8802107A89B7 A4239A22B734 2565A044B68A} \\
\wordgap
15 & 0 & \digits{153AB9A02312 97B43429A83B 7B91B9A0831B 91B79A894898} \\
 &  & \digits{7594B3408918 375434834235 1B31B940231B 31519423A898} \\
\wordgap
23 & 1 & \digits{A8887987A756 752543544420 A2821921A7B6 7B2B435A4480} \\
 &  & \digits{42881927A1B6 1B25A3B44A80 48827981A156 152BA3BA4A20} \\
\wordgap
24 & 3 & \digits{3256A940B068 A06762980143 92B0A9A05602 400168386749} \\
 &  & \digits{3256A340B008 A66762380143 92B0A3A05662 460168986749} \\
\wordgap
32 & 0 & \digits{A46B1982605A 327485A92706 A43B1682692A 924488A98A96} \\
 &  & \digits{A40B738260BA 98148B432106 A49510826324 324488A32A36} \\
\wordgap
39 & 1 & \digits{43B46543216B 79270816B405 A3516BA98768 198A6216B408} \\
 &  & \digits{A9540B49870B 19276816B465 A3B105438108 73240816BA62} \\
\wordgap
47 & 0 & \digits{440A271B6689 496A25A505B0 170727A26383 4661B5A20880} \\
 &  & \digits{4464277B6029 496A254B6B50 716187A26383 A06155A86880} \\
\wordgap
48 & 0 & \digits{A2268997074B A883B004974B 185380019442 185053346AA2} \\
 &  & \digits{4886239101AB A883566437A5 725986679442 12B0B39A6448} \\
\wordgap
56 & 3 & \digits{45A7B8724728 A51AB8A87455 42142542112B A8A78518A4B2} \\
 &  & \digits{4BA7B812A722 A514B8487AB5 421A8542178B A2A7251844B8} \\
\wordgap
63 & 0 & \digits{79B435468792 13546B46BA9B 132A3210BA92 A9B132168168} \\
 &  & \digits{79BA35468798 135A6546BA95 13243810B498 A9B732168762} \\
\wordgap
71 & 1 & \digits{304142225B96 377A4A2B8690 00A47B585866 647471582000} \\
 &  & \digits{3641A2825596 317AAA8B8090 66441BB8B206 0A1411B88660} \\
\wordgap
72 & 3 & \digits{62034A5AA947 B238818896A0 0269445A4347 B23281229046} \\
 &  & \digits{6809AA5AA347 B29881823640 0863A45A4947 B292812830A6} \\
\wordgap
80 & 0 & \digits{189A264B61B6 A507501207B6 1864294B6480 459753780486} \\
 &  & \digits{183A864B6150 AB07507261B6 186A234B6480 4B9753180486} \\
\wordgap
87 & 1 & \digits{945B713035BA A59065A08160 912217363B57 12960216BA06} \\
 &  & \digits{3AB5719695BA AB306B402760 372217909B51 78300816B400} \\
\wordgap
95 & 0 & \digits{42626775A6A3 29242B076150 7B6B67484949 8087BB046A80} \\
 &  & \digits{426801154043 838485616150 7B6501A8A3A9 2627556A6A80} \\
\bottomrule
\end{tabular}
\caption{Modulus twelve with common period \(96\).}\label{tab:twelve}
\end{table}

Let \(X\) be cyclic left shift and \(D=1+X\). Each \(z=D^{96}v\)
satisfies \(z_j=-z_{r-1-j}\) modulo twelve with cyclic indices.
After matching ternary digits and parities, we chose the remaining
bit modulo four to split each class modulo six equally between its
two lifts. Section~\ref{sec:families} verifies \(D^h(v-z)=0\)
directly. We explain the restriction this imposes at \(h=4\).

\FloatBarrier
\subsubsection{Cyclic perturbations}\label{sec:cyclic}

Let \(h\in\{3,4\}\) and \(e_t(j)=(-1)^j\binom jt\). On infinite sequences,
Pascal's identity gives \(De_0=0\) and \(De_t=-e_{t-1}\) for \(t>0\).
Thus every solution of \(D^hw=0\) has the form
\(w=\sum_{t<h}c_t e_t\). Indeed, the first \(h\) values determine
the coefficients by a triangular system with diagonal entries
\(\pm1\), and the recurrence is monic.

Now restrict to \(0\le j<96\) and repeat. Since \(\binom{96}{1}\),
\(\binom{96}{2}\), \(\binom{96}{3}\) reduce to \(0,0,8\) modulo twelve,
binomial addition gives period \(96\) for \(e_0,e_1,e_2\) and
\(e_3(j+96)-e_3(j)\equiv8(-1)^j\pmod{12}\). Hence \(h=3\) needs no
restriction. For \(h=4\), the cyclic equality \(D^4w=0\) holds if
and only if \(3\mid c_3\). Sufficiency follows from periodicity.
For necessity, replacing \(w_{96}\) by \(w_0\) in the last term at
\(j=92\) gives \((D^4w)_{92}\equiv-8c_3\equiv4c_3\pmod{12}\).

Only \(r=8\) uses \(h=4\). With \(X^{96}=1\), binomial expansion gives
\[
 \begin{aligned}
 D^{96}&\equiv 2+2X^{16}+3X^{32}+3X^{64}+2X^{80} &&\pmod4,\\
 D^{96}&\equiv(1+X^{81})(1+X^9)(1+X^3)^2 &&\pmod3.
 \end{aligned}
\]
For \(r=8\) the word \(v\) starts with \digits{A720}. Applying both
formulas to the full block in \Tab{tab:twelve} gives \digits{4720}
for the first four entries of \(z\). Repeating \((6,0,0,0)\) satisfies \(D^4w=0\)
and agrees with \(v-z\) at the first four positions, hence everywhere.
Thus \(c_3=-(D^3(v-z))_0=6\) modulo twelve. For \(r=24,56,72\)
the corresponding triples \((c_0,c_1,c_2)\) for \(v-z\) are
\((6,8,2),(0,6,4),(2,0,6)\), respectively.
\FloatBarrier
\subsection{Words for orders fourteen and fifteen}\label{app:composite}

For order fourteen the binary word \(U\) is written in hexadecimal.
Expand each digit into four bits, most significant bit first, keeping
initial zeros. The other word \(V\) is read one digit at a time in
base seven. Thus the digit \digits{E} at the start of the first row
stands for \(1,1,1,0\). For order fifteen both words are read
one digit at a time. Concatenate the two parts of the last \(B\).

\begin{table}[!htb]
\centering
\small
\begin{tabular}{@{}rrrcc@{}}
\toprule
Side \(r\) & \(P\) & \(h\) & Word \(A\) & Word \(B\)\\
\midrule
9 & 120 & 1 & \digits{12102010} & \digits{402000301000000000000000}\\
20 & 120 & 1 & \digits{00002121} & \digits{341001414321414004124321}\\
24 & 120 & 1 & \digits{10212102} & \digits{214003241240013413200143}\\
35 & 120 & 1 & \digits{00000000} & \digits{243110442134122130243341}\\
39 & 120 & 1 & \digits{12201120} & \digits{113220302033244023104230}\\
50 & 120 & 1 & \digits{21111222} & \digits{320320241243002134130320}\\
54 & 120 & 1 & \digits{21212100} & \digits{431421230002443211300023}\\
65 & 120 & 1 & \digits{01020102} & \digits{010430140140210404140141}\\
69 & 120 & 1 & \digits{11022102} & \digits{421202043104210303431302}\\
80 & 120 & 1 & \digits{02200110} & \digits{230410233400344141120012}\\
84 & 120 & 1 & \digits{01201002} & \digits{412334122341230422331023}\\
95 & 120 & 1 & \digits{02000100} & \digits{301321001200034004324020}\\
99 & 120 & 1 & \digits{10222011} & \digits{302403101433401221404201}\\
110 & 120 & 1 & \digits{12211221} & \digits{121241234134342243322133}\\
114 & 120 & 1 & \digits{21221211} & \digits{313111211443444242101404}\\
\midrule
125 & 360 & 9 & \digits{002221110} & \digits{143322310021010220000000}\\
245 & 360 & 9 & \digits{221110002} & \digits{143323340223110241200000}\\
365 & 360 & 9 & \digits{020101002} & \digits{231143411411443214123032100330}\\
 & & & & \digits{330103312401042224024022204340}\\
\bottomrule
\end{tabular}
\caption{All the mixed classes for order fifteen, using~\eqref{eq:15}.}
\label{tab:fifteen}
\end{table}

\begin{table}[!htbp]
\centering
\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}rcc@{}}
\toprule
Side \(r\) & \(U\) (hexadecimal) & \(V\) (base seven)\\
\midrule
20 & \digits{E3338FCE58C0} & \digits{235335511436622442451156604155235140230041566044}\\
27 & \digits{57041D410E10} & \digits{660365365463106413214214011464364541666410162161}\\
28 & \digits{78BA2E1F9A60} & \digits{442033204132125654630544053363405244341211305126}\\
35 & \digits{5C11F10745F4} & \digits{452653056242533410634425351204215233465346120612}\\
48 & \digits{26458421A264} & \digits{350461401241266424143414363436353115635603613024}\\
55 & \digits{28AC4B01A46A} & \digits{516131450401206511353506102050610242466210560302}\\
56 & \digits{7EE67B5ADE67} & \digits{066453325501433554116423462005134531663224436022}\\
63 & \digits{9AB2264C64C8} & \digits{350664210533246565460616250165000216025161013212}\\
76 & \digits{59CAC6584ADE} & \digits{166165266066263033233043133105621264625131565120}\\
83 & \digits{B3DDF779A7FC} & \digits{315321211640256241503402531101064162042560125305}\\
84 & \digits{60543D5F9C3C} & \digits{642404121464124332066501535101525053303432543404}\\
91 & \digits{8C1CE4E7063F} & \digits{341614541543020601520120412320265415451315654032}\\
104 & \digits{998D48DB12B1} & \digits{335406115256425626505113650112436114243034053404}\\
111 & \digits{D01632A44A98} & \digits{526260526452526200305106266332210066330321426220}\\
112 & \digits{57EAC6566A63} & \digits{511423631512033645142240121363663363610125005145}\\
119 & \digits{AEC6EA75AB5C} & \digits{635046155022246635046156521500024641535022241043}\\
132 & \digits{D10137F74B32} & \digits{536465362303516614035536141251650516555102021444}\\
139 & \digits{2F0135901E8E} & \digits{433046206146120236255266251242350354250411016131}\\
140 & \digits{EF68353E908A} & \digits{565244232005535445023401246006166442120026563546}\\
147 & \digits{41498BFA3250} & \digits{531244326556610353061134123013354161435566521002}\\
160 & \digits{4E7202E5A740} & \digits{140514433225162560116304566611165333555604153345}\\
167 & \digits{8AEEA25729D4} & \digits{651120425443221426455101305535446302415006166413}\\
168 & \digits{628146903C09} & \digits{156160310366003653605015604156641603145305563045}\\
175 & \digits{08D836202EE8} & \digits{160233515322400366244315133460514255216253266203}\\
\bottomrule
\end{tabular}
\endgroup
\caption{Words for order fourteen in~\eqref{eq:14}, first part.}
\label{tab:lift0}
\end{table}
\begin{table}[!htbp]
\centering
\begingroup
\fontsize{9}{11}\selectfont
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}rcc@{}}
\toprule
Side \(r\) & \(U\) (hexadecimal) & \(V\) (base seven)\\
\midrule
188 & \digits{60CB3A32CF9C} & \digits{661601462562222653426240423104444014025605001223}\\
195 & \digits{EF3C664CC79E} & \digits{345031624252021355360020531646603113546414240536}\\
196 & \digits{AD87963961E4} & \digits{644260135555662426513522315344135104240011113560}\\
203 & \digits{8428D9E4F362} & \digits{352614026355324021501064506453120612065615462431}\\
216 & \digits{54E72A3DFFBC} & \digits{255531206120160216053336542422061163305506442421}\\
223 & \digits{291451291451} & \digits{512231544003066422151144305660316552341352341105}\\
224 & \digits{7A82415E6C36} & \digits{616555050351246442460351313332023114060516062553}\\
231 & \digits{91C028071301} & \digits{434403230235300555041333115356156514454400531662}\\
244 & \digits{3F89115776E0} & \digits{003306136113246130133035435435155015024650025021}\\
251 & \digits{CE6E3224898E} & \digits{555355505551651136321442303554335156440652500320}\\
252 & \digits{9A6D35F30534} & \digits{662033003144031503020654334435354455432161513051}\\
259 & \digits{EA4AFD3F5F97} & \digits{461351422511625024604211540211615430200614300641}\\
272 & \digits{4E3FFC728421} & \digits{142164350056466644464533506421626055146012403312}\\
279 & \digits{323B83B89828} & \digits{211520153203024145456562613031052315221025140361}\\
280 & \digits{2A1EA57854E7} & \digits{200516504103321231264120121003263542533165001132}\\
287 & \digits{1D50F45E1570} & \digits{366321340464345415203325100315265606463602104404}\\
300 & \digits{157C5FB3205C} & \digits{001230523455425245334644540504635365664600561516}\\
307 & \digits{4DF6466B5ACC} & \digits{356443434612121160225250343543315552006506035151}\\
308 & \digits{4EA8D96C3C96} & \digits{600663416146412665564445620014445645666233145666}\\
315 & \digits{289F2284F5E4} & \digits{020106223102065354233654535455162166654442142556}\\
328 & \digits{D86742E61B00} & \digits{054043211013666100266355466624544321510556621445}\\
335 & \digits{025936D93480} & \digits{254536063230111243055646160052134445232656201035}\\
336 & \digits{02F3CDB3CF40} & \digits{165623403223122213603320532256243334233251236064}\\
343 & \digits{2810A7C7CA10} & \digits{622055123122140236440235461646102351162351433423}\\
\bottomrule
\end{tabular}
\endgroup
\caption{Words for order fourteen in~\eqref{eq:14}, second part.}
\label{tab:lift1}
\end{table}

\FloatBarrier
\section{Construction and Formal Verification}\label{supp:verification}

\subsection{Sources of the periodic blocks}

The enumeration in Section~\ref{sec:fixed} gives \Tab{tab:strong}.
For moduli eight and ten the blocks in \Tab{tab:eight} and
\Tab{tab:ten} come from cyclic words \(z\) satisfying \(D^p z=z\)
and \(z_j=-z_{r-1-j}\), with \(D=1+X\). For \(h=0\) take \(v=z\).
For \(h=1\) add \(m/2\) everywhere, and for \(h=2\) add it at even
positions. These perturbations vanish after one and two rows,
respectively. We lifted through moduli two and four for eight and
combined binary and quinary projections for ten. Section~\ref{sec:families}
checks the resulting words independently of the search.

\subsection{Scope of the formal proofs}

The general formalization uses Lean~4.19.0 and Mathlib.
It proves Theorems~\ref{thm:independent} and~\ref{thm:formalcompletion},
Lemma~\ref{lem:independent} and Corollary~\ref{cor:prescribedformal},
as well as the exact second moment and the finite inversion
identity. It proves the finite-exception
conclusion for arbitrary finite abelian groups and identifies
existence in the cyclic case with the original triangle rule on
residues. The comparison uses counting probabilities, so its
formal limit does not require Stirling's formula.

The part using only the Lean standard library proves the digit count
and criterion of Theorem~\ref{thm:digit} for every positive modulus,
including the count with prescribed initial letters. It also
proves the simultaneous test in Theorem~\ref{thm:packed}, the
recovery of the second letter and the exact number of successful
indices.
It proves the part of Theorem~\ref{thm:classification} with
\(2\le m\le15\) for all natural sides, the construction
of Theorem~\ref{thm:odd} for arbitrary odd moduli, the exact
error table in Theorem~\ref{thm:oddgap} and the classification
in Theorem~\ref{thm:klein}. It proves the correctness of the finite
decision procedure of Lemma~\ref{lem:decider} for cyclic groups
of arbitrary positive order. A separate formal counting theorem
takes any finite closed rule and any prescribed prefix. It proves
that the recursively computed number is the length of a list
containing every qualifying top row exactly once. For periodic
constructions the kernel checks the required finite data and proves
the progression step. For words periodic from the start the data
are of the form~\eqref{eq:check1}--\eqref{eq:check3}. When a word
has a preperiod the two initial strips are included as in
Appendix~\ref{app:cases}.
For order fourteen the exclusion uses the \(36\) representatives
of Proposition~\ref{prop:exclude}. For order fifteen it uses the full recursion.
For the Klein group the kernel checks the parity implication at
side seven on the \(128\) binary words and combines the three
binary projections for every larger admissible side.

For order eighteen at side eight the kernel first certifies the
\(40\) possible binary words. It then checks the lifts in two
ternary steps. Each bit in a mask represents one of the \(3^8\)
ternary increments. The proof establishes the interpretation of
these bits under addition and shows that every valid lift survives
the multiplicity tests. The first step retains at most the \(532\)
listed words modulo six. No bit survives the second step. This
argument is independent of the rank calculations in
Section~\ref{app:binarydata}.

The Lean proofs do not cover the sharper bound in
Theorem~\ref{thm:main} or the local limit estimates. The correction
terms and sharp error in Theorem~\ref{thm:second}, the estimates
for arbitrary positions in Corollary~\ref{cor:scattered} and
the prefix results of Sections~\ref{sec:long}--\ref{sec:profile} have written proofs.
These include the critical profile of Theorem~\ref{thm:critical},
the extension in Theorem~\ref{thm:past}, the limiting law of
Theorem~\ref{thm:profile} and the three thresholds in
Corollary~\ref{cor:twoscales}.

Other results with written proofs outside the formalization
are the obstruction in Theorem~\ref{thm:oddbarrier}, the
Smith-invariant formula, the lifting arguments of
Theorems~\ref{thm:sparse} and~\ref{thm:flats}, the reflection
calculation of Proposition~\ref{prop:gram} and the auxiliary
nonvanishing argument of Lemma~\ref{lem:orbit}.
The short-side classification is formalized through side eight,
as are all five additional positive examples in
Section~\ref{sec:shortsides}. Thirteen exclusions at sides nine through fifteen rely on finite
computations and divisor projections outside the formal proof. Their
implementations are supplied separately.

The formalization also covers Theorems~\ref{thm:strong},
\ref{thm:minimum} and~\ref{thm:number}, the sharp endpoint in
Lemma~\ref{lem:diff}, both bounds in Corollary~\ref{cor:general},
and the constructions in Sections~\ref{app:twelve} and~\ref{app:even}.

For Theorem~\ref{thm:number} the kernel checks the finite witnesses
and transition lists, including the survival of every valid extension.
For \Tab{tab:profiles} and Proposition~\ref{prop:offset} it checks
the reduction to finite words, excludes unlisted words by four
successive sides and verifies the resulting infinite progressions.
The formalization checks \Tab{tab:shortchecks} directly. For
Corollary~\ref{cor:covers} it counts triples of indices in the five
groups of \Tab{tab:profiles}.
\AIdeclaration{Under a user's direction, OpenAI Codex developed the
arguments, searched for finite constructions, produced the formal
proofs and drafted the manuscript. The contributor has checked and understood the full work. Independent
review and assessment of priority remain outstanding.}

\FloatBarrier
\par\bigskip
\pdfbookmark[1]{Supplement references}{suppreferences}

\end{document}